\documentclass{amsart}
\usepackage{amssymb,mathtools}
\usepackage{fullpage}
\usepackage{booktabs,microtype}
\usepackage{url}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\title[Critical moments for Parsell--Vinogradov systems]{Critical moments and the continuous Tarry problem for complete Parsell--Vinogradov systems}
\author{Yuda Chen}
\email{math.yuda.chen@gmail.com}
\address{School of Mathematical Sciences and LPMC, Nankai University, Tianjin 300071, China}
\subjclass[2020]{Primary 42B20, Secondary 42B10}
\keywords{Continuous Tarry problem, Parsell--Vinogradov systems, moment surfaces, oscillatory integrals, critical moment asymptotics, weak $L^p$ endpoint estimates}
\date{}
\begin{document}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\one}{\mathbf 1}
\begin{abstract}
We determine the Lorentz space mapping properties of the extension operator for the complete degree-$k$ moment surface over $[0,1]^n$, for all integers $n,k\ge1$. Put $p_0=n+\binom{n+k}{n+1}$. For $k\ge2$ and $(n,k)\ne(1,2)$ the sharp endpoint is $L^{p_0/n,p_0}\to L^{p_0,\infty}$. We obtain the small-level distribution and the leading logarithmic term of the critical moment for every amplitude in this input space. For the parabola we quantify the failure of the uniform weak endpoint and retain the critical moment asymptotic. In degree one the operator and the transform of the cube have different critical exponents. As a consequence we determine the convergence exponent in the continuous Tarry problem for every complete Parsell--Vinogradov system. The proof selects an affine simplex using Gaussian windows and estimates the measure of small simplices by the hyperplane Radon transform. In higher degrees we use polynomial jets and an exact finite computation. For quadratics we use the orthogonal symmetry of the moment fibres.
\end{abstract}
\maketitle

\section{Introduction and results}\label{sec:intro}

Let $n,k\ge1$ be integers. Write
\[
 D=[0,1]^n,\qquad H=\binom{n+k}{n},\qquad N=H-1,\qquad
 \Phi(x)=(x^\alpha)_{1\le|\alpha|\le k}.
\]
Here $\alpha\in\mathbb N_0^n$ and we fix an ordering of the monomials. With $e(t)=\exp(2\pi it)$ and $P_\xi(x)=\xi\cdot\Phi(x)$, define
\[
 E_{n,k}f(\xi)=\int_D f(x)e(P_\xi(x))\dd x,\qquad
 I_{n,k}(\xi)=E_{n,k}\one_D(\xi),\qquad \xi\in\R^N .
\]
We abbreviate the operator to $E$ and the constant-amplitude integral to $I$. When working on other boxes, $Ef$ denotes the same integral over $\R^n$ with the compactly supported input extended by zero. All amplitudes may be complex. We use Lebesgue measure in the displayed coefficient coordinates and write $B_R$ for the Euclidean ball of radius $R$ centred at the origin. Set
\[
 \mu_g(\lambda)=|\{\xi:|g(\xi)|>\lambda\}|,\qquad
 J_q(R;f)=\int_{B_R}|Ef|^q,\qquad J_q(R)=J_q(R;\one_D).
\]
We use the same distribution notation on the parameter space. For $1\le u<\infty$ and $1\le v\le\infty$, our $L^{u,v}$ quasi-norm is the $L^v(\dd\lambda/\lambda)$ norm of $\lambda\mu_g(\lambda)^{1/u}$. We write $L^{\infty,\infty}=L^\infty$.

The weight of one parameter coordinate and the critical exponent for the nonlinear systems are
\[
 \chi=\sum_{1\le|\alpha|\le k}\alpha_1
       =\binom{n+k}{n+1}=\frac{kH}{n+1},\qquad
 p_0=n+\chi\quad(k\ge2).
\]
We also write $p_0(n,k)$ when the parameters vary. The weight $\chi$ is defined for $k=1$ as well. For any invertible affine map $T(x)=Bx+b$,
\begin{equation}\label{eq:affine}
 \Phi(Tx)=\Phi(b)+L_T\Phi(x),\qquad |\det L_T|=|\det B|^\chi .
\end{equation}
Translation is triangular unipotent on polynomials modulo constants. For a diagonal map the determinant follows by multiplying the monomials in its diagonal entries. Singular value decomposition gives the general case since orthogonal maps have determinant of modulus one on each symmetric power. The extra $n$ in $p_0$ counts the parameters of an affine hyperplane.

\subsection{The sharp range}
For a uniform statement let
\[
 q_*=\begin{cases}
 2 & (k=1),\\
 p_0 & (k\ge2),
 \end{cases}
 \qquad \mathcal G=\{(n,k): n\ge1,\ k\ge2,\ (n,k)\ne(1,2)\}.
\]
The parabola is exceptional for general amplitudes. Its constant amplitude still satisfies a weak endpoint estimate.

\begin{theorem}[Sharp extension estimates]\label{thm:main}
Let $n,k\ge1$, $1\le r,q\le\infty$ and $1\le s,t\le\infty$, with $s=\infty$ if $r=\infty$ and $t=\infty$ if $q=\infty$. Then
\[
 E_{n,k}:L^{r,s}(D)\longrightarrow L^{q,t}(\R^N)
\]
is bounded if and only if one of the following conditions holds.
\begin{enumerate}
\item $q=\infty$, and either $r>1$ or $r=s=1$.
\item $q_*<q<\infty$, and either
\[
 \frac1r+\frac{\chi}{q}<1
 \qquad\text{or}\qquad
 \frac1r+\frac{\chi}{q}=1\quad\text{and}\quad s\le t .
\]
\item $(n,k)\in\mathcal G$, $q=p_0$, $t=\infty$, and either $r>p_0/n$ or $r=p_0/n$ with $s\le p_0$.
\item $k=1$, $q=2$, $t\ge2$, and either $r>2$ or $r=2$ with $s\le2$.
\end{enumerate}
In particular the optimal endpoint for $(n,k)\in\mathcal G$ is
\begin{equation}\label{eq:main}
 \norm{Ef}_{L^{p_0,\infty}(\R^N)}
 \lesssim_{n,k}\norm f_{L^{p_0/n,p_0}(D)} .
\end{equation}
Both input indices are sharp. For the parabola $(n,k)=(1,2)$ even $E:L^\infty\to L^{4,\infty}$ fails.
\end{theorem}

\begin{corollary}[General amplitudes]\label{cor:weak}
For $(n,k)\in\mathcal G$ the general bounded-amplitude weak endpoint is
\[
 E_{n,k}:L^\infty(D)\longrightarrow L^{p_0,\infty}(\R^N).
\]
More precisely, for measurable $A\subset D$ one has
\begin{equation}\label{eq:weak-main}
 \mu_{Ef}(\lambda)\lesssim_{n,k}\lambda^{-p_0}|A|^n
 \qquad(|f|\le\one_A,\ A\subset D,\ \lambda>0).
\end{equation}
For every $k\ge2$, including the parabola, and $1\le r\le\infty$, $1\le q<\infty$, one has
\begin{equation}\label{eq:strong}
 E:L^r(D)\longrightarrow L^q(\R^N)
 \quad\Longleftrightarrow\quad
 q>p_0\quad\text{and}\quad \frac1r+\frac{\chi}{q}\le1 .
\end{equation}
For $k=1$ replace $q>p_0$ in \eqref{eq:strong} by $q\ge2$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:main} and $\|\one_A\|_{L^{p_0/n,p_0}}\asymp |A|^{n/p_0}$. On the open part of the scaling line the strong-type indices satisfy $r=q/(q-\chi)<q$. In degree one $q=2$ follows from Plancherel and the finite measure of $D$.
\end{proof}

\begin{corollary}[The exceptional endpoint of the parabola]\label{cor:parabola}
For $(n,k)=(1,2)$ the sharp uniform bounds are
\begin{align}
 \sup_{|f|\le\one_D}\mu_{Ef}(\lambda)
 &\asymp \lambda^{-4}\log(1/\lambda)
                  &&(\lambda\downarrow0),\label{eq:para-uniform}\\
 \sup_{|f|\le\one_D}\norm{Ef}_{L^{4,\infty}(B_R)}
 &\asymp (\log R)^{1/4} &&(R\ge2).\label{eq:para-ball}
\end{align}
Both upper bounds hold on the $L^4(D)$ unit ball. The constant amplitude satisfies $I_{1,2}\in L^{4,\infty}(\R^2)$.
\end{corollary}

\subsection{Consequences for distributions and moments}
For $(n,k)\in\mathcal G$, layer cake gives the logarithmic upper bound. Section~\ref{sec:profile} identifies its leading coefficient. Section~\ref{sec:parabola} treats both the uniform loss and the fixed-amplitude limits for the parabola.

\begin{corollary}[Exact tails and critical moments]\label{cor:tail}
Let $k\ge2$ and $f\in L^{p_0/n,p_0}(D)$. There is a finite $\mathfrak A(f)$, strictly positive when $f$ is nonzero modulo null sets, such that
\begin{equation}\label{eq:log}
 \lim_{R\to\infty}\frac{J_{p_0}(R;f)}{\log R}
       =\frac{p_0}{k}\mathfrak A(f).
\end{equation}
For $(n,k)\in\mathcal G$ one has
\begin{equation}\label{eq:tail}
 \lim_{\lambda\downarrow0}\lambda^{p_0}\mu_{Ef}(\lambda)
       =\mathfrak A(f).
\end{equation}
The formula for $\mathfrak A$ is given in \eqref{eq:const}. For the parabola, $\mathfrak A(f)=\frac12\|f\|_{L^4(D)}^4$ and \eqref{eq:tail} holds for amplitudes of bounded variation. For general $f\in L^4(D)$ in this case, the lower limit in \eqref{eq:tail} equals $\mathfrak A(f)$, and the upper limit can be infinite even for a bounded amplitude.
\end{corollary}

\begin{corollary}[Parameter measure in all degrees]\label{cor:moment}
For $n\ge1$ and $k\ge2$ there is a constant $0<c_{n,k}<\infty$ such that
\begin{equation}\label{eq:main-moment}
 J_{p_0}(R)\sim c_{n,k}\log R,\qquad
 \mu_I(\lambda)\sim\frac{k}{p_0}c_{n,k}\lambda^{-p_0}
 \qquad(R\to\infty,\ \lambda\downarrow0).
\end{equation}
In particular, $I\in L^{p_0,\infty}\setminus L^{p_0}$.
For $k=1$, put $c=4/\pi^2$. Then
\begin{equation}\label{eq:linear-asym}
 J_1(R)\sim c^n(\log R)^n,\qquad
 \mu_I(\lambda)\sim
 \frac{c^n}{(n-1)!}\lambda^{-1}\big(\log(1/\lambda)\big)^{n-1}.
\end{equation}
\end{corollary}
\begin{proof}
For $k\ge2$ take $f=\one_D$ in Corollary~\ref{cor:tail}. The indicator of an interval has bounded variation, so this also covers the parabola. The product computation in Section~\ref{sec:linear} gives \eqref{eq:linear-asym}.
\end{proof}

\begin{corollary}[The continuous Tarry problem]\label{cor:tarry}
For all integers $n,k\ge1$ and all real $q>0$,
\[
 \int_{\R^N}\left|\int_D e(P_\xi(x))\dd x\right|^q\dd\xi<\infty
 \quad\Longleftrightarrow\quad
 q>\begin{cases}
 1 & (k=1),\\
 n+\binom{n+k}{n+1} & (k\ge2).
 \end{cases}
\]
For $k\ge2$ the same criterion holds with any nonzero amplitude $f\in L^{p_0/n,p_0}(D)$ in the inner integral.
\end{corollary}
\begin{proof}
For $k=1$ use \eqref{eq:linear-asym} and layer cake. For $k\ge2$ and $q>p_0$, the inequality $q/(q-\chi)<p_0/n$ gives the assertion by \eqref{eq:strong} and the finite measure of the parameter cube. Equation~\eqref{eq:log} gives divergence at $p_0$. The bound $|Ef|\le\|f\|_1$ extends divergence to smaller positive exponents.
\end{proof}

\subsection{Relation to earlier work}
The continuous Tarry problem in \cite[Section~1.2]{BGZZ} concerns the convergence exponent of the Archimedean singular integral. Theorem~\ref{thm:main} concerns the operator on arbitrary amplitudes. Degree one and the parabola illustrate why these questions require separate statements.

The one-parameter problem goes back to Hua \cite{Hua1952}. Arkhipov, Karatsuba and Chubarikov identified the exponent $1+k(k+1)/2$ for the curve of degree $k\ge2$ and gave the multivariate upper bound $n\chi+n$ \cite{ACK}. Ikromov obtained the lower bound $\chi+1$ \cite{Ikromov}. Mockenhaupt identified the quadratic convergence exponent $2(n+1)$ by analyzing the Fourier transform with a Gaussian amplitude \cite{Mockenhaupt1996,Mockenhaupt}; see also the historical account in \cite[Section~1]{BGZZ}. For homogeneous binary forms the coefficient space is smaller, and the convergence problem has a separate history \cite{JabbarovHomogeneous,ChakhkievHomogeneous}.

Basu, Guo, Zhang and Zorin-Kranich established the convergence exponent in dimension two for every degree $k\ge2$, using the volume of a unit band of the phase \cite[Theorems~1.1 and~1.2]{BGZZ}. The alternative proof in Appendix~\ref{sec:planar} uses their stationary-set theorem. In that proof the additional estimate at the endpoint comes from a determinant whose decay after summation is integrable over the residual fibre heights. Bi and Sun proved that an $L^p$ function whose Fourier transform is supported on the Parsell--Vinogradov manifold vanishes identically when $1\le p<p_0$ \cite{BiSun}. Their conclusion applies to Fourier-supported functions more generally. Our lower bound at $p=p_0$ uses an explicit positive-measure family of phases for the specified parameter measure.

Woo's manuscripts on complete affine jets treat the three-variable convergence problem, with a division between $k\ge14$ and $2\le k\le13$. The project supplies working versions, a research index and verification records \cite{WooArchive,WooRepository}. The index identifies the results for which verification is available. We use the affine action on the complete polynomial space and give the local moment estimates used here in the text. All local estimates needed in three variables are proved below.

For another arithmetic use of the name, the Prouhet--Tarry--Escott problem concerns finite sets of integers with equal power sums; the recent Hexagon note \cite{HexPTE} studies the constant associated with an ideal solution. The associated multidimensional arithmetic system equates the sums of $x^\alpha$ of two lists of integer points. Moments of a Weyl sum on a coefficient torus count solutions to this system by character orthogonality \cite{Parsell,PPW,GuoZhang}. Corollary~\ref{cor:tarry} concerns the Archimedean singular integral for the continuous parameter measure on $[0,1]^n$.

For the moment curve $n=1$, the extension estimate at $k\ge3$ is dual to the endpoint of Bak, Oberlin and Seeger \cite[Theorem~1.1]{BOS}. See also \cite[(1.1)--(1.2)]{BOS} for the strong range and the logarithmic obstruction in dimension two, following the Kakeya argument of Beckner, Carbery, Semmes and Soria \cite{BCSS}. We include the curve in the simplex proof and give explicit tests for the parabola. For $n=2$, \cite[Corollary~1.4]{BGZZ} gives a bounded-amplitude estimate above the least even integer greater than or equal to $p_0$. The argument here allows both parities without rounding the output exponent.

\subsection{Structure of the proof}
The lower bound in Section~\ref{sec:lower} comes from polynomials close to a power of an affine equation. The main positive estimate for $(n,k)\in\mathcal G$ reduces to a local assertion. Write $v_0=0$, $v_i=e_i$ for $1\le i\le n$ and put $p=p_0$. We seek bounded open neighbourhoods $U_i$ of $v_i$ and a real number $\ell$ such that
\begin{equation}\label{eq:weighted}
 1<\ell<\frac p{n+1},\qquad
 \int_{\R^N}\prod_{i=0}^n|Eg_i|^\ell
 \lesssim\prod_{i=0}^n |A_i|
 \qquad (|g_i|\le\one_{A_i},\ A_i\subset U_i).
\end{equation}
There are two requirements in this estimate. The strict gap in the exponent pays for localization, and the full factor $|A_i|$ at each vertex permits summation of amplitudes at the critical input index.

For $k\ge3$, Sections~\ref{sec:local-global}--\ref{sec:ranges} establish the strict local product bound of Proposition~\ref{prop:strict}. Polynomial jets at the vertices assign each row to the vertices at which it vanishes to least order. Sharing tied rows reduces the total multiplicity. The argument uses semicontinuity of log canonical thresholds \cite{Mustata}, stability under parameter integration \cite{CluckersMiller2011}, the Brascamp--Lieb dimension criterion \cite{BCCT} and the broad--narrow method of Bourgain and Guth \cite{BourgainGuth}. Appendix~\ref{app:python} verifies the finite range of numerical inequalities. Section~\ref{sec:high} then marks one sample at each vertex and decomposes a polynomial sum map by its Jacobian to obtain \eqref{eq:weighted}.

For $k=2$ we have $p=2(n+1)$, so even multiplicities at every vertex leave no room for a strict inequality. In Sections~\ref{sec:multilinear} and~\ref{sec:quad} we use rotations on the fibres of the first two moments and a quantitative multilinear estimate to obtain \eqref{eq:weighted} for $n\ge2$.

Section~\ref{sec:gaussian} passes from \eqref{eq:weighted} to \eqref{eq:main}. At each frequency a maximizing Gaussian window yields $n+1$ localized integrals whose centres span a simplex. Averaging over affine frames and applying the hyperplane Radon transform gives the endpoint. This argument works directly with complex amplitudes. Sections~\ref{sec:parabola} and~\ref{sec:linear} treat the two remaining cases. Section~\ref{sec:sharp} completes the proof of Theorem~\ref{thm:main}. Section~\ref{sec:profile} computes the limiting distribution and the leading coefficient for the sharp ball. Appendices~\ref{sec:affine-haar}--\ref{sec:profile-upgrade} give alternative arguments for the constant amplitude.

For example, the binary cubic has $(N,p_0)=(9,12)$, the binary quintic has $(N,p_0)=(20,37)$ and the ternary cubic has $(N,p_0)=(19,18)$. For four parameters and degree four, $(N,p_0)=(69,60)$.

\smallskip
\noindent\textit{Status of the argument.} This is a research manuscript presenting a proposed proof. The finite verification concerns the inequalities in Appendix~\ref{app:python}; the analytic reductions are proved in the text and require mathematical review.

\section{A family concentrated near an affine hyperplane}\label{sec:lower}
In this section $n\ge1$, $k\ge2$ and $I=E\one_D$. The argument gives the necessary lower bounds for Theorem~\ref{thm:main} without using any extension estimate. For $n=1$ we interpret $\R^0$ as a single point of measure one, with $q$ constant and $c_0=0$.

Write $x=(y,t)$ with $y\in[0,1]^{n-1}$. For a large dyadic $B$ take $b\in[B,(1+\varepsilon)B]$ and an affine function $q(y)$ in a fixed open coefficient box such that $1/3<q(y)<2/3$ throughout the base. Choose the following phase modulo constants:
\begin{equation}\label{eq:ridge}
P=b(t-q(y))^k+\sum_{j=1}^{k-2}c_j(y)(t-q(y))^j+c_0(y).
\end{equation}
Here $\deg c_j\le k-j$ and every coefficient of $c_j$ is bounded by $\varepsilon B^{j/k}$. The constant term of $c_0$ is zero. We subtract $P(0,0)$ on returning to the original coordinates; this changes the integral by a constant of absolute value one.

Put $h=B^{-1/k}$. After $t=q(y)+hs$ the inner integral, divided by $h e(c_0(y))$, has phase $\theta s^k+\sum_{j=1}^{k-2}\gamma_j(y)s^j$, where $1\le\theta\le1+\varepsilon$ and $|\gamma_j|\le C\varepsilon$. Its integration interval contains $[-1/(3h),1/(3h)]$. The reference integral $A_k=\int_{\mathbb R}e(s^k)\,ds$ is nonzero: on the positive half-line its value is $k^{-1}(2\pi)^{-1/k}\Gamma(1/k)e^{i\pi/(2k)}$, by exponential damping, and the other half contributes this number or its conjugate. For $|s|>M\gg1$, the derivative of the perturbed phase is monotone on each tail and has absolute value at least $c|s|^{k-1}$. The error from the tails is uniformly $O(M^{1-k})$. First fixing $M$, then taking $\varepsilon$ small and finally $B$ large, puts all inner integrals divided by $h$ in the disk of radius $|A_k|/2$ about $A_k$. Averaging in $y$ therefore gives $|I(a)|\asymp h$ on the whole family.

Let $m_j=\binom{n-1+k-j}{n-1}$. The block of coefficients of $t^{k-1}$ is $-kbq(y)$; its Jacobian as a function of the $n$ coefficients of $q$ is $(k b)^n$ in absolute value. In descending powers of $t$ the remaining diagonal blocks for $c_j$ are identities, also in degree zero modulo constants. This proves injectivity and shows that the coefficient volume of the family is comparable to
\[
B^{1+n+\sum_{j=1}^{k-2} j m_j/k}=B^{p_0/k}.
\]
Indeed $m_k=1$, $m_{k-1}=n$, and $\sum_{j=1}^k j m_j=\chi$. The coefficient norm is $O(B)$, and different dyadic values of $B$ have disjoint $b$-intervals. Each contributes a fixed positive amount to $J_{p_0}$. Summing gives $J_{p_0}(R)\gtrsim\log R$ for large $R$. Continuity and $I(0)=1$ extend the bound down to $R=2$. For small $\delta$, choose a dyadic $B$ comparable to $\delta^{-k}$, with constant small enough to ensure $|I|>\delta$. The volume of this one family gives the distribution lower bound of Corollary~\ref{cor:moment}.

\section{From local products to global moments}\label{sec:local-global}

We work over $\mathbb F=\mathbb R$ or $\mathbb C$, writing $\kappa=1$ or $2$, respectively. Integrals over either field are taken with respect to real Lebesgue measure. For $\mathbb C$ use the phase $e^{2\pi i\operatorname{Re}P(z)}$ and holomorphic polynomials $P$. The notation $\mathcal E_f$ denotes the integral against a bounded amplitude $f$ on a fixed unit box. All polynomial coefficient spaces are taken modulo constants. A change of any of the fixed Euclidean norms only changes constants.

\subsection{Even products and degeneration}\label{sec:degeneration}

Consider even multiplicities $m_i$ on finitely many physical boxes. For each box use $m_i/2$ positive and $m_i/2$ negative samples. If $F(\mathbf x)$ denotes the vector of their signed polynomial moments, integration of the expanded product against the frequency Gaussian $G_R(a)=e^{-\pi|a|^2/R^2}$ gives the kernel
\[
R^{\kappa r}e^{-\pi R^2|F(\mathbf x)|^2},
\]
where $r$ is the dimension over $\mathbb F$ of the frequency space. In particular, any estimate for a fixed nonnegative physical majorant holds uniformly for all amplitudes dominated by it. Ball estimates imply the corresponding Gaussian estimates by dyadic summation, and the converse follows by positivity.

We will sometimes give distinct frequencies to two occurrences of a coefficient, thereby embedding the original coefficient space as a linear subspace of a larger one. Suppose $H(a)=\prod_i |\mathcal E_{f_i}(a)|^{m_i}$ has a polylogarithmic integral in balls in the larger space. Its Fourier transform has support in a fixed compact set: the physical supports are compact and only finitely many signed sums of their polynomial images occur. Choose a Schwartz function $\rho$ whose Fourier transform is one on this compact set. Since $H=H*\rho$ and $H\ge0$, integration on an affine subspace intersected with $B_R$ is bounded by the ambient integral on $B_{2R}$ times a fixed constant plus $O_M(R^{-M})$. In fact $\int_{U\cap B_R}|\rho(a-b)|\,da$ is uniformly bounded for every affine subspace $U$, and its integral in $|b|>2R$ is $O_M(R^{-M})$. The bound is uniform in the orientation of $U$. The restriction argument applies to the local products as well as to full even moments.

Here is the transfer from the initial polynomial forms at a simplex to the actual moment map. Choose rows in the phase space adapted to their least order of vanishing, after discarding separately at each vertex the constant that cancels between its positive and negative samples. Suppose that the resulting symbols give a complex local product bound with $N$ independent rows, allowing restriction from a larger model by the preceding observation. Substitute $x_{ij}=v_i+t z_{ij}$ at the vertices $v_i$ and divide each row of the signed moment map by its corresponding power of $t$. This gives a polynomial family $F_t$ with $F_0$ equal to the symbol moment map. By the positive Gaussian identity, on a neighbourhood of the origin,
\[
\big|\{\mathbf z: |F_0(\mathbf z)|\le u\}\big| \lesssim u^{2N}(1+|\log u|)^b .
\]
Thus $|F_0|^{-2c}$ is locally integrable for every $c<N$. The family of ideals generated by the components of $F_t$ has the zero section in its zero locus. Lower semicontinuity of the complex log canonical threshold along a section \cite[Theorem 4.9]{Mustata} and the invertible source and target changes relating all $t\ne0$ show that $\operatorname{lct}_{0}(F_1)\ge N$. The same reasoning works when some physical variables are left unscaled, at any fixed sample configuration in those variables for which the degree-zero rows vanish: it is then a constant section of zeros, since the unscaled degree-zero values at $z_{ij}=0$ are independent of $t$. At a point where one of those values is nonzero a sublevel estimate is automatic.

To recover the endpoint from the threshold take a log resolution of the ideal. For principalization in characteristic zero and the resulting monomial sublevel integrals see \cite{Hironaka,Lin}. In a normal-crossing chart its norm and Jacobian have monomial factors $|y^\beta|$ and $|y^\alpha|$ (square the latter in complex real-volume coordinates). The threshold bound says $\alpha_j+1\ge N\beta_j$ for each divisor meeting the relevant fibre. For real polynomials one can take a principalization over the reals and apply the complex inequality on its complexification. Integrating on the real charts therefore gives $O(u^N(1+|\log u|)^b)$, and the corresponding complex bound has $u^{2N}$. Explicitly, putting $|y_j|=e^{-v_j}$ reduces the calculation to an exponentially weighted orthant intersected with $\sum\beta_jv_j\ge\log(1/u)$; equality of a Jacobian ratio at $N$ costs at most a logarithmic factor. Returning to the Gaussian yields the required local even product bound on fixed vertex neighbourhoods. In the unscaled variables compactness and the positivity of the sample kernel permit a finite cover of all sample configurations. The principalization here concerns the ideal of components, which also handles simultaneous zeros of several moment rows.

\subsection{The affine simplex estimate}\label{sec:affine-reduction}

Let $W$ be the entire space of polynomials of degree at most $h$ in $m$ variables, modulo constants. Let $V\subset W$ be the span of a nonconstant permutation-invariant monomial downset and $w=\sum_{\alpha\in V}\alpha_1$, where the sum is over its monomial indices. The same $w$ is obtained in every coordinate. In the full case $V=W$, $w=\binom{m+h}{m+1}$. Suppose that on sufficiently small neighbourhoods of any $m+1$ affinely independent points of the physical box, the $W$ extension integrals satisfy
\begin{equation}\label{global:local}
\int G_R(a)\prod_{i=0}^{m}|\mathcal E_{f_i}(a)|^{m_i}\,da \lesssim (1+\log R)^b
\end{equation}
with prescribed even multiplicities $m_i$ and $|f_i|\le1$ supported in those neighbourhoods. Bounds and neighbourhoods may depend on the simplex. Affine equivalence for the full system permits verification at one reference simplex. Write $L=\sum_i m_i$. Then, for $p\ge L$ and $p\ge m+w$, uniformly for $|f|\le1$ on the box,
\begin{equation}\label{global:eps}
\int_{a\in V}G_R(a)|\mathcal E_f(a)|^p\,da \lesssim_{\epsilon}R^\epsilon \qquad(\epsilon>0).
\end{equation}
If $p>m+w$, this is a polylogarithmic bound directly. At equality a polylogarithmic bound still follows whenever $p$ is even. We use the real assertion primarily for $V=W$, and the general subspace assertion over $\mathbb C$.

\paragraph{Intrinsic change of coefficient volume.}
Equip each homogeneous piece of $W$ with its standard unitary-invariant symmetric-power inner product, with different degrees orthogonal. Let $v$ be the wedge of the normalized distinct monomials spanning $V$, and $\rho$ the action by linear substitution on $\bigwedge^{\dim V}W$. If $C$ is traceless Hermitian, then $\langle d\rho(C)v,v\rangle=0$. Its diagonal part acts with weight $w\operatorname{tr}C$; each off-diagonal matrix unit changes torus weight and therefore gives an orthogonal vector, or zero. The operator $d\rho(C)$ is self-adjoint, so $t\mapsto\log\|\rho(\exp(tC))v\|$ is convex by its spectral decomposition, and its derivative at zero is zero. Positive scalar matrices act with the complementary determinant character. Thus polar decomposition gives $\|\rho(A)v\|\ge |\det A|^w$ for every invertible $A$. At a real $A$ the same calculation applies by complexification. Translations preserve $V$ by downward closure and act on it by a unipotent triangular matrix. For any affine $T(y)=Ay+b$, the real volume Jacobian of $M_T:P\mapsto P\circ T\pmod{\mathbb F}$, from $V$ into its image in $W$, is consequently at least $|\det A|^{\kappa w}$; for the full space it equals this quantity. This inequality will be applied to the whole composite map from the original space $V$.

\paragraph{One subdivision.}
Fix a large integer $K$ and divide the unit box into $K^{\kappa m}$ boxes $Q$ of side $K^{-1}$. At a given frequency call $Q$ significant if $|\mathcal E_{f\mathbf1_Q}|\ge(2K^{\kappa m})^{-1} |\mathcal E_f|$. If their centres are not in a $C_m/K$-neighbourhood of a single $\mathbb F$-affine hyperplane, we can select $m+1$ significant boxes such that every choice of one point from each closure is affinely independent. Indeed, maximize the absolute simplex determinant on the centres. Every other centre has all barycentric coordinates of modulus at most one. If the least altitude of this simplex is $s$, the centres therefore lie in a hyperplane neighbourhood of width $O_m(s)$. Conversely, for $s\ge C'_m/K$ the inverse edge matrix has norm $O_m(1/s)$, so moving each vertex within its box preserves invertibility. The argument in the complex field uses a complex determinant and a complex affine hyperplane.

In this broad case $|\mathcal E_f|^p$ is bounded by a constant depending on $K$ times the local product over the chosen boxes, since $p\ge L$ and $|\mathcal E_f|\le1$ for a unit-volume box. Sum these products over the finitely many choices. For each choice compactness of the product of closures and a further finite subdivision ensure that all combinations of smaller boxes lie in admissible local neighbourhoods. At vertex $i$ use $(\sum_U |I_U|)^{m_i}\le (\#U)^{m_i-1}\sum_U |I_U|^{m_i}$ before invoking \eqref{global:local}. Denote the resulting broad sum by $B_K(f;a)$. Its integral on the frequency ball in $W$, or any image subspace by the band-limited restriction above, is $O_K((1+\log R)^{b_K})$. The same holds for Gaussian truncation by summing shells.

In the narrow case all significant boxes are contained in the union $H$ of boxes in a prescribed enlarged slab. The number of possible slabs is $O_m(K^{\kappa m})$: their real normals use $m-1$ real parameters, or their complex normals use $2m-2$ real parameters modulo phase, with $\kappa$ further parameters for displacement. Discretize at scale $K^{-1}$. The omitted integrals have total modulus at most $|\mathcal E_f|/2$. Each $H$ lies in the image of the unit box by an affine map with $\|A\|+|b|\le C_m$ and $|\det A|\le C_m/K$; use bounded tangential scales and one contracted normal coordinate (over $\mathbb F$). Thus pointwise
\[
|\mathcal E_f|^p\le B_K(f;a)+2^p\sum_H|\mathcal E_{f\mathbf1_H}|^p.
\]
Pulling a narrow integral back to the unit box gives another amplitude of modulus at most one. The variable cutoff need not have smooth boundary.

\paragraph{Iteration.}
For a branch of depth $j$, the composite map $T$ has $|\det A_T|\le(C_m/K)^j$ and $\|M_T\|\le C_{m,h}^j$. Its source volume factor is $|\det A_T|^{\kappa p}$. On changing frequency from $V$ to $M_TV$, the Jacobian bound just proved supplies the inverse factor $|\det A_T|^{-\kappa w}$, and the Gaussian is dominated by one at radius $C_{m,h}^j R$. At all nodes of depth $j$, including the slab count and the factor $2^p$ per step, the sum of integrated broad terms is at most
\[
C_K\big(C_0 K^{\kappa(m+w-p)}\big)^j (1+\log(C_{m,h}^jR))^{b_K}.
\]
Here $C_0$ is independent of $K$. After $J$ steps the unresolved terms can instead be integrated in the original frequency variables, using only the source volume: their sum is at most $R^{\kappa\dim V}(C_1K^{-\kappa(p-m)})^J$. If $p>m+w$, take $K$ fixed and large and sum the geometric series. At $p=m+w$ take $J=\lceil(\dim V+1)\log R/(w\log K)\rceil$; since $w>0$, first choosing $K$ large in terms of $\epsilon$ proves \eqref{global:eps}. The constant-space case is immediate.

\paragraph{Removing an $R^\epsilon$ loss in an even moment.}
For the constant amplitude on the box, let $U(t)$ be the volume in sample space of $|F|\le t$ with all samples in that box, for $p$ even. The Gaussian identity and \eqref{global:eps} imply $U(t)\lesssim_\epsilon t^{\kappa\dim V-\epsilon}$ for every $\epsilon>0$. The volume of this bounded semialgebraic family is a one-variable real constructible function by stability under parameter integration \cite{CluckersMiller2011}. On a sufficiently small right neighbourhood of zero, such a function is a finite sum of powers of $\log t$ times convergent Laurent--Puiseux series: use one-variable Puiseux expansion on its globally subanalytic generators, writing the logarithm of a positive generator as a rational multiple of $\log t$ plus an analytic unit term in a fractional power of $t$. The arbitrarily small power loss rules out every nonzero term with exponent below $\kappa\dim V$. Hence $U(t)\lesssim t^{\kappa\dim V}(1+|\log t|)^C$. Gaussian integration over dyadic $t$-shells proves the endpoint, and the positive-kernel comparison extends it to all bounded amplitudes on the box. The final real endpoint will follow from the weighted estimate \eqref{eq:weighted} by Section~\ref{sec:gaussian}.

\section{Initial forms at the vertices of a simplex}\label{sec:jets}
The simplex construction in this and the following sections addresses $n\ge2$, $k\ge3$. The auxiliary recursions also use lower degrees and dimensions. We give the separate two-centre proof for $n=1$ at the end of Section~\ref{sec:strict-budget}.
Set $d=n+1$. Fix a nondegenerate simplex with vertices $v_1,\ldots,v_d$ and barycentric coordinates $u_1,\ldots,u_d$, so that $\sum_i u_i=1$. Restriction to this affine hyperplane identifies homogeneous polynomials of degree $k$ in $d$ variables with polynomials of degree at most $k$ in $n$ variables. For a nonpure monomial $u^\alpha$ of degree $k$, put
\[
M(\alpha)=\max_i\alpha_i,\qquad I(\alpha)=\{i:\alpha_i=M(\alpha)\},\qquad j(\alpha)=k-M(\alpha).
\]
Its lowest order of vanishing among all the vertices is $j(\alpha)$. At $v_i$ with $i\in I(\alpha)$ its initial form in the coordinates $z_l=u_l$ for $l\ne i$ is $z^{\alpha_{\ne i}}$. At the other vertices its homogeneous part of that order is zero.

The values of a polynomial at the vertices supply another $d-1$ parameters after passage to the quotient by constants. To identify their initial forms after taking moment differences, let $r=\lceil k/2\rceil$ and take the unique polynomial $H_r$ satisfying
\[
H_r(0)=0,\qquad H_r(1)=1,\qquad H_r'(s)=c s^{r-1}(1-s)^{k-r}
\]
for some constant $c$. At a vertex different from $v_i$, the initial form of $H_r(u_i)$ is $a z_i^r$, with $a=c/r\ne0$. At $v_i$ its first nonconstant term has order $k-r+1$. For $k=2r-1$ this term is $-a(\sum_{l\ne i}z_l)^r$; for $k=2r$ it has order $r+1$. Take as a basis the nonpure monomials together with a basis of $\{\sum_i c_i H_r(u_i):\sum_i c_i=0\}$. Evaluation at the vertices first separates the second family, and the homogeneous monomial basis then gives independence of the first.

These rows stay linearly independent when only their first surviving terms are retained across all vertices. For distinct nonpure monomials the coordinate pairs $(i,\alpha_{\ne i})$ that occur are disjoint. Consider the degree $r$ rows. For odd $k$ no nonpure row contains $z_j^r$; its coefficient in a value row at $v_i$ is $a(c_j-c_i)$. For even $k$ the pure powers $z_j^r$ at $v_i$ and $z_i^r$ at $v_j$ occur in the same nonpure row, $u_i^r u_j^r$, with the same coefficient. The difference between the two coefficients of the value row is $a(c_j-c_i)$. In both cases vanishing forces all $c_i$ to be equal, and hence to be zero.

These independent symbols are the rows of the graded complex moment map at the simplex. Section~\ref{sec:degeneration} transfers its even product estimate to the original rows, over both the real and complex fields. We now estimate the graded product.

\section{Coordinate slicing over the complex numbers}\label{sec:newton}
A finite downset $V\subset\mathbb N_0^m$ contains $0$ and contains every $\beta\le\alpha$ whenever it contains $\alpha$. Suppose $V$ is invariant under permutations of the coordinates. Put $V^*=V\setminus\{0\}$, $w(V)=\sum_{\alpha\in V}\alpha_1$ and $L(V)=\max_{\alpha\in V}\|\alpha\|_\infty$. On the complex unit square $S=[0,1]+i[0,1]$, with ordinary planar Lebesgue measure, let
\[
\mathcal E_V f(a)=\int_{S^m}f(z) e^{2\pi i\,\operatorname{Re}\sum_{\alpha\in V^*}a_\alpha z^\alpha}\,dz.
\]
There is an admissible even exponent $T(V)$ for which
\begin{equation}\label{eq:newton-moment}
\begin{gathered}
\sup_{|f|\le1}\int_{\mathbb C^{V^*}}G_R(a)|\mathcal E_V f(a)|^{T(V)}\,da \lesssim_V (1+\log R)^{B(V)}, \\
T(V)\le w(V)+3(L(V)+1)^{m-1}.
\end{gathered}
\end{equation}
The bound extends to any fixed compact box: translation and diagonal dilation act triangularly on the downset and constants disappear from the absolute value.

Here is the recurrence, including its rounding convention. Use $[x]_2=2\lceil x/2\rceil$. For a constant system the exponent $2$ suffices, and for a linear system it follows from Plancherel. Write $z=(y,t)$ and let $h=\max\{s:(0,s)\in V\}$. For every nonzero $\beta$ in the projection put $d_\beta=\max\{s:(\beta,s)\in V\}$. For $m\ge2$ set
\[
\begin{gathered}
M=\max(h,1+\max_{\beta\ne0}d_\beta), \\
V_j=\{0\}\cup\{\beta\ne0:(\beta,j-1)\in V\},\quad 1\le j\le M .
\end{gathered}
\]
An admissible choice is
\[
T(V)=\max\left([w(V)+1]_2,\sum_{j=1}^M T(V_j)\right).
\]
For $m=1$ replace the sum by $2h$, and put $M=h$. In particular the last slice at exponent $h$ is omitted when it carries only a constant.

\paragraph{The separated product.}
Partition $S$ into $K^2$ squares of side $K^{-1}$. In $M$ squares $S_1,\ldots,S_M$ separated by at least $K^{-1}$, assign even multiplicities $m_j\ge T(V_j)$ with sum $T(V)$, using at least two in each nonempty group (in dimension one start with two in each group). Then
\begin{equation}\label{eq:newton-product}
\int G_R \prod_{j=1}^M |\mathcal E_V(f\mathbf1_{t\in S_j})|^{m_j} \lesssim_{K,V}(1+\log R)^B.
\end{equation}
Separate the pure $t$ coefficients from the other polynomials $Q_\beta(t)$ multiplying $y^\beta$. Expand the product and integrate first in the pure coefficients. With $\gamma(t)=(t,\ldots,t^h)$, this produces the nonnegative kernel $R^{2h}\exp(-\pi R^2|\sum_{j,l}\pm\gamma(t_{jl})|^2)$. It has uniformly bounded integral in all sample variables $t_{jl}$. Indeed, keep one positive variable in each of $h$ distinct squares, freeze the other variables, and change to the $h$ power sums. The absolute real Jacobian is $|h!\prod_{i<j}(t_i-t_j)|^2$, bounded away from zero. Newton's identities recover the unordered roots and the squares recover their order.

For fixed $t_{jl}$ apply the arithmetic--geometric mean inequality within each group to its $m_j$ absolute slice factors. It suffices to keep one representative $s_j$ from each group, with multiplicity $m_j$. Use the Newton coordinates
\[
Q_\beta(t)=\sum_{i=1}^{d_\beta+1}v_{\beta,i}\prod_{l<i}(t-s_l).
\]
The coefficient change is unitriangular with uniformly bounded norm and inverse norm. On a ball of radius $A$ in the original nonpure coefficients, enlarge the transformed domain to a product of boxes of radius $O_V(A)$. Integrate the blocks in reverse order. At the $i$-th step the independent coefficients are precisely $(v_{\beta,i})_{\beta\in V_i^*}$. Their multiplier in $Q_\beta(s_i)$ is $\prod_{l<i}(s_i-s_l)$ and is bounded away from zero. All earlier slices are independent of this block, while the other phase terms in the current slice are fixed and can be absorbed in its bounded amplitude. The inductive estimate therefore applies, uniformly in the samples. The product of the logarithmic factors has a finite exponent. Dyadic frequency shells recover the Gaussian in the nonpure coefficients and give \eqref{eq:newton-product}. For $m=1$ only the power-sum change of variables is needed.

\paragraph{The narrow contribution.}
Call a square significant if the corresponding absolute integral is at least $|\mathcal E_V f|/(2K^2)$. If $M$ separated significant squares exist, apply \eqref{eq:newton-product}. Otherwise a maximal separated family shows that only $O(M)$ squares are significant, and their integrals account for at least half the absolute value of the sum. On any such square the substitution $t=s+u/K$ contributes $K^{-2}$ in physical volume and has real coefficient Jacobian $K^{-2w(V)}$. There are $K^2$ choices for the square. Writing $M_V(R)$ for the left side of \eqref{eq:newton-moment}, the resulting inequality is
\[
M_V(R)\le C_{K,V}(1+\log R)^B+ (C M)^p K^{2(1+w(V)-p)}M_V(C_0R),\qquad p=T(V),
\]
where $C_0$ is independent of $K$. For $p>w(V)+1$ the trivial bound $M_V(R)\lesssim R^{2|V^*|}$ and a sufficiently large fixed $K$ give a convergent geometric iteration. At equality stop at depth $J=\lceil(2|V^*|+1)\log R/(2(p-1)\log K)\rceil$. Measured in the original frequency ball, the unexpanded remainder is $O(C_1^J R^{2|V^*|}K^{-2(p-1)J})$ by the physical volumes of the pieces. The broad terms grow by at most a factor $C_2^J$ times a polynomial in $J+\log R$. Choosing $K$ for each $\varepsilon$ gives $O_\varepsilon(R^\varepsilon)$. For even $p$ the Gaussian expansion with indicator amplitude is a real-polynomial sublevel problem on a compact semialgebraic set. Simultaneous resolution of the ideal and the boundary gives powers and logarithms; the estimates for every $\varepsilon$ exclude a positive power. Positivity then gives \eqref{eq:newton-moment} for arbitrary bounded amplitudes.

For $m=1$ this gives $T(V)\le w(V)+3$. In higher dimensions $M\le L(V)+1$ and $\sum_j w(V_j)=w(V)$ by summing along the $t$-fibres with the weight of an uncut coordinate. Induction proves the size bound in \eqref{eq:newton-moment}. Equally, for $h_0=\max_{\alpha\in V}|\alpha|$ the excess is bounded by $3\binom{h_0+m-1}{m-1}$ by summing the degree bounds $h_0-j+1$ in the successive slices. Any stronger admissible input can be used at any node of this recursion.

\section{Mixed moments for the vertex systems}\label{sec:prefix}
Write $d=n+1$ and $r_0=\lceil k/2\rceil$. At a fixed vertex, a barycentric monomial with pivot exponent $a=k-|\beta|$ contributes a leading monomial $z^\beta$ precisely when $a\ge\max_i\beta_i$. Its coefficient occurs at $1+\#\{i:\beta_i=a\}$ vertices. For $1\le s\le d$ put
\[
A_s=\{0\}\cup\{\beta\in\mathbb N_0^n:\ a=k-|\beta|\ge\max_i\beta_i, \quad 1+\#\{i:\beta_i=a\}\le s\}.
\]
These sets are symmetric and downward closed. Decreasing any nonzero entry strictly increases $a$ and makes the pivot the unique maximum. For even $k$, enlarge every $A_s$ to $D_s=A_s\cup\{\beta:|\beta|\le r_0\}$, allowing the bottom rows to vary independently at the different vertices. Remove their former shared coordinates. The resulting enlargement contains the original linear symbol space by the injectivity proved in Section~\ref{sec:jets}. For odd $k$, put $D_s=A_s$ for $s<d$ and $D_d=A_d\cup\{\beta:|\beta|\le r_0\}$. Give the $n$ vertex-value parameters sharing number $d$. At vertex $i$, the coefficients of the additional pure powers are a common nonzero multiple of $c_j-c_i$ for $j\ne i$. These differences are independent coordinates on the vertex-value space modulo constants. Other entries of the value symbols may be absorbed into the existing local rows. Thus all the prefix coordinates present at a given vertex are independent, including the last prefix.

\paragraph{A mixed-norm criterion.}
Put $q_s=1/s-1/(s+1)$ for $s<d$ and $q_d=1/d$. Suppose the full local monomial family $D_s\setminus\{0\}$ has a polylogarithmic complex moment at the even integer $t_s$, uniformly in bounded amplitudes. Set
\[
x=\sum_{s=1}^d q_s t_s,\qquad m=2\lceil x/2\rceil .
\]
The complex local product with $m$ samples per vertex is polylogarithmically bounded. In particular, $dm\le p_0$ suffices for \eqref{global:eps} at $p=p_0$. The strict inequality used in Section~\ref{sec:high} is proved in Section~\ref{sec:strict-budget}. For the inductive complex complete system one can always take the even moment $\max(dm,2\lceil p_0/2\rceil)$.

Indeed, truncate every coefficient at radius $R$. Use H\"older in each variable shared by $s$ vertices, assigning its $s$ factors exponent $s$. Treat successive groups in order of increasing sharing number. This bounds the product integral by a product of iterated norms, with innermost exponent $1$ and outermost exponent $d$. For a given vertex, factor $|I|^x=\prod_j (|I|^{t_j})^{q_j}$. In mixed H\"older give the $j$th unpowered factor exponent $1$ in groups $s\le j$ and $\infty$ in groups $s>j$; this is admissible since $\sum_{j\ge s}q_j=1/s$. Its bound is the supremum, over the fixed higher coefficients, of the $t_j$th moment on the first $j$ groups. The higher coefficients give an amplitude of modulus at most one. The prefix variables are independent coordinates in the full $D_j$ space, or on a fixed linear subspace of it; thickness at unit scale gives the same upper bound on a subspace for the even moments. Normalize the vertex measure to have mass at most one, so that $|I|^m\le |I|^x$. The conclusions follow from the threshold transfer and broad--narrow argument. If the complex narrow threshold is attained with equality, the iteration followed by Gaussian comparison and resolution works as in Section~\ref{sec:newton}.

At any ordinary slicing node one can use an admissible even moment for the complete system of the same dimension and of degree $\max_{\alpha\in V}|\alpha|$, by the same thickness argument. The dimension decreases under slicing; at any vertex of a complete system the degree decreases. Thus the two operations permit induction on dimension and degree. In one dimension the complete degree $a$ system admits the least even integer at least $\max(2a,1+a(a+1)/2)$ by Section~\ref{sec:newton}, and degree one admits moment two by Plancherel.

\paragraph{Counting the shared weights.}
Put $H=\binom{k+n}{n}$ and $\chi=kH/d$. Give the weak compositions $\alpha$ of $k$ into $d$ parts equal mass, and set $M=\max_i\alpha_i$. The weights and the projection counts satisfy
\begin{align*}
B:=\sum_{s=1}^d q_s w(A_s)&=\frac{1}{nd}\sum_{|\alpha|=k}(k-M), &\frac{\chi}{d}-B&=\frac H{nd}(\mathbb E M-k/d),\\
\sum_{s=1}^d q_s |\pi^b A_s|&= \frac1{d-b}\binom{k+n-b}{n-b}, &0&\le b\le n.
\end{align*}
Indeed, a row with $j$ maximal entries receives weight $\sum_{s\ge j}q_s=1/j$ at each corresponding vertex. Summing its local degrees over those vertices gives $k-M$; coordinate symmetry supplies the factor $1/n$. For the projection count set the $b$ forgotten entries equal to zero by downward closure, and average over the remaining $d-b$ vertices. In passing from $A_s$ to $D_s$ the averaged weight increases by $\epsilon r_0$ and the averaged projection count by $\epsilon(n-b)$, where $\epsilon=1/2$ for even $k$ and $\epsilon=1/d$ for odd $k$. In the even case the only change is moving $r_0e_i$ from sharing number two to one. In the odd case those rows first appear in the final prefix.

We use three elementary lower bounds on $\mathbb E M$:
\[
\mathbb E M\ge1,\qquad \mathbb E M\ge2-\binom{d}{k}/H,\qquad \mathbb E M\ge\frac{3k}{2d}.
\]
The second counts compositions with $M=1$, with $\binom{d}{k}=0$ for $k>d$. For the third, draw a uniform probability vector $U$ on the $(d-1)$-simplex, then draw $k$ independent samples from $U$. The multinomial counts are uniform over weak compositions by the Dirichlet integral. Conditional Jensen gives $\mathbb E M\ge k\mathbb E\max(U_1,U_2)$. Given $U_1+U_2$, its split fraction is uniform on $[0,1]$, and the expectation of its larger share is $3/4$. Since $\mathbb E(U_1+U_2)=2/d$, the claim follows.

\section{The initial degrees}\label{sec:seed}

Write $d=n+1$, $[x]_2=2\lceil x/2\rceil$, and $P_j(n)=[n+\binom{n+j}{j-1}]_2$ for $j\ge2$. We use $L_j(n)$ for a total number of samples sufficient for the local simplex estimate of degree $j$. These are different quantities: the separate vertex multiplicities are even, although the real exponent at which we shall use their product may be odd. We prove that $L_j(n)\le p_0(n,j)$ for $j=3,4,5$ and give the auxiliary estimates used in the recursion. In every complex integral below Lebesgue measure means measure in the real and imaginary parts.

\subsection{Quadratic integrals}
Consider a complex symmetric $n\times n$ matrix $A$ and $\ell\in\mathbb C^n$. For the phase $\operatorname{Re}(z^tAz+\ell^tz)$, the modulus of the integral against $g(z)=e^{-|z|^2}$ is
\[
C_n\prod_{j=1}^n(1+s_j^2)^{-1/2} \exp\left(-\frac14\sum_j\frac{|\ell'_j|^2}{1+s_j^2}\right),
\]
where $s_1\ge\cdots\ge s_n$ are the singular values of $A$ and $\ell'$ is a unitary transform of $\ell$. This follows by unitary congruence to $\operatorname{diag}(s_1,\ldots,s_n)$ and two real Gaussian integrals in each coordinate; a fixed frequency normalization does not affect any estimate below. Integrating its $q$th power in $\ell$ gives a multiple of
\[
\det(I+A^*A)^{-(q-2)/2}.
\]
The volume element for the unitary congruence decomposition is, up to a constant,
\[
\prod_j s_j\prod_{i<j}(s_i^2-s_j^2)\,ds\,dU.
\]
Indeed, at a diagonal matrix, an off-diagonal skew-Hermitian infinitesimal rotation contributes the factors $|s_i-s_j|$ and $s_i+s_j$ on its two real coordinates, and a diagonal rotation contributes $2s_j$. The repeated or zero singular value sets have measure zero. For $q=2n+2$, bound each $s_i^2-s_j^2$ by $s_i^2$ and drop the ordering. The resulting $j$th one-dimensional density is bounded by $s_j^{1+2(n-j)}(1+s_j^2)^{-n}$ on $[0,CR]$. Only the first factor gives a logarithm. On real symmetric matrices, orthogonal diagonalization gives $\prod_{i<j}|s_i-s_j|$ for the signed eigenvalues; order their absolute values and use $|s_i-s_j|\le2|s_i|$ for $i<j$. The corresponding density is bounded by $|s_j|^{n-j}(1+s_j^2)^{-n/2}$ and again only $j=1$ contributes a logarithm. These computations give $O(1+\log R)$ in either field for the quadratic exponent $2n+2$. To pass from $g$ to any bounded amplitude on a fixed box, use a Gaussian cutoff in frequency, expand the even moment, and dominate the amplitude by a multiple of $g$ in the resulting nonnegative Gaussian kernel. Dyadic summation passes between the Gaussian and ball estimates.

\subsection{A joint rank estimate for cubics}\label{sec:seed-cubic}

The linear symbols of the cubic simplex are the independent $u_i^2u_j$, $i\ne j$, in barycentric coordinates. The remaining symbols come from the squarefree triple products and the vertex values. Indeed, taking $3u_i^2-2u_i^3$ for the latter, the quadratic value symbol at vertex $i$ is $3\sum_{j\ne i}c_jz_j^2-3c_i(\sum_{j\ne i}z_j)^2$. After fixed rescalings the full quadratic matrices are
\[
(A_i)_{jj}=c_j-c_i,\qquad (A_i)_{jl}=t_{ijl}-c_i\quad(j\ne l), \qquad j,l\ne i,
\]
where $t_{ijl}$ is indexed by an unordered triple. Common translation of all $c$'s and $t$'s is the entire kernel; fix one $c_i=0$. The dimension of the resulting parameter space is $D=d-1+\binom d3$. Gaussian domination at even local multiplicities $m_i$ and integration in the independent linear frequencies reduce the estimate to
\begin{equation}\label{seed:det}
\int_{|(c,t)|\le R}\prod_{i=1}^d \det(I+A_i^*A_i)^{-b_i/2}\,dc\,dt \ \lesssim\ (1+\log R)^C,\qquad b_i=m_i-2 .
\end{equation}

\paragraph{Bordering a matrix.}
Let $\mathcal R=K[\tau]/(\tau^h)$, where $K$ is a field of characteristic zero, and write $l(A)=\dim_K\operatorname{im}A$. For a symmetric matrix of size $s$, consider
\[
A'=\begin{pmatrix}A&b\\ b^t&w\end{pmatrix},\qquad e=\dim_K\mathcal R[b]\ \text{ in }\operatorname{coker}A, \qquad \Delta=l(A')-l(A).
\]
Then $\Delta\ge2e$. The old columns in $A'$ span $U=\{(Ax,b^tx):x\in\mathcal R^s\}$, of length $l(A)+e$. In fact the annihilator of the ideal $b^t\ker A$ equals the annihilator of $[b]$ since $(\ker A)^\perp=\operatorname{im}A$ by Smith normal form and symmetry. Thus $b^t\ker A=\tau^{h-e}\mathcal R$. The last column modulo $U$ projects onto $\mathcal R[b]$, contributing at least a further $e$. For fixed $A,e$ all possible $b$ belong to the inverse image of $\operatorname{coker}(A)[\tau^e]$, a space of dimension at most $l(A)+se\le l(A)+s\Delta/2$. For fixed $A,b,\Delta$ the choices of $w$ have dimension at most $\Delta$. Indeed the last column modulo $U$ has cyclic length $f=\Delta-e$, so that for any two choices $w,w'$ one has $\tau^f(w-w')\in b^t\ker A$. This fixes $w$ modulo $\tau^{\max(0,h-\Delta)}$. These dimension estimates also bound the conditional transcendence degrees at a generic point.

\paragraph{Revealing the vertices.}
Consider a stratum $\mathcal S_h\subset\mathcal R^D$ where all $l_i=l(A_i)$ are fixed. Subdivide by the lengths of principal blocks and the integers $e$ above, and take a generic point of each irreducible component. In a given vertex order, use the first vertex for the normalization of the $c$'s. On insertion of vertex $v$, each new $t_{ijv}$ occurs in the two previously present rows indexed by $i,j$, up to a translation by known scalars. The conditional transcendence degree of the entire list of triple parameters (including their $\tau$ coefficients) is at most half the sum for those rows. To see this, order the scalar coordinates and telescope their conditional transcendence degrees. Conditioning only on preceding coordinates in a row can only increase a term, and each coordinate occurs twice. After these triples are exposed, $c_v-c_i$ supplies the entry $w$ at every old vertex. Its conditional dimension is bounded by the average of the bounds $\Delta_i$ there. Hence the charge at an old vertex $i$ having $s$ other old neighbours is at most
\[
\tfrac12 l_s+\tfrac{s}{4}\Delta_{s+1} +\frac{\Delta_{s+1}}{s+1},\qquad \Delta_{s+1}=l_{s+1}-l_s ,
\]
where $l_s$ denotes the image length in its first $s$ neighbours.

Condition on the relative order of the $n$ other vertices. Under uniform insertion of $i$, the displayed charge is incurred with probability $(s+1)/d$. Summing over $s$ and using $\sum_{s=0}^{n-1}(s+1)(l_n-l_s) =\sum_{s=0}^{n-1}(s+1)(s+2)\Delta_{s+1}/2$ gives an expected charge
\[
\frac n4 l_i+ \frac1d\sum_{s=0}^{n-1}\left(1-\frac{s+1}{2}\right)\Delta_{s+1} \le \left(\frac n4+\frac1{2d}\right)l_i .
\]
Alternatively, designate vertex $j$ as last and randomly order the remaining $n$. Before $j$ is inserted, their expected charges are at most $((n-1)/4+1/(2n))l_i^-$ with neighbour $j$ omitted. Adding the last step gives coefficients $d/4+1/(2n)$ on $l_i^-$ and $(n-1)/4+1/n$ on $l_i-l_i^-$. The former is the larger. Vertex $j$ pays nothing. Changes of the gauge vertex preserve all lengths and the dimension of the parameter space. Averaging the designated vertex with probabilities $\lambda_i$ proves both estimates
\begin{equation}\label{seed:charges}
\dim\mathcal S_h\le \left(\frac n4+\frac1{2d}\right)\sum_i l_i,\qquad \dim\mathcal S_h\le C_*\sum_i(1-\lambda_i)l_i,\qquad C_*=\frac d4+\frac1{2n}.
\end{equation}

\paragraph{From lengths to determinant integrals.}
We give the argument since a rank estimate for ordinary matrices alone would not account for their orders of contact with the lower rank loci. Suppose $\dim\mathcal S_h\le\tfrac12\sum b_i l_i$ for all lengths and strata. Simultaneously principalize the nonzero ideals of $r$-minors of the $A_i$ over the compact unit ball in the parameter space, with the $0$-minor equal to $1$. In a local normal-crossing chart their norms are comparable to $|u^{\beta_{ir}}|$; the complex Jacobian has modulus comparable to $|u^a|$. We claim that for every $v\ge0$ on the coordinates of the divisors of the chart,
\begin{equation}\label{seed:weight}
D-\sum_j(a_j+1)v_j- \tfrac12\sum_i b_i\max_r(r-\beta_{ir}\cdot v)\le0 .
\end{equation}
For rational $v$ choose $h$ with $s=hv$ integral. Take arcs with orders $s_j$ along the divisors and generic remaining coordinates. In length-$H$ jets, with $H>h+\sum(a_j+1)s_j$, this set has dimension $HD-\sum s_j$. The differential of the induced map on jets is given by its Jacobian matrix modulo $\tau^H$; since the determinant has order $a\cdot s<H$, Smith form gives kernel dimension $a\cdot s$. Its restriction to the indicated jet locus has kernel of no larger dimension. Projection of the image to length $h$ therefore has dimension at least $hD-\sum(a_j+1)s_j$. Along every such arc, the determinantal divisors give $l_i=\max_r(hr-\beta_{ir}\cdot s)$ by Smith form (zero minors are omitted). Comparison with the stratum bound proves \eqref{seed:weight}; continuity gives the real weights. Charts are taken at a point of the intersection of their indicated divisors, so the prescribed contact orders can be realized.

Substitute $(c,t)=Ry$ in \eqref{seed:det}. By Cauchy--Binet the determinant is comparable to $\max_r R^{2r}|u^{\beta_{ir}}|^2$ on each chart. Putting $|u_j|=R^{-v_j}$ leaves a factor bounded by a power of $\log R$ and an integral of $R$ raised to twice the left-hand side of \eqref{seed:weight}. The exponent is nonpositive, and is at most $-\sum(a_j+1)v_j$ when this sum exceeds $2D+2$, by the $0$-minor. This proves \eqref{seed:det}.

\paragraph{Integer allocations.}
For $n=4q+2,4q+3$ take all $m_i=2q+4$ and use the first inequality of \eqref{seed:charges}. For $n=4q$ or $4q+1$, $q\ge1$, take low multiplicity $2q+2$ on $l=2q+1$ or $q+1$ vertices, respectively, and $2q+4$ on the rest. In the second inequality choose the last vertex uniformly among the low vertices. The required inequalities are $q+1\ge C_*$ and $l(C_*-q)\le C_*$, which follow on substituting the two stated values of $l$. In every case $\sum m_i\le d(n+6)/2=p_0(n,3)$, all multiplicities are at least four, and the stratum bound required above holds. The case $n=2$ is also covered (three multiplicities four).

For subsequent upper bounds one may use any better feasible total $L_3$. An explicit set of choices is as follows. Put $c=C_*$ and $u=\lfloor c\rfloor$. In addition to $d[2+n/2+1/d]_2$, furnished by the first inequality of \eqref{seed:charges}, take multiplicities $2+2u$ on at most $\min(d,\lfloor c/(c-u)\rfloor)$ vertices and $2+2\lceil c\rceil$ elsewhere; if $u=c$ all the vertices may take $2+2u$. Finally, if $t=\lceil(d-1)c\rceil\le du$, distribute $t$ units among $d$ vertices, at most $u$ each, and use $m_i=2+2t_i$. The last two constructions satisfy $\sum_i(1-(m_i-2)/(2c))_+\le1$, precisely the existence condition on the $\lambda_i$ in \eqref{seed:charges}.

\subsection{Quartics: diagonal frequencies on the edges of a simplex}

The cubic symbols of a quartic simplex are indexed by squarefree quadruples, each incident to four vertices. The private off-diagonal quadratic entries at vertex $i$ come from $u_i^2u_ju_l$. The diagonal entries at $i,j$ contain the common coefficient of $u_i^2u_j^2$. Taking $3u_i^2-2u_i^3$ as representatives of the values gives diagonal coefficients $x_{ij}=s_{ij}+c_j-c_i$ with $s_{ij}=s_{ji}$, after a fixed normalization. The off-diagonal corrections are absorbed in the private frequencies. Put $b_{ij}=s_{ij}+c_i+c_j$ and $v_i=-2c_i$, so that $x_{ij}=b_{ij}+v_i$. Choose the representative of $b$ of mean zero on the edges, leaving $v_i$ as independent private variables. After integration in $v_i$, the relevant argument is $\pi_i b=[(b_{ij})_{j\ne i}]\in\mathbb C^{d-1}/\mathbb C\mathbf1$: one can subtract the star mean from the incident $b$'s, translate $v_i$ by this amount, and enlarge its truncation interval by a fixed factor. All parameters remain in boxes of size $O(R)$.

The maps $\pi_i$ from edge values modulo constants satisfy the linear Brascamp--Lieb inequality with common weight $\lambda=(d+1)/(2d)$. Indeed, $\binom d2-1=\lambda d(d-2)$. For the dual dimension condition, let $W$ be a subspace of the dual of the source and put $W_i=W\cap\operatorname{im}\pi_i^*$. The latter consists of vectors supported on the $i$th star with zero sum. In the kernel $Z$ of summation $\bigoplus W_i\longrightarrow W$, the coefficients on either side of an edge are opposites. They may be viewed as a skew edge assignment whose sum at each vertex vanishes. On deleting any vertex $j$, the surviving edges determine the entire assignment: the value of a missing edge follows from the zero sum at its other endpoint. Project $Z$ on the surviving individual stars. Each surviving edge belongs to two such stars, so that the coordinate rank inequality used above gives $2\dim Z\le\sum_{i\ne j}\dim W_i$. Averaging over $j$ implies $\dim W\ge\lambda\sum_i\dim W_i$. The same proof applies to real subspaces after replacing each complex edge by its two real coordinates. The Brascamp--Lieb dimension theorem \cite{BCCT} gives the assertion.

Let $T_0$ be an admissible even moment for the system of all linear and all off-diagonal quadratic terms together with a common diagonal, $T_1=2n+2$ for the full quadratic system, and $T_2=Q_n$ for the full quadratic system with all squarefree cubic terms adjoined. At each vertex the integration exponents for the successive blocks (private, star, quadruple) are $1,1/\lambda,4$. Applying the star inequality for the second block and coordinatewise H\"older for the third thus requires the following even vertex multiplicity:
\begin{equation}\label{seed:quartbudget}
m=\left[(1-\lambda)T_0+(\lambda-1/4)T_1+T_2/4\right]_2 .
\end{equation}
Indeed the three coefficients are the successive differences of the reciprocals of the block exponents, and the partial integrals of the corresponding prefixes are bounded by the three stated moments, uniformly in their remaining phase coefficients.

\paragraph{Two restrictions of the quadratic matrix integral.}
The admissible exponents for the common-diagonal and the zero-diagonal systems in $n\ge2$ variables, with the linear frequencies retained, are respectively
\begin{equation}
\begin{aligned}
D_n&=\left[\max_{1\le r\le n} \left(2n+3-r-\frac{2(n-1)}r\right)\right]_2, \\
H_n&=\left[\max_{2\le r\le n} \left(2n+3-r-\frac{2n}r\right)\right]_2 .
\end{aligned}\label{seed:hurdles}
\end{equation}
For $n=1$ use $D_1=4,H_1=2$. To prove these claims, write the common diagonal as $a$, let $S\le\|A\|<2S$, and consider the integrand $F(A)=\prod_i(1+s_i(A))^{-(q-2)}$ resulting from Gaussian integration in the linear frequencies. If a two-dimensional principal minor has modulus $\ge c_n S^2$, take that principal block $P$ and set $h=2$. Otherwise $|a|\asymp S$ and all off-diagonal entries have modulus $\asymp S$, since $|a^2-A_{ij}^2|<c_nS^2$ and at least one entry has size $\gtrsim_n S$; take $P=(a)$, $h=1$. In either case $\|P\|\lesssim S$, $\|P^{-1}\|\lesssim S^{-1}$. Writing
\[
A=\begin{pmatrix}P&B^t\\ B&C+BP^{-1}B^t\end{pmatrix}
\]
gives $F(A)\lesssim S^{-h(q-2)}F(C)$ by a congruence with uniformly bounded condition number. The off-diagonal entries of $C$ are still free variables. Its diagonal entries are $C_{jj}=a-B_jP^{-1}B_j^t$. When $h=1$, $|B_j/a|\asymp1$, so this map on $B_j$ has bounded inverse Jacobian and multiplicity at most two. When $h=2$, rescale $P,B_j$ by $S$: the nondegenerate complex quadratic form in $B_j/S$ has bounded coefficients and a uniformly bounded inverse matrix. A linear change with both norms bounded writes it as $uv$. On a fixed complex bidisc the pushforward under $uv$ has density $O(1+\log^+(C/|uv|))$, by integrating $|u|^{-2}$ over the admissible annulus. The rows $B_j$ are independent. After undoing the scaling the logarithmic factor is $1+\log^+(CS/|C_{jj}-a|)$. Off the sets $|C_{jj}-a|<S^{-M}$ their product is $O((1+\log S)^{n})$. On their union one can use $F(C)\le1$: one complex coordinate has area $O(S^{-2M})$ up to logarithms; the other coordinates and the Jacobian factors have a fixed polynomial bound in $S$. Taking $M$ sufficiently large makes this contribution $O(S^{-1})$.

There are $1+\binom h2$ free complex parameters in $P$ and $h(n-h)$ in $B$, of which $n-h$ have been turned into diagonal variables of $C$. The power of $S$ outside the full symmetric $(n-h)$-dimensional matrix integral is therefore
\[
2(1+\tbinom h2)+2(h-1)(n-h)-h(q-2) =h(2n+3-q-h)-2(n-1).
\]
The full symmetric integral over $\|C\|\lesssim S$, by the singular value density above and ordered dyadic shells, is bounded by a logarithmic power times $S^{\max_{0\le j\le n-h}j(2(n-h)+3-q-j)}$. To see the exponent, the shell radii $s_i\asymp2^{v_i}$, with radii $<1$ assigned zero, give the linear exponent $\sum_i(2(n-h-i)+4-q)v_i$; on ordered radii $0\le v_{n-h}\le\cdots\le v_1\le\log_2(CS)$, its maximum is attained on a prefix. The resulting total exponent is bounded by $\max_{h\le r\le n}r(2n+3-q-r)-2(n-1)$. This proves the first formula in \eqref{seed:hurdles}. For zero diagonal a largest off-diagonal entry supplies a good $2\times2$ block, with one fewer complex parameter in $P$. The same proof gains two powers of $S$ and uses only $r\ge2$. Fixed diagonal differences enter as a bounded modulus-one amplitude, so the private frequency estimate is uniform in these differences.

\paragraph{The squarefree cubic subsystem.}
For the system defining $Q_n$, let $w_n=n+2+\binom{n-1}{2}$. Under Newton slicing the two nonconstant children are the same system in $n-1$ variables and the zero-diagonal quadratic system there. The coordinate weight is $w_n$. The symmetric-subspace estimate provides an alternative bound using the full cubic simplex. Thus we may choose
\begin{equation}\label{seed:Q}
Q_1=4,\quad Q_n=\min\big\{ \max([w_n+1]_2,Q_{n-1}+H_{n-1}), \max([w_n+n]_2,L_3(n))\big\}.
\end{equation}
A missing binomial coefficient is zero. In \eqref{seed:quartbudget} use $T_0=D_n$. Alternatively promote every diagonal to a private variable, giving $L_4(n)\le d[(3P_2(n)+P_3(n))/4]_2$. In dimension two there is no squarefree cubic symbol and $L_4(2)\le18$. For $n\ge26$ the last display bounds each multiplicity by $(n^2+19n+36)/8$ (the numerator before division by four is even). The difference between $24p_0(n,4)$ and $3d(n^2+19n+36)$ equals $n^3-24n^2-37n-12>0$ there.

\subsection{Quintics}
Let $V_n$ be the moment used for the full cubic system together with all squarefree quartic monomials. Its Newton children are the same system, the system of \eqref{seed:Q}, and a linear system, all in $n-1$ variables. Its weight is $w'_n=\binom{n+3}2+\binom{n-1}3$. We can consequently take
\[
V_1=8,\qquad V_n=\min\{P_4(n), \max([w'_n+1]_2,V_{n-1}+Q_{n-1}+2)\}.
\]
At a quintic vertex, the private symbols consist of the quadratic system and the squarefree cubics: the corresponding maximal barycentric exponent is unique. A pair of maxima equal to two gives shared cubics; five maxima equal to one give squarefree quartics shared by five vertices. The value symbols occur in local degree three and may be deferred to the last block. Thus the first sharing prefix has budget $Q_n$, prefixes two through four have budget $P_3(n)$, and the full prefix has budget $V_n$. For $d\ge5$ this gives
\[
L_5(n)\le d[Q_n/2+3P_3(n)/10+V_n/5]_2.
\]
For $d<5$ use $d[(Q_n+P_3(n))/2]_2$. Enlarging the first four prefixes to the cubic system also gives $L_5(n)\le d[(4P_3(n)+P_4(n))/5]_2$. For $n\ge26$ the resulting condition $L_5(n)\le p_0(n,5)$ follows from $n^4-18n^3-193n^2-270n-96\ge0$: the left side at $n=u+26$ equals $u^4+86u^3+2459u^2+23494u+3024$. In passing to this polynomial use $5[(4P_3+P_4)/5]_2\le4P_3+P_4+8$ since $P_3,P_4$ are even.

For clarity, the following are the margins $p_0(n,j)-L_j(n)$ obtained by the displayed recursions and the best of the stated alternatives. They give the remaining finite checks without a cutoff depending on an unspecified constant.
\begingroup\setlength{\arraycolsep}{4pt}
\[
\begin{array}{c|rrrrrrrrrrrr}
n&2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
j=4&4&6&10&5&14&12&12&15&22&34&26&21\\
j=5&7&17&20&23&42&70&75&110&143&175&182&217
\end{array}
\]
\[
\begin{array}{c|rrrrrrrrrrrr}
n&14&15&16&17&18&19&20&21&22&23&24&25\\ \hline
j=4&20&24&34&51&76&110&112&77&184&260&250&247\\
j=5&230&316&357&420&513&685&826&935&1150&1490&1775&2002
\end{array}
\]
\endgroup
Only $2$--$5$ enter as initial degrees. At $n=1$ the Newton rule for degree $h$ is $[\max(2h,1+h(h+1)/2)]_2$; in particular it supplies the initial values for $Q_n,V_n$. The preceding local estimates therefore also provide the even complex moments required when a slice has only one or two free variables.

\section{A two-centre decomposition}\label{sec:binary}

We work over $\mathbb C$ throughout this section. We will also use the coordinate slicing argument of Section~\ref{sec:newton} for downsets without permutation symmetry. In the recurrence one then uses the weight of the sliced coordinate in the narrow term. The separated product uses only downward closure. The common-weight size bound is needed only in the symmetric case. Let $D\subset \mathbb N_0^n$ be a finite downset containing $0$. Write $w_j(D)=\sum_{\alpha\in D}\alpha_j$ and let $T(D)$ denote the least admissible even exponent for the localised complex moment with arbitrary bounded amplitude. Set $T(\{0\})=0$ when a factor has no frequency variables. Put $[x]_2=2\lceil x/2\rceil$. A downset is called balanced if it is permutation invariant and is closed under the transfer of one unit from a coordinate to another whose value is smaller by at least two. Each of the sets $D_s$ arising from the barycentric filtration is balanced. A transfer keeps the degree fixed and can only decrease the maximum or the number attaining the allowed maximum. Adjoining a complete lower degree preserves this property. Write $w(D)$ for the common coordinate weight of such a downset.

\subsection{The two branches}
Choose a splitting coordinate $t$, denote the other variables by $y$, and choose distinct centres $a,b$ for $t$. For $\beta\ne0$ the coefficients of $y^\beta$ run through a complete polynomial of some degree $h_\beta$ in $t$. Use the basis
\[
y^\beta(t-a)^j(t-b)^{h_\beta-j},\qquad 0\le j\le h_\beta .
\]
These polynomials are linearly independent by their distinct orders at $a$. Write $t=a+u z$ and $t=b+u z$ at the respective centres and divide each row by $u^{\min(j,h_\beta-j)}$. The limiting row has symbol $y^\beta z^{\min(j,h_\beta-j)}$, up to a nonzero constant, at the centre where that order occurs. If the orders agree, the row occurs at both centres. For the pure $t$ terms, modulo constants, take primitives of $(t-a)^j(t-b)^{h-1-j}$, $0\le j<h$, where $h$ is the pure $t$ degree. Constants cancel separately at the two centres in the even moment difference. The orders of the pure symbols are therefore $1+\min(j,h-1-j)$.

Let $D_-$ consist of the private symbols at one centre and $D_+$ of the private and shared symbols at the other. For rows with $\beta\ne0$ these are, respectively, the odd and even sections
\[
(\beta,r)\in D_-\ \Longleftrightarrow\ (\beta,2r+1)\in D, \qquad (\beta,r)\in D_+\ \Longleftrightarrow\ (\beta,2r)\in D.
\]
Their pure $z$ degrees are $\lfloor h/2\rfloor$ and $\lceil h/2\rceil$. Thus the actual support differs from the corresponding parity section by at most one additional top pure power on this axis. Both supports are downsets.

The bound furnished by this split is
\begin{equation}
T(D)\le \max\{[w_t(D)+1]_2,\ T(D_-)+T(D_+)\}. \label{eq:two-centre-rec}
\end{equation}
Indeed, in the limiting two-centre product put $T(D_-)$ samples at the first centre and $T(D_+)$ samples at the second. Holding the shared and second-centre frequencies fixed, integrate the first private frequencies. Every fixed shared phase multiplies the amplitude by a function of modulus one. The remaining integral is the full $D_+$ moment, since its private and shared rows have independent coordinates. These statements hold after frequency truncation, by a fixed enlargement of the truncation ball. The degeneration back to the original product uses the same threshold argument as for the barycentric filtration. One detail is that $y$ has not been rescaled. At an arbitrary tuple of $y$-samples and $z=0$, all positive-order rows vanish and every order-zero moment difference is independent of $u$. At a zero there is consequently a fixed section in the zero locus; off the zero locus no integrability condition is needed. Compactness in the $y$-samples gives the product estimate on separated $t$-boxes. On the narrow term only $t$ is rescaled. Its coordinate weight is $w_t(D)$ and the complex translations contribute two real parameters, so the critical narrow inequality is $p\ge w_t(D)+1$. At equality one uses the even-moment endpoint argument. If $D_-$ has no nonconstant row, the phase is a sum of a $y$-polynomial and, possibly, a linear term in $t$. The even-moment positive kernel reduces to product amplitudes in this case, giving the same inequality without a zero-sample broad estimate.

\subsection{Parity and the cost of pure powers}
Apply \eqref{eq:two-centre-rec} to the coordinates in order $1,\ldots,n$. Take the bit $0$ for the plus branch and $1$ for the minus branch. For a partial bit vector $e\in\{0,1\}^j$ the true support consists of the indices $(\beta,\eta)$ with $(2\beta+e,\eta)\in D$. The only additional terms are top pure powers on already split axes. An additional pure power on an earlier axis has degree zero in a newly split axis, hence survives only in its plus branch. At a full bit vector $e$ let $j_*(e)$ be the last position of a $1$, taking $j_*=0$ for the zero vector. There are at most $a(e)=n-j_*+1$ axes with an additional power. Each such power has degree one greater than the corresponding true pure degree. If the total degree of $D$ is $h$ then a terminal with a nonconstant frequency has $|e|\le h-1$. To see this in the borderline case $|e|=h$, the last minus split is taken at an axis of degree at most one and produces no positive pure power. All earlier additional powers disappear there, and the true support thereafter consists only of the constant.

At a full bit vector let $V=\{\beta:2\beta+e\in D\}$. If $e_i=1$ and $e_j=0$, fix all other coordinates and put $(a,b)=(\beta_i,\beta_j)$. When $a>b$, the map $(a,b)\mapsto(b,a)$ takes this pair to an allowed pair by balancing the two source coordinates and permuting them. When $b>a$, the map $(a,b)\mapsto(b-1,a)$ also takes it to an allowed pair, by downward closure after permuting the source coordinates. This second map is an injection into $b\le a$ and the values of $b-a$ on a matched pair sum to $1$. The first map gives $w_i(V)\le w_j(V)$ and the second gives $2(w_j(V)-w_i(V))\le |V|$. Equal bits have equal weights. Consequently, for each coordinate $l$,
\begin{equation}
2\max_i w_i(V)\le 2w_l(V)+e_l|V|. \label{eq:parity-weight}
\end{equation}

We give the terminal estimate explicitly, since an error per internal node would be too expensive. Choose $l$ with $e_l$ minimal and keep this axis until the end of the one-coordinate Newton slicing procedure. For a true section obtained by fixing other coordinates, the same two-coordinate argument gives $w_t\le w_l$ on every remaining axis $t$. A true pure power $t^u$, $u\ge1$, implies the presence of $t^{u-1}x_l$. In source coordinates this transfers two units; when the source entries differ by two this is a permutation, and all larger differences follow by balancing and, if necessary, permuting. The same exchange in the horizontal coordinates shows that every nonconstant Newton child has positive $w_l$. In particular the children of powers $0,\ldots,u-1$ are nonconstant, and the child at $u$ is needed only if a mixed term occurs. Their $w_l$ sum to the parent $w_l$. On the last axis the one-variable formula bounds the moment by $2w_l$ for every positive degree (including degree one). Inductively the Newton wide sum is therefore at most $2w_l$ for all true nonconstant sections, and $[w_t+1]_2\le2w_l$ controls the narrow term.

Now retain the extra pure powers. Splitting an axis whose pure height has risen from $u$ to $u+1$ costs at most one additional constant Newton child, with two samples. The extra powers on other axes go only to the zero child. The narrow moment on this axis costs at most $2w_l+3$, since $u\le w_l$ whenever $u>0$. At the last axis the one-dimensional moment for degree $u+1$ is at most $u(u+1)+4$. These estimates also handle a true constant section, whose extra terms are at most linear. Following the zero child for the extra powers and using the true-section estimate on the other children bounds the full terminal cost by
\begin{equation}
2\max_i w_i(V)+2a(e)+4 . \label{eq:parity-terminal}
\end{equation}
When $h-3\le|e|\le h-1$, all true terms have degree at most one and the extra pure powers have degree at most two. The phase separates by coordinate. Each one-dimensional quadratic takes four samples, so the whole product takes four.

Until the last split, use the true weight of axis $n$ as the reference weight. By permutation symmetry of the unsplit axes it equals the weight of the axis currently split. Earlier extra powers have zero weight on that axis. The two true child weights sum to the parent weight. At the final split the parent weight is the sum, over its two true children $V_e$, of $2w_n(V_e)+e_n|V_e|$. This dominates the reference term in \eqref{eq:parity-terminal} by \eqref{eq:parity-weight}. Every internal nonconstant node has a nonconstant terminal descendant, and a reserve of two samples on that descendant pays for the narrow maximum in \eqref{eq:two-centre-rec}; this reserve is used in a maximum, not added once per ancestor. Writing $b_{n,r}=\sum_{0\le i\le r}\binom ni$, with out-of-range binomials zero, the identity $\sum_{|e|=u}a(e)=\binom{n+1}{u+1}$ yields
\begin{equation}
T(D)\le w(D)+4b_{n,h-1}+2b_{n+1,h-3}. \label{eq:binary-total}
\end{equation}

\section{Stopping the split at degrees three and four}\label{sec:stopping}

We record the form of the partial broad argument used at a stopping node. Let $y\in\mathbb C^m$ be the unsplit variables and $z$ the previously split ones. Suppose the pure $y$ phase is a symmetric downset of degree $r$, every mixed block is $z_i B_i(y)$ with $B_i$ arbitrary affine, and the remaining terms are separate linear or quadratic powers of the $z_i$. Once a mixed term $z_i y_j$ is present, symmetry and downward closure give all the affine coefficients in its block, including its constant. Let $w_y$ be the total weight of one $y$ coordinate. Let $L_r(m)$ be a wide simplex estimate for the graded symbols of the complete pure $y$ system in which each vertex receives at least four samples. Then an admissible even moment is
\begin{equation}
\max\{[w_y+m]_2,L_r(m)\}. \label{eq:partial-simplex}
\end{equation}
To verify this, perform simplex localisation in $y$ alone. At $m+1$ affinely independent centres the values $B_i(a_j)$ are independent coordinates. In the associated graded moment difference, the corresponding rows occur at order zero, with symbol $z_i$ at the prescribed vertex. Linear terms outside the mixed blocks and pure $z_i^2$ terms can be shared across vertices. These rows have independent images in the enlargement in which each vertex carries a full independent diagonal quadratic system in $z$. The pure $y$ moment rows have positive order, their constant parts cancelling at each vertex. On the enlarged system the positive kernel permits a product majorant in $y,z$. The wide moment factors, and four samples at each vertex control the separate quadratic $z_i$ factors. Restriction recovers the original coefficient space. At $y=a_j$ and arbitrary fixed $z$-samples the order-zero differences are constant in the degeneration parameter; hence the fixed-section argument used above applies. For uniformity on the images of the pure $y$ subspace, one may first use the full degree-$r$ system for the wide estimate and then restrict by the band-limited thickening argument. For the narrow iteration, the exterior-power Jacobian for the pure $y$ rows is at least $|\det A|^{2w_{\rm pure}}$ under $y\mapsto Ay+b$. Each full affine mixed block contributes exactly $|\det A|^2$, and separate $z$-rows contribute one. The resulting lower bound is $|\det A|^{2w_y}$ for the entire affine composition. The narrow count uses only the $m$ unsplit coordinates. This proves \eqref{eq:partial-simplex}, including its even endpoint.

\subsection{The cubic stopping rule}
For a balanced set of total degree $h\ge4$, stop at the first occurrence of $h-3$ one-bits, or at the final axis if the threshold has not been reached. At a threshold node a true monomial $z^\beta y^\eta$ satisfies $2|\beta|+|\eta|\le3$. Thus the mixed terms and pure powers have the form required in \eqref{eq:partial-simplex}. The extra pure powers in $z$ have degree at most two. We claim that $w_y+4m+4$ is an upper bound on the cost, using reference weight zero when $m=0$. If the pure $y$ degree is at most two, four samples at each of $m+1$ vertices suffice for its wide model, since the quadratic simplex symbols are linear. For degree three and $m\ge3$, balance supplies every squarefree cubic and its divisors. In particular
\[
w_y\ge 1+(m-1)+\binom{m-1}{2}.
\]
The cubic wide estimate has at least four samples per vertex and total at most $[m+\binom{m+3}{2}]_2\le w_y+4m+3$. For $m=2$ use four samples per vertex, and for $m=1$ use four at each of two centres: the Hermite derivative basis for a pure cubic produces private linear rows and one shared quadratic row. For $m=0$ the phase separates into univariate quadratics. These cases establish the claim.

Putting $u=h-3$, if the $u$th one-bit occurs at step $j$ then $m=n-j$ and there are at most $\binom{j-1}{u-1}$ such prefixes. Their total excess is at most $4\binom{n+1}{u+1}$ by two applications of Pascal's identity. Terminal vectors which do not reach the threshold have $|e|\le h-4$ and satisfy \eqref{eq:parity-terminal}. Conservation of the reference weight as in \eqref{eq:binary-total} therefore gives
\begin{equation}
T(D)-w(D)\le 4\binom{n+1}{h-2}+4b_{n,h-4}+2b_{n+1,h-3}. \label{eq:cubic-stop}
\end{equation}

\subsection{An extra degree at the extreme sharing levels}
Consider $D_s$, the vertex downset of the complete degree-$k$ system. Assume here $k\ge8$, $n\ge k$, and put $d=n+1$. The highest local degree is $h=k-2$ for $s<k$ and $h=k-1$ for $s\ge k$. Indeed a barycentric pivot of size one forces precisely $k$ ones. A squarefree local monomial of degree $k-2$ has unique pivot of size two.

If $s=1$ or $s\ge k$, stop at $u=h-4$ one-bits. For $2\le s<k$ keep $u=h-3$. At a quartic stop the bound $2|\beta|+|\eta|\le4$ holds. Any term with $\beta\ne0$ and equality in this bound would have original degree $h$ and an original exponent at least two in a split coordinate. For $s=1$ the pivot at degree $h$ is two and must be the unique maximiser. For $s\ge k$ the pivot is one and all other exponents must be at most one. Both alternatives exclude the proposed term. The auxiliary complete low-degree layer used for the value parameters has degree at most $\lceil k/2\rceil<h$ and does not affect the exclusion. Hence the only mixed terms at a quartic stop are still affine blocks $z_i B_i(y)$; extra pure $z$ powers have degree at most two. The estimate \eqref{eq:partial-simplex} applies at both kinds of stop.

At a quartic stop the pure $y$ rows contain the complete degree-three system except possibly the pure cubes, and all squarefree quartics. For $s=1$, $u=k-6$, the pivots at these two local degrees are three and two. At degree three every nonpure cube monomial has exponents strictly below three, and at degree four each squarefree quartic has unique pivot two. For $s\ge k$, $u=k-5$, the corresponding pivots are two and one. Every nonpure cubic is admitted, and the squarefree quartic has $k$ maximisers, as permitted. At a middle-layer cubic stop $u=k-5$ and a nonpure cubic has at most one exponent two besides the pivot, so sharing level $s\ge2$ admits it. Consequently
\[
w_y\ge\binom{m+3}{2}-3+
  \begin{cases}\binom{m-1}{3},&\text{quartic stop},\\
0,&\text{middle-layer cubic stop}
  \end{cases}\qquad (m\ge1).
\]
Subtracting three accounts for the one missing pure cube on the reference axis.

For $m\ge2$ the cubic wide estimate now gives total cost $\le w_y+m+4$. For the complete quartic, enlarge the local quadratic part independently at each vertex; its remaining top symbols are squarefree cubics shared among four vertices. With $P_2=2m+2$ and $P_3=[m+\binom{m+3}{2}]_2$, the two levels give a wide total
\[
L_4(m)=(m+1)[(3P_2+P_3)/4]_2\le (m+1)(m^2+19m+36)/8 .
\]
All vertex exponents are at least four. If there are fewer than four vertices, the squarefree top class is empty and the bound is still valid. For $m\ge4$, subtract the lower bound for $w_y+m$ from the right-hand side and multiply by $24$. The result is $-m^3+72m^2+37m+132$, whose forward difference changes sign from positive to negative between $47$ and $48$. Its maximum divided by $24$ is $2383.5$; the same bound holds at $m=2,3$ by substitution. Thus the quartic stop costs at most $w_y+m+2400$. For $m=1$ the two-centre derivative basis of degrees two or three again gives at most an independent quadratic per centre, so eight samples suffice. The cubic bound covers this, since $w_y\ge3$. For $m=0$ use four samples for the product of univariate quadratics.

Define
\[
\begin{aligned}
A(h)&=\binom n{h-3}+2400\binom n{h-4} +4b_{n,h-5}+2b_{n+1,h-4},\\
B(h)&=\binom n{h-2}+4\binom n{h-3} +4b_{n,h-4}+2b_{n+1,h-3}.
\end{aligned}
\]
For a first stop at $u$ one-bits the sum of the $m$'s is $\sum_{j=u}^n(n-j)\binom{j-1}{u-1}=\binom n{u+1}$; the number of such prefixes is $\binom nu$. These are the first two terms in each of $A,B$. Their last two terms bound the unstopped terminals by \eqref{eq:parity-terminal}. The reference weights are conserved at each split before the last axis; a stop at the last axis costs at most four, independently of its reference weight. Since the total sharing weights of $s=1$, $2\le s<k$ and $s\ge k$ are respectively $1/2,1/2-1/k,1/k$, the averaged excess satisfies
\begin{equation}
E:=\sum_{s=1}^{d}q_s\bigl(T(D_s)-w(D_s)\bigr) \le \tfrac12A(k-2)+(\tfrac12-1/k)B(k-2)+A(k-1)/k . \label{eq:stop-budget}
\end{equation}
Here $q_s=1/s-1/(s+1)$ for $s<d$ and $q_d=1/d$.

\section{Summation of the stopping estimates}\label{sec:ranges}

Put $H=\binom{n+k}{k}$, $d=n+1$ and let $M$ be the largest part of a uniformly random weak composition of $k$ into $d$ parts. The shared-weight identity gives the following sufficient inequality per vertex:
\begin{equation}
E+\lceil k/2\rceil+2\le \frac{H}{nd}(\mathbb E M-k/d). \label{eq:stop-target}
\end{equation}
The two additive allowances pay for the value rows and the final even rounding. We shall use $\mathbb E M\ge1$, $\mathbb E M\ge2-\binom dk/H$, and $\mathbb E M\ge3k/(2d)$. The second inequality counts compositions with all parts at most one. For the third, a uniform weak composition is obtained by first choosing a uniform point $U$ of the standard $(d-1)$-simplex and then drawing $k$ multinomial trials with probabilities $U_i$. Jensen's inequality and $\mathbb E\max(U_1,U_2)=3/(2d)$ suffice.

\subsection{Degrees $k\ge100$}
First suppose $n\le3k$. Inequality \eqref{eq:binary-total} gives $E\le8\,2^n$. If $2k\le n\le3k$, summing at most $n+2$ terms up to level $k$, where binomial coefficients are increasing, also gives $E\le10(n+1)\binom nk$. For $k\le n$ put $x=k^2/(n+1/2)$. Then
\[
\log\frac{H}{\binom nk} =\sum_{j=1}^k\log\frac{n+1/2+(j-1/2)}{n+1/2-(j-1/2)} \ge x.
\]
It follows that $ndE/H\le10(3k+1)^3 e^{-k/3.005}<0.01$ in $2k\le n\le3k$. In $k\le n\le2k$ the sequence $H/2^n$ is decreasing in $n$ and hence is at least $(27/16)^k/(3k+1)$, by the mass at the mode of $\mathrm{Bin}(3k,1/3)$. Again $ndE/H<0.01$. In both intervals the right-hand side of \eqref{eq:stop-target}, after normalisation by $nd/H$, is at least $k/(2d)>0.16$. The remaining cost is $<0.03$, since $H\ge\binom{n+4}{4}$ and $n\ge k\ge100$. Finally, for $3\le n\le k$ one has $H\ge32d^2 2^n$ and $H\ge4nd^2$. For $n\ge20$ these follow from $H\ge4^n/(2n+1)$; for $3\le n<20$ compare $\binom{100+n}n$ at $n=3$ and use the ratio of successive terms. At $n=2$, $H=(k+1)(k+2)/2\ge5151$ also exceeds both $32d^2 2^n$ and $4nd^2$. Thus $Hk/(2nd^2)\ge8\,2^n+k$ pays \eqref{eq:stop-target}.

For $n\ge3k$ set $v=k^2/n$ and $\theta=k/(n-k+1)$. If $n\ge Lk$, $L\ge3$, write $c=L/(L-1)$ and $c'=(L-1)/(L-2)$. For $0\le j\le k$ we have
\[
\begin{gathered}
\theta\le cv/k,\qquad \theta\le1/(L-1),\qquad \binom n{k-j}\le\theta^j\binom nk,\\
b_{n,j}\le c'\binom nj,\qquad b_{n+1,j}\le cc'\binom nj .
\end{gathered}
\]
The estimates for the sums follow from the geometric bound for the ratios of successive terms. Since $n\ge300$, $x\ge0.998v$. In this range $D_s$ has degree $k-2$ or $k-1$, with respective total sharing weights $1-1/k$ and $1/k$. Applying \eqref{eq:cubic-stop} to these degrees yields
\[
\frac{ndE}{H}\le nd(4c+2cc'\theta+4c'\theta^2) e^{-x}(\theta^4+\theta^3/k).
\]
For $3k\le n<10k$, take $L=3$. The bound is at most $60(v^2+v)e^{-0.998v}<0.31$, using $v\ge10$. The available quantity is at least $2-1/3-(3/2)e^{-0.998\cdot10}$. For $10k\le n<20k$, take $L=10$. The bound is at most $7.5(v^2+v)e^{-0.998v}<1.54$ using $v\ge5$, whereas the available quantity exceeds $1.89$. In both comparisons $(k+2)nd/H<0.03$.

It remains to consider $n\ge20k$. Take $c=20/19$, $c'=19/18$. In \eqref{eq:stop-budget} the upper bounds on the three terms, after dividing by $He^{-x}$, are
\[
\begin{aligned}
&\tfrac12\{\theta^5+(2400+2cc')\theta^6+4c'\theta^7\},\\
&\tfrac12\{\theta^4+(4+2cc')\theta^5+4c'\theta^6\},\\
&k^{-1}\{\theta^4+(2400+2cc')\theta^5+4c'\theta^6\}.
\end{aligned}
\]
Use $nd\le(2001/2000)n^2$, $n^2(cv/k)^j=c^jv^{j-2}/k^{j-4}$, and $k\ge100$. Rounding coefficients upwards gives
\begin{equation}
\frac{ndE}{H}\le e^{-0.998v} (0.63v^2+0.36v^3+0.166v^4+0.000004v^5). \label{eq:stop-scalar}
\end{equation}
For $v\ge3/2$, the individual maxima $(j/(0.998e))^j$ for $v^je^{-0.998v}$ bound the sum by $1.63$. The available margin is at least $2-1/20-ce^{-0.998\cdot3/2}>1.71$. For $0\le v\le3/2$ the summands increase; substitution at $3/2$ gives $<0.80$, and the available margin exceeds $2-1/20-c>0.89$. The remaining cost is again $<0.03$. This proves \eqref{eq:stop-target} for every $k\ge100$ and $n\ge2$.

\subsection{The large-dimension tail for bounded degrees}
For $21\le k\le99$ and $n\ge10200$ we still have \eqref{eq:stop-budget}, while $v\le1$, $k/n<1/100$, $\theta\le1/99$, and $\theta/k<10^{-4}$. With $c=100/99$ and $c'=99/98$, factor $\theta^4$ out of the last three bounds. The remaining factor is bounded by
\[
0.548+3.6\theta+2403\theta/k+1205\theta^2+2.1\theta^3<0.96 .
\]
Also $nd\theta^4\le(10201/10200)c^4v^2<1.043v^2$. As $v^2e^{-0.998v}\le e^{-0.998}<0.37$ on $[0,1]$, we obtain $ndE/H<0.38$. The available margin exceeds $1-k/d>0.99$.

For completeness a simpler two-level argument covers $k\ge6$ and $n\ge(k-1)^3$. It can be proved by induction on $k$, since the same dimension satisfies the corresponding inequalities for the two smaller degrees. Write $\chi_j=\binom{n+j}{j-1}$. Put $P_j=[n+\chi_j]_2$, using the complex even moments already obtained for the smaller degrees. The top local layer of degree $k-1$ consists of the squarefree rows shared among $k$ vertices; enlarge all rows of degree at most $k-2$ independently at each vertex. It suffices to use $[((k-1)P_{k-2}+P_{k-1})/k]_2$ samples per vertex. The main weight divided by $\chi_k$ is
\[
\frac{d(k-1)}{k(n+k)} \left(1+\frac{(k-1)(k-2)}{n+k-1}\right) \le 1-\frac{1}{k(k-1)} .
\]
The remaining terms, including rounding, cost at most $d(n+3)$. For $n\ge125$, $\chi_k\ge n^5/120$ and $k(k-1)\le2n^{2/3}$ give $\chi_k/[k(k-1)]\ge n^{13/3}/240\ge d(n+3)$. For $6\le k\le20$ this covers every $n>10200$ since $19^3<10200$. Combined with the finite integer certificate and the degree-two to degree-five estimates, the ranges exhaust all $n\ge2$, $k\ge2$.

\subsection{Strictness of the simplex budget}\label{sec:strict-budget}
\begin{proposition}[Strict simplex estimate]\label{prop:strict}
For $n\ge1$ and $k\ge3$, the bound \eqref{global:local} holds near every affinely independent $(n+1)$-tuple for some choice of even multiplicities $m_i\ge2$ satisfying
\begin{equation}\label{eq:strict-simplex}
L=\sum_{i=0}^n m_i<p_0(n,k).
\end{equation}
\end{proposition}
\begin{proof}
First let $n\ge2$. In fact $L$ is an even integer, so the non-strict estimate already implies \eqref{eq:strict-simplex} whenever $p_0$ is odd. Here are the details for the other cases. For $k=3$, $p_0=d(n+6)/2$ with $d=n+1$, and this is even exactly for $n=4q+2$ and $n=4q+3$. If $n=4q+3$, the first bound in \eqref{seed:charges} permits uniform multiplicities $2q+4$, strictly less than $p_0/d=2q+9/2$. If $n=4q+2$, designate one vertex $j$ as last in the second bound in \eqref{seed:charges}, with $\lambda_j=1$. It has zero charge and may receive multiplicity $2$, sufficient to integrate its independent linear frequencies. The others receive multiplicity $2q+4$, since $C_*=q+3/4+1/(2n)\le q+1$. The total is strictly less than $d(2q+4)=p_0$.

For $k=4,5$ all the tabulated margins in Section~\ref{sec:seed} are positive. The polynomials establishing the estimates for $n\ge26$ are strictly positive there as well. For $k\ge6$ the scalar comparison \eqref{eq:stop-target} implies $L\le\chi$, by the formula for $\chi/d-B$ in Section~\ref{sec:prefix}; its left side pays for the excess, the added value rows, and rounding upward to an even integer. The scalar comparison in Appendix~\ref{app:python} implies the same inequality. For $n\ge(k-1)^3$ the two-layer estimate in Section~\ref{sec:ranges} pays its entire rounding and dimension cost $d(n+3)$ from the gain $\chi/(k(k-1))$, so again $L\le\chi<p_0$. In the remaining finite rectangle the final assertion of the appendix checks the strict inequality \eqref{eq:strict-simplex} directly. The argument applies to the real local products by the threshold transfer of Section~\ref{sec:degeneration}.

\paragraph{Two distinct centres on the moment curve.}
It remains to justify the assertion for $n=1$. This case uses the arguments of Sections~\ref{sec:degeneration} and~\ref{sec:newton} together with the two-centre construction in Section~\ref{sec:binary}. For a univariate polynomial system of degree $j\ge1$ the admissible complex moment from \eqref{eq:newton-moment} is
\[
 T_j=\left[1+\frac{j(j+1)}2\right]_2,
\]
since $1+j(j+1)/2\ge2j$. Put $a=\lfloor k/2\rfloor$, $b=\lceil k/2\rceil$. At distinct centres $u,v$ take the $k$ primitives, modulo constants, of
\[
 (x-u)^i(x-v)^{k-1-i},\qquad 0\le i<k.
\]
They form a basis because the derivatives have distinct orders at $u$. After cancelling constants, the two orders are $i+1$ and $k-i$. Keeping the smaller order leaves degrees $1,\ldots,a$ private to the first centre, and the private plus shared degrees $1,\ldots,b$ at the second. If $k$ is odd the tied row is a fixed highest-order modulation at the first centre when the private frequencies there are integrated. The two complex moment bounds thus give the separated product with multiplicities $T_a,T_b$. The transfer in Section~\ref{sec:degeneration} takes this estimate to real neighbourhoods. Finally
\[
 T_a+T_b\le \frac{k(k+1)}2-ab+4<1+\frac{k(k+1)}2
 \qquad(k\ge4),
\]
because $ab\ge4$. For $k=3$ the sum is $2+4=6<7$. This proves the assertion for all $k\ge3$.
\end{proof}

\section{From a polylogarithmic product to a weighted estimate}
\label{sec:high}
Let $n\ge1$ and $k\ge3$. Set $p=p_0$. Taking $v_0=0,v_i=e_i$ and using Proposition~\ref{prop:strict}, we have bounded neighbourhoods $U_i$ of $v_i$ and even multiplicities $m_i\ge2$ such that
\begin{equation}\label{eq:input}
 L=\sum_{i=0}^n m_i<p,\qquad
 \int_{\R^N} e^{-\pi|\xi|^2/R^2}\prod_{i=0}^n|E\one_{U_i}(\xi)|^{m_i}
                 \dd\xi\lesssim (1+\log R)^B\qquad(R\ge2).
\end{equation}
Only one choice of multiplicities is needed. The Gaussian identity of Section~\ref{sec:degeneration} lets us shrink the neighbourhoods to small boxes. We may equally start with an interior simplex and use \eqref{eq:affine}.

We prove the implication \eqref{eq:input} $\Rightarrow$
\eqref{eq:weighted}. Put $b_i=m_i/2$, and use the polynomial sum map
\[
 S(X)=\sum_{i=0}^n\sum_{j=1}^{b_i}\Phi(x_{ij}).
\]
The $n+1$ points $x_{i1}$ will be called the marked points.
For small fixed closed boxes $V_i$ about $v_i$ strictly inside $U_i$,
put $\mathcal V=\prod_i V_i^{b_i}$ and denote by $dX$ product measure.
Write $K_R(z)=R^N e^{-\pi R^2|z|^2}$.
The Gaussian identity turns \eqref{eq:input} into an upper bound
$C(1+\log R)^B$ for the integral of $K_R(S(X)-S(Y))$ over the two
copies of $\prod_i U_i^{b_i}$.

\begin{lemma}\label{lem:framefreeze}
For fixed $x_{i1}\in V_i$ the integral over all other variables of
$X$ and all of $Y$ in $\mathcal V$ satisfies
\[
 \int K_R(S(X)-S(Y))\dd X_{\rm free}\dd Y\lesssim(1+\log R)^B .
\]
\end{lemma}
\begin{proof}
For any other frame $w_i\in V_i$ use the unique affine map sending
$x_{i1}$ to $w_i$. All these maps are uniformly close to the identity
if the $V_i$ are small enough, so they map $V_i$ into $U_i$.
Apply the map simultaneously to all variables. The two copies have the
same number of samples, so translations cancel in the moment difference.
By \eqref{eq:affine} both the Jacobians and the singular values of the
linear target change are uniformly bounded above and below. The resulting
kernel is bounded by a constant times $K_{cR}$ for a fixed $c>0$.
Enlarge all free domains to the $U_i$ and average the new marked points
over $\prod V_i$. The double integral estimate proves the claim, using the trivial
bounded-domain bound if $cR<2$.
\end{proof}

\begin{lemma}\label{lem:poly}
For every $\epsilon>0$ and measurable $A_i$ in sufficiently small
fixed boxes about $v_i$ one has
\begin{equation}\label{eq:boost}
 \int\prod_{i=0}^n|Eg_i|^{m_i(1+\epsilon)}
       \lesssim_\epsilon\prod_i |A_i|\qquad(|g_i|\le\one_{A_i}).
\end{equation}
\end{lemma}
\begin{proof}
Some $N$-rowed square minor $J$ of $DS$ is a nonzero polynomial.
Otherwise the image of the bounded closed sample box is a compact
semialgebraic set of dimension less than $N$, by Sard's theorem and
semialgebraic dimension. It is contained in the zero set of a nonzero
polynomial (one may use a sign decomposition). Its $R^{-1}$-neighborhood
therefore has volume $O(R^{-c})$ for some $c>0$. Indeed a nonzero
polynomial has a sublevel bound of positive power on any bounded box,
by rotating a direction of full degree to the first axis and factoring
on each line. Partition target space into cubes of side $R^{-1}$.
Cauchy--Schwarz on the masses of the $O(R^{N-c})$ occupied cubes
would force the positive double integral to be $\gtrsim R^c$,
contrary to \eqref{eq:input}.

Rescale $J$ so $|J|\le1$ on $\mathcal V$. Discard its null zero set
and use a nonnegative smooth partition $\theta_j$ according to
$|J|\asymp 2^{-j}$, $j\ge0$, with derivatives of order $r$ bounded by
$C_r2^{jr}$. Fix a smooth compactly supported cutoff $0\le\psi\le1$
in the interior of $\mathcal V$, equal to one on the smaller sample
box in the assertion. Introduce the three pushforwards under $S$ of
\[
 \theta_j\psi\prod_{i,l}g_i(x_{il})\dd X,\qquad
 \theta_j\psi\prod_i\one_{A_i}(x_{i1})\dd X,\qquad
 \theta_j\psi\dd X ,
\]
denoted by $\nu_j,\alpha_j,\rho_j$, respectively.
We identify these measures with their densities. They satisfy
$|\nu_j|\le\alpha_j\le\rho_j$, since $S$
is a submersion on each cutoff support. The polynomial sublevel bound
gives $\norm{\nu_j}_1\lesssim 2^{-cj}$.

We claim
\begin{equation}\label{eq:L2piece}
 \norm{\nu_j}_2^2\le\int \rho_j\dd\alpha_j
          \lesssim (1+j)^B\prod_i|A_i|.
\end{equation}
On $|J|\asymp 2^{-j}$ the smallest singular value of $DS$ is
$\gtrsim 2^{-j}$ by the boundedness of its entries. Thus
$\norm{\nabla_X(\xi\cdot S)}\gtrsim 2^{-j}|\xi|$.
Repeated integration by parts on the smooth third density gives
$|\widehat\rho_j(\xi)|\lesssim_M 2^{C_M j}(1+|\xi|)^{-M}$
for each fixed $M$ (differentiate the vector field
$\nabla(\xi\cdot S)/|\nabla(\xi\cdot S)|^2$ on the support).
For $R=2^{C(j+1)}$ with $C$ large, it follows by Fourier inversion that
$\norm{\rho_j-K_R*\rho_j}_\infty\lesssim 1$. In fact the difference
is bounded by $C'R^{-2}\int|\xi|^2|\widehat\rho_j(\xi)|\dd\xi$.
The error after integration against $\alpha_j$ costs $O(\prod_i|A_i|)$.
For the smoothed term, discard the two cutoffs by positivity and use
Lemma~\ref{lem:framefreeze}, then integrate the marked points in
$\prod_i A_i$. This proves \eqref{eq:L2piece}.

Now
\[
 \norm{\widehat\nu_j}_{2+2\epsilon}^{2+2\epsilon}
 \le\norm{\nu_j}_1^{2\epsilon}\norm{\nu_j}_2^2
 \lesssim_\epsilon 2^{-2c\epsilon j}(1+j)^B\prod_i|A_i| .
\]
Sum the norms by the triangle inequality. Up to reflection in frequency,
$\sum_j\widehat\nu_j=\prod_i(Eg_i)^{b_i}$. This proves \eqref{eq:boost}.
\end{proof}

Choose $\epsilon>0$ such that $(1+\epsilon)L<p$. Permute the vertices
by the finitely many affine automorphisms of the simplex, shrinking the
boxes once more so all estimates apply. Taking a geometric mean by
H\"older gives \eqref{eq:weighted} with
$\ell=(1+\epsilon)L/(n+1)$. This completes the higher-degree local step.

\section{A quantitative multilinear estimate for quadratics}\label{sec:multilinear}

Throughout this section $k=2$, $n\ge2$ and $N=n(n+3)/2$. For a point
$z\in\R^n$ set
\[
 L_z\xi=D\Phi(z)^t\xi=\nabla_x(\xi\cdot\Phi(x))\big|_{x=z}.
\]
We will use strict inequalities for the dimensions of the images of
subspaces under these maps. The essential quantitative issue is to keep
the cost of a degenerating configuration polynomial. We use the
Gaussian heat-flow method of \cite[Section~8]{BCCT} and a scale
induction for regularized Brascamp--Lieb data (see also
\cite{Maldague}). We include the argument to keep all dependence
on the separation parameter explicit.

\begin{proposition}\label{prop:multilinear}
Fix positive rational weights $w_{ij}$, where $0\le i\le n$ and
$1\le j\le m_i$, with $\sum_j w_{ij}=1$ for each $i$.
Let the lists $(z_{ij})$ range over a bounded semialgebraic family
depending semialgebraically on $0<h\le h_0<1$, compact over every
closed subinterval of $(0,h_0]$. Assume that each choice of one point
per group gives a simplex of determinant bounded away from zero
uniformly, and that every list satisfies
\begin{equation}\label{eq:ml-strict}
 \sum_{i,j}w_{ij}\dim L_{z_{ij}}V>\dim V
 \qquad(0\ne V\subset\R^N\ \text{a linear subspace}).
\end{equation}
There exist $\delta>0$ and $C_0,C<\infty$ such that, for
$\operatorname{supp} f_{ij}\subset B(z_{ij},h^{C_0})$,
\begin{equation}\label{eq:ml-global}
 \int_{\R^N}\prod_{i,j}|Ef_{ij}|^{2(1-\delta)w_{ij}}
 \lesssim h^{-C}\prod_{i,j}\norm{f_{ij}}_2^{2(1-\delta)w_{ij}}.
\end{equation}
\end{proposition}

\begin{proof}
Use a single index $a$ for $(i,j)$ and write $L_a=L_{z_a}$.
There are finitely many possible tuples of dimensions in
\eqref{eq:ml-strict}. We can thus fix $0<\alpha<1/2$ and $\gamma>0$
such that $b_a=(1-\alpha)w_a$ satisfy
\begin{equation}\label{eq:ml-gap}
 \sum_a b_a\dim L_a V\ge\dim V+\gamma\qquad(V\ne0).
\end{equation}
Take $\gamma\le\min_a b_a$. We first obtain a bound on balls for
the exponents $2b_a$, then pass to all of $\R^N$ with a small
increase of these exponents.

\subsection*{A regularized Brascamp--Lieb inequality}
For a positive definite matrix $Q$ let $g_Q$ denote the normalized Gaussian
\[
 g_Q(y)=(\det Q)^{-1/2}\exp(-\pi y^tQ^{-1}y).
\]
We claim that finite positive measures $\mu_a$ on $\R^n$ satisfy
\begin{equation}\label{eq:ml-bl}
 \int_{\R^N}\prod_a(\mu_a*g_I)(L_a x)^{b_a}\dd x
 \lesssim h^{-C}\prod_a\mu_a(\R^n)^{b_a}.
\end{equation}
We include the Gaussian optimization and heat flow argument to
make the dependence on the configuration explicit.

For $0<A_a\le I$ let
\[
 M=\sum_a b_a L_a^t A_aL_a,\qquad
 D=\frac{\prod_a(\det A_a)^{b_a}}{\det M}.
\]
The common kernel is zero by \eqref{eq:ml-gap}, so $M$ is invertible.
Sort all eigenvalues of all $A_a$ into
$1=\lambda_0\ge\lambda_1\ge\cdots\ge\lambda_T>0$.
To each $\lambda_j$, $j\ge1$, associate the vector
$v_j=L_a^t e_j$ and weight $d_j=b_a$ from its corresponding
orthonormal eigenbasis in the $a$th factor.
Greedily retaining independent vectors gives a basis with $r_l$
members among the first $l$ vectors, where
\begin{equation}\label{eq:ml-prefix}
 r_l\ge N-\sum_{j>l}d_j+\gamma\qquad(0\le l<T).
\end{equation}
Indeed, on the orthogonal complement of the first $l$ vectors, the
images in each factor lie in the span of the unused eigenvectors.
Apply \eqref{eq:ml-gap} to this complement if it is nonzero.
If it is zero, use $\gamma\le\min_a b_a$.

Among the $N$-element subsets satisfying \eqref{eq:ml-prefix}
some determinant has modulus at least $c h^C$. To see this, fix the
ordering of the factor labels and maximize the absolute determinants
over those finitely many subsets. This gives a positive continuous
semialgebraic function of the points and the orthonormal frames.
Its minimum over the admissible lists and frames at fixed $h$ is
positive by compactness and semialgebraic by quantifier elimination.
We take the minimum only at parameters with nonempty fibers.
The one-variable semialgebraic growth bound gives the asserted lower
bound as $h$ tends to zero, and compactness applies away from zero.
There are only finitely many orderings. For a subset $J$ attaining
this maximum let $r_l=\#(J\cap\{1,\ldots,l\})$. Cauchy--Binet gives
\[
 D\lesssim h^{-C}\frac{\prod_j\lambda_j^{d_j}}{\prod_{j\in J}\lambda_j}
 =h^{-C} O(1)\prod_{l=0}^{T-1}
 \left(\frac{\lambda_{l+1}}{\lambda_l}\right)^{\sum_{j>l}d_j-N+r_l}
 \lesssim h^{-C}\lambda_T^\gamma .
\]
In particular a maximum of $D$ occurs with every $A_a$ positive
definite.

At this maximum the one-sided variations $-vv^t$ and $I-A_a$
in the $a$th factor of $\log D$ show that
\[
 B_a=A_a^{-1}-L_aM^{-1}L_a^t\ge0,\qquad
 \operatorname{tr}(B_a(I-A_a))=0.
\]
It follows that
\[
 \sum_a b_a\operatorname{tr} B_a
 =\sum_a b_a\operatorname{tr}(A_a B_a)
 =n\sum_a b_a-N=:\sigma.
\]
Take nonzero compactly supported measures first. For $t\ge1$ put
\[
 u_a(t,y)=(\mu_a*g_{I+(t-1)A_a^{-1}})(y),\qquad
 U(t,x)=\prod_a u_a(t,L_a x)^{b_a}.
\]
Writing $q_a=\nabla\log u_a(t,L_a x)$ and
$\Delta_P=\operatorname{tr}(P\nabla^2)$, differentiation gives
\begin{align*}
 \frac{4\pi\partial_t U-\Delta_{M^{-1}}U}{U}
 &=\sum_a b_a\operatorname{tr}(B_a\nabla^2\log u_a)
   +\sum_a b_a q_a^t A_a^{-1} q_a
   -\left|M^{-1/2}\sum_a b_aL_a^t q_a\right|^2 .
\end{align*}
The last two terms together are nonnegative by Cauchy--Schwarz and
the definition of $M$. For a convolution with $g_Q$ the Hessian of
its logarithm is bounded below by $-2\pi Q^{-1}$, as the remaining
term after differentiation is a covariance matrix. Here
$I+(t-1)A_a^{-1}\ge tI$. The right side is thus at least
$-2\pi\sigma/t$. Integrating in $x$ shows that
$t^{\sigma/2}\int U(t,x)\dd x$ is nondecreasing. Gaussian decay
justifies the integration by parts since the common kernel is zero.
After $x=\sqrt t\,y$ its limit as $t\to\infty$ is
$D^{1/2}\prod_a\mu_a(\R^n)^{b_a}$ by dominated convergence.
Taking $t=1$ proves \eqref{eq:ml-bl}, and truncation removes the
compact support assumption.

\subsection*{Induction on the frequency scale}
Let $\mathcal Q=[-1/2,1/2]^n$ and fix a smooth $0\le\psi\le1$
supported inside $\mathcal Q$, equal to one near zero.
For an integer $K$ to be chosen put $\theta=K^{-1}$ and
\[
 T_a g(x)=\int_{\mathcal Q}\psi(u)g(u)
       e^{2\pi i x\cdot\Phi(z_a+\theta u)}\dd u .
\]
The inputs $g$ are arbitrary elements of $L^2(\mathcal Q)$.
For any $\epsilon>0$ we can choose $K\ge2$, with
$K\lesssim_\epsilon h^{-C_\epsilon}$, so that on every cube $B_R$
of side $R\ge1$,
\begin{equation}\label{eq:ml-local}
 \int_{B_R}\prod_a|T_ag_a|^{2b_a}
 \lesssim_\epsilon h^{-C_\epsilon}R^\epsilon
                 \prod_a\norm{g_a}_2^{2b_a}.
\end{equation}
Let $\mathcal A(R)$ be the best constant on such cubes for unit inputs.
Translating a cube is absorbed by modulating each $g_a$, so we may
use a cube centered at the origin.

For $R\ge K^4$ subdivide into cubes of side $r=R/K$, with centers
$x_l=rl$. The points $l$ lie in a translate of the integer lattice.
For the cube at $x_l$ let $g_{a,l}$ be the Fourier series projection
of $g_a$ on $\mathcal Q$ to the modes
\[
 |k+\theta L_a x_l|\le C_1\theta r,\qquad k\in\mathbb Z^n .
\]
On that cube,
\begin{equation}\label{eq:ml-error}
 |T_a(g_a-g_{a,l})(x)|\lesssim_P(\theta r)^{-P}\norm{g_a}_2
 \qquad(P>0).
\end{equation}
Indeed, the gradient in $u$ of the phase
$k\cdot u+x\cdot\Phi(z_a+\theta u)$ differs from
$k+\theta L_a x_l$ by $O(\theta r+\theta^2 R)=O(\theta r)$.
Its second derivatives are $O(\theta r)$, and higher derivatives
vanish. With $C_1$ fixed sufficiently large, integration by parts
against $\psi$ bounds each omitted integral by
$O_m(|k+\theta L_a x_l|^{-m})$ for every $m$.
Cauchy--Schwarz in $k$ proves \eqref{eq:ml-error}.

For unit inputs all the factors have modulus at most one.
Since $\theta r\ge R^{1/2}$, choosing $P$ large in
\eqref{eq:ml-error} makes the total integrated error bounded by
a constant, using H\"older continuity of $s\mapsto s^{2b_a}$
on $[0,1]$ when $2b_a<1$. Thus
\[
 \mathcal A(R)\le O(1)+\mathcal A(r)
                   \sum_l\prod_a\norm{g_{a,l}}_2^{2b_a}.
\]
To sum these terms, define
\[
 \mu_a=\sum_{k\in\mathbb Z^n}|\widehat g_a(k)|^2
                                  \delta_{-k/(\theta r)} .
\]
For $y$ in the unit cube centered at $l$ we have
$\norm{g_{a,l}}_2^2\lesssim(\mu_a*g_I)(L_a y)$, by the definition
of the projection and the uniform upper bound for $\norm{L_a}$.
The cubes have disjoint interiors and $\mu_a$ has mass one.
Consequently \eqref{eq:ml-bl} gives
\[
 \mathcal A(R)\le C_2 h^{-C_2}(\mathcal A(R/K)+1).
\]
Choose $K$ sufficiently large that $K^\epsilon\ge 2C_2 h^{-C_2}$
and $K\lesssim_\epsilon h^{-C_\epsilon}$. We may also impose a
fixed lower bound on $K$ depending on the simplex separation.
The trivial bound $\mathcal A(R)\le K^{4N}$ when $R\le K^4$
and iteration prove \eqref{eq:ml-local}.

\subsection*{Removal of the frequency cutoff}
Fix unit inputs and put
\[
 H(x)=\prod_a|T_ag_a(x)|^{2b_a},\qquad 0\le H\le1.
\]
First we have a global estimate with larger exponents,
\begin{equation}\label{eq:ml-start}
 \int_{\R^N}H^{1/(1-\alpha)}\lesssim\theta^{-n(n+1)}.
\end{equation}
For any choice of one index per group, the sum map on the corresponding
$n+1$ parameter boxes,
$(y_0,\ldots,y_n)\mapsto\sum_i\Phi(y_i)$, is a submersion with
a uniform lower bound on its maximal minor. Indeed, a quadratic
polynomial with zero gradient on an affine frame is constant, and
the boxes remain uniformly separated for $K$ large. On a bounded
parameter domain its pushforward of Lebesgue measure therefore has
uniformly bounded density. For example, cover the compact set of
allowed tuples by finitely many coordinate charts given by the sum
map together with complementary scalar coordinates, and integrate
those complementary coordinates over a bounded set. Cauchy--Schwarz
on the fibers and Plancherel bound the integral of the product of
the squared extensions by a constant times the product of the squared
input norms in the $y_i$ variables. Each such squared norm is at most
$\theta^{-n}$ after $y_i=z_a+\theta u$.
Average over the choices by H\"older, with probabilities
$\prod_i w_{i j_i}$, to obtain \eqref{eq:ml-start}.

For $0<s<1$ let $\Omega_s=\{H>s\}$ and
$\beta=1/(2\min_a b_a)$. On $\Omega_s$ every factor
$|T_ag_a|$ is at least $s^\beta$. All $T_ag$ with $\norm g_2\le1$
have a common Lipschitz bound. Take a maximal $\rho$-separated
subset $\Lambda$ of $\Omega_s$, where $\rho=c s^\beta$ with $c$
sufficiently small. On the disjoint balls of radius $\rho/3$
about these points $H\gtrsim s$, by comparison of the individual
factors with their values at the centers. By \eqref{eq:ml-start}
\[
 \#\Lambda\lesssim \theta^{-n(n+1)}
                  s^{-\beta N-1/(1-\alpha)}
             \le O(1)(\theta s)^{-A}
\]
for a constant $A$ independent of $\epsilon$. This bound for every
finite separated set also justifies the choice of a finite maximal set.

Join points in $\Lambda$ at distance at most $D=(\theta s)^{-B}$,
with $B$ a sufficiently large fixed constant. Each connected
component $C$ has diameter at most $D\,\#\Lambda$, and distinct
components are at distance greater than $D$. For each $a,C$ form
the evaluation map
\[
 U_{a,C}:L^2(\mathcal Q)\longrightarrow\ell^2(C),\qquad
 g\longmapsto (T_ag(x))_{x\in C}.
\]
Let $P_{a,C}$ be the orthogonal projection onto its right singular
vectors of singular value at least $\eta=s^\beta/4$. Then
$\norm{U_{a,C}(I-P_{a,C})}\le\eta$. Hence for $x\in\Omega_s$ at
distance at most $\rho$ from $C$, the Lipschitz bound gives
\begin{equation}\label{eq:ml-retain}
 |T_aP_{a,C}g_a(x)|\ge \tfrac12|T_ag_a(x)|.
\end{equation}

We claim that for each $a$,
\begin{equation}\label{eq:ml-orth}
 \sum_C\norm{P_{a,C}g_a}_2^2\lesssim1.
\end{equation}
For different components $C,C'$ the entries of
$U_{a,C}U_{a,C'}^*$ have modulus
\[
 \left|\int_{\mathcal Q}\psi(u)^2
       e^{2\pi i (x-y)\cdot\Phi(z_a+\theta u)}\dd u\right|
       \lesssim (\theta^2 D)^{-1/2},\qquad x\in C,\ y\in C'.
\]
In fact the coefficient norm modulo constants of the phase is
$\gtrsim\theta^2|x-y|$ by inverting the affine substitution.
If the quadratic part controls a fixed small fraction of that norm,
apply the second derivative estimate along an eigenvector.
Otherwise the linear part dominates the gradient in one direction
on the whole box and integration by parts suffices.

For fixed $a$ abbreviate $U_{a,C}$ by $U_C$ and let $S_C$ be
$(U_C U_C^*)^{-1/2}$ on the spectral subspace with eigenvalues at
least $\eta^2$, zero on the rest. Stack the maps $S_C U_C$ into a
single operator. The product of this operator with its adjoint has
diagonal blocks of norm at most one. Its off-diagonal part has norm
at most
\[
 O(1)\eta^{-2}\#\Lambda\,(\theta^2 D)^{-1/2}
\]
by the entry bound before multiplication on both sides by the
block diagonal matrix of the $S_C$. This is bounded for $B$ large
in terms of $A,\beta$, independently of $\epsilon$. Since
$(S_CU_C)^*(S_CU_C)=P_{a,C}$, the claim follows.

Each $\rho$-neighborhood of a component is covered by a cube of
side $O((\theta s)^{-B-A})$. Apply \eqref{eq:ml-local} on these
cubes with the projected inputs from \eqref{eq:ml-retain}. Since
$\sum_a b_a=(1-\alpha)(n+1)>1$, H\"older and \eqref{eq:ml-orth} give
\begin{align*}
 \int_{\Omega_s} H
 &\lesssim_\epsilon h^{-C_\epsilon}(\theta s)^{-(B+A)\epsilon}
                 \sum_C\prod_a\norm{P_{a,C}g_a}_2^{2b_a}\\
 &\lesssim_\epsilon h^{-C_\epsilon}s^{-(B+A)\epsilon}.
\end{align*}
Here $\theta^{-1}=K$ costs only a power of $h^{-1}$.
Set $\delta=\alpha/2$ and $q=(1-\delta)/(1-\alpha)>1$.
Choose $\epsilon$ so small that $(B+A)\epsilon<q-1$.
Summing on dyadic levels of $H$ now gives $\int H^q\lesssim h^{-C}$.

Finally choose $C_0$ large enough that $\psi((y-z_a)/\theta)=1$
on $B(z_a,h^{C_0})$. For $g_a(u)=\theta^n f_a(z_a+\theta u)$,
we have $T_ag_a=Ef_a$ and
$\norm{g_a}_2=\theta^{n/2}\norm{f_a}_2$.
Homogeneity proves \eqref{eq:ml-global}.
\end{proof}

\section{A strict weighted simplex estimate in degree two}\label{sec:quad}
Let $k=2$, $n\ge2$, $d=n+1$. Fix small closed boxes around the
vertices $v_i$, so every choice of one point per box gives a uniformly
nondegenerate simplex. We can enlarge these boxes slightly and retain
this property. Write
\[
 F_i=Ef_i,\quad |f_i|\le\one_{A_i},\quad a_i=|A_i|\le1,
 \qquad \mathcal P=\prod_{i=0}^n |F_i|,
\]
with each $A_i$ in the corresponding box. We prove
\begin{align}
 \int \mathcal P^2 &\lesssim
          \left(\min_i a_i\right)^{1/8}\prod_i a_i,\label{eq:qmass}\\
 \int \mathcal P^{2-\epsilon_0}&\lesssim 1
                   \quad\text{for some }\epsilon_0>0.\label{eq:qfreq}
\end{align}
Since $(\min_i a_i)^{1/8}\le(\prod_i a_i)^{1/(8d)}$, H\"older with
weight $8d/(8d+1)$ on the first estimate and $1/(8d+1)$ on the
second gives \eqref{eq:weighted} with $\ell=2-\epsilon_0/(8d+1)$.
We take $\epsilon_0$ small. The proof uses $n\ge2$ in both estimates.

\subsection{The fibers of the first two moments}
Write a tuple as a matrix $X=[x_0\ \cdots\ x_n]$ of size $n\times d$.
Let $\mathbf e$ be the all-ones vector of $\R^d$, $H=\mathbf e^\perp$,
and $Z=X|_H:H\to\R^n$, in fixed orthonormal coordinates on $H$.
On the product of the boxes both $Z$ and $Z^{-1}$ are uniformly
bounded. The sum $S(X)=\sum_i\Phi(x_i)$ determines exactly
\[
 \overline x=d^{-1}X\mathbf e,\qquad V=ZZ^t=XX^t-d\overline x\,\overline x^t .
\]
This is a triangular target change with constant nonzero Jacobian.
A whole fiber over a nondegenerate tuple consists of the matrices
$XU$, where $U$ is orthogonal on $\R^d$ and fixes $\mathbf e$.
Conditional volume is proportional to probability Haar measure on this
group. Indeed $Z\mapsto ZZ^t$ is a submersion for invertible $Z$,
and right orthogonal multiplication preserves both Lebesgue measure
and this map. In local submersion coordinates the remaining density in
$(\overline x,V)$ is smooth and bounded on the compact range under
consideration. This follows also from the diffeomorphism
$Z\longleftrightarrow(ZZ^t,(ZZ^t)^{-1/2}Z)$ on invertible matrices.

Plancherel, followed by this disintegration of one of the two tuples,
implies
\begin{equation}\label{eq:qfiber}
 \int\mathcal P^2
 \lesssim\int_{\prod_i A_i}\int_{O(H)}
                 \prod_i\one_{A_i}((XU)_i)\dd U\dd X ,
\end{equation}
where $(XU)_i$ denotes the $i$th column. Indeed the Fourier transform
of the pushforward of the product amplitude is the product of the
extensions up to reflection. Its absolute density is bounded by the
pushforward of the product indicators. Integrate the square of this
last density by pulling one copy back under $S$.

\subsection{Gain for small supports}
Choose $i$ with $a_i=a_*=\min a_i>0$, the zero case being immediate.
Keep only the $i$th indicator inside the group integral in
\eqref{eq:qfiber}. Its argument is $Xc$, where
\[
 c=d^{-1}\mathbf e+\sqrt{n/d}\,\omega,\qquad
           \omega\in S(H)
\]
with $\omega$ uniformly distributed on the unit sphere of $H$.
This is the distribution of the $i$th column of $U$.

Fix all variables except $x_i$ in the outer integral. Call the inner
spherical average $T(x_i)$. In $\int_{A_i} T(x_i)^2\dd x_i$ use two
independent sphere points $\omega,\omega'$ and the corresponding
$c,c'$. For $0<\tau\le1$ discard pairs with
\[
 |c_i|<\tau,\quad\text{or}\quad |c_i'|<\tau,\quad\text{or}\quad
             |\omega\wedge\omega'|<\tau .
\]
Their measure is $O(\tau)$. For the first two conditions, the zero
occurs at latitude $-1/n$ in the direction of the projected coordinate
vector, strictly inside $(-1,1)$. The last condition restricts one
point to two angular caps of measure $O(\tau^{n-1})$. Their total
contribution is $O(\tau a_*)$.

On the good set, consider the map
\[
 (x_i,\omega,\omega')\longmapsto (Xc,Xc')\in\R^{2n}.
\]
Its maximal minor of order $2n$ has absolute value at least
$c_n\tau^3$ in a finite family of bounded, regular sphere charts.
Indeed the two angular derivatives map onto the two tangent
hyperplanes with singular values bounded below. Their respective
unit normals are proportional to $Z^{-t}\omega,Z^{-t}\omega'$,
with angle sine $\gtrsim|\omega\wedge\omega'|$ by uniform
invertibility. On these two normal coordinates the $x_i$ derivative
has rows $c_i$ and $c_i'$ times the respective unit normals. Its
two-dimensional Jacobian is $\gtrsim\tau^3$. Taking the exterior
product with the angular columns proves the claim.

Use bounded stereographic charts, so that the maps are rational of
bounded degree with denominators bounded away from zero.
Partition according to a maximal minor, fix the other variables, and
apply change of variables with multiplicity. For fixed target the
number of nonsingular solutions in each slice is bounded by B\'ezout's
inequality after clearing the denominators. Hence the good contribution
is $O(\tau^{-3}a_*^2)$ by integrating over $A_i\times A_i$. All chart
bounds are uniform in the fixed outer points. Cauchy--Schwarz gives
\[
 \int_{A_i} T(x_i)\dd x_i
 \lesssim a_*^{1/2}(\tau a_*+\tau^{-3}a_*^2)^{1/2}
 \lesssim a_*^{1+1/8}
 \quad\text{at }\tau=a_*^{1/4}.
\]
Integration in the other $x_j$ proves \eqref{eq:qmass}.

\subsection{Gain when a face is confined to a slab}
We record a second consequence of \eqref{eq:qfiber}. If $n$ of the
$d$ sets are contained in the same slab of width $Ch$, $0<h<1$,
then
\begin{equation}\label{eq:qslab}
             \int \mathcal P^2\lesssim h^{2n-1}.
\end{equation}
Indeed, those sets give $O(h^n)$ in outer volume. Let $\theta$ be
the unit normal. The column projections of $XU$ have vector
$U^tX^t\theta$. Its mean is fixed and its centered part is uniform
on a sphere in $H$ of radius $|Z^t\theta|\asymp1$. If $n$ of its
entries are specified up to $O(h)$, so is the last by the fixed sum.
The allowable spherical portion has measure $O(h^{n-1})$.

\subsection{A strict dimension inequality}
Identify $\xi$ with a quadratic polynomial modulo constants, so
$L_z\xi=\nabla P_\xi(z)$ as in Section~\ref{sec:multilinear}.
Choose representatives $z_i$ in the vertex boxes. Suppose that for
each $i$ a further point $y_i$ in some group $j(i)\ne i$ has distance
at least $h$ from the hyperplane through all $z_j$ with $j\ne i$.
Form a list in each group consisting of its representative and all
further points assigned to it. Repetitions are allowed. Give every
entry in a group equal weight, totaling one per group.

These lists satisfy \eqref{eq:ml-strict}. For every transversal choice
of one point in each group the gradient maps are jointly injective,
since an affine gradient vanishing on a simplex vanishes identically.
For any subspace $V$, the sum of the dimensions of its images is
therefore at least $\dim V$. If its weighted average were $\dim V$,
equality would hold for every choice, in particular for the $z_i$.
For this choice the image of $V$ is the direct product of the
individual images. Hence $V$ is spanned by members whose gradients
vanish at all but one vertex. If $\lambda_i$ is the corresponding
barycentric coordinate, the polynomials with vanishing gradient on the
opposite face are precisely the multiples of $\lambda_i^2$ modulo
constants. Indeed the affine gradient must be a vector times $\lambda_i$,
and symmetry of the Hessian makes this vector parallel to
$\nabla\lambda_i$.

Consequently $V=\operatorname{span}\{\lambda_i^2:i\in I\}$ for some
subset $I$. If $I$ is nonempty, choose $i\in I$ and replace
$z_j$ by $y_i$ with $j=j(i)$. At that point $\lambda_i(y_i)\ne0$
and $\lambda_j(y_i)$ is bounded away from zero by smallness of the
original boxes. If $j\notin I$, the rank at this group increases from
zero. If $j\in I$, it increases from one to at least two since the
gradients of two distinct barycentric coordinates are independent
for $n\ge2$. All other ranks are unchanged, a contradiction.
This proves strictness. For each of the finitely many assignments
$j(i)$ the closed boxes and the stated distance conditions define
compact semialgebraic families as in Proposition~\ref{prop:multilinear}.

\subsection{Summing the quadratic levels}
We prove \eqref{eq:qfreq}. For $0<t<1$ small take $h=t^\kappa$,
where $\kappa>0$ will be fixed below. Partition each vertex box into
at most $C h^{-C_1}$ cells of diameter $\le h^{C_0}/2$ with
$C_0\ge2$ as large as needed in Proposition~\ref{prop:multilinear}
for the finitely many lists. Use fixed centers belonging to the cells. For the finitely many
lists we take the smallest improvement $\delta$ and enlarge the
other constants uniformly, using $|Ef_{ij}|\le1$ for our inputs.
For each $\xi$ with $\mathcal P(\xi)>t$ call a cell $Q$ of group $i$
significant if
\[
 |E(f_i\one_Q)(\xi)|\ge (2M_i)^{-1}|F_i(\xi)|,
\]
where $M_i$ is the cell count of this group. The sum of absolute
values of the discarded terms is at most $|F_i|/2$.
Choose a significant representative in each group.

If for every face there is a significant center in a group other than
the omitted one, at distance at least $h$ from the face hyperplane,
use these centers as the $y_i$ above. Proposition~\ref{prop:multilinear}
applies. The weighted product of the significant extensions, with
weights totaling one in each group, is $\gtrsim h^C t$ at this
frequency. The number of lists is polynomial in $h^{-1}$. Markov's
inequality and \eqref{eq:ml-global}, using input norms $O(1)$,
bound the measure in this case by
\[
                     C h^{-C}t^{-2(1-\delta)} .
\]
Here and below the exponents $C,\delta>0$ are independent of $\kappa$.

In the other case all significant centers of the $n$ groups forming
some face lie in a common slab of width $2h$.
Discretize bounded offsets and unit normals at resolution $h$,
giving $O(h^{-n})$ possible enlarged slabs. For each choice retain
all cells of these $n$ groups with centers in that enlarged slab.
These cutoffs are fixed for the given slab and contain every significant
cell of the groups in question. The restricted extensions have
modulus at least $|F_i|/2$ there. Their supports are in a slab of
width $O(h)$, so \eqref{eq:qslab} bounds the measure in this case by
\[
                      C h^{-n}t^{-2}h^{2n-1}
                       = C t^{-2}h^{n-1}.
\]
Choose $\kappa>0$ with $C\kappa<\delta$ in the first bound.
The combined distribution is $O(t^{-2+\epsilon_1})$ for some
$\epsilon_1>0$. The remaining levels are controlled by \eqref{eq:qmass}
and the uniform bound on $\mathcal P$. Layer cake gives \eqref{eq:qfreq}
for $0<\epsilon_0<\epsilon_1$. This completes the proof of
\eqref{eq:weighted} when $k=2$ and $n\ge2$.

\section{From a strict local product estimate to the Lorentz endpoint}
\label{sec:gaussian}

For any $(n,k)\in\mathcal G$ write $v_0=0$, $v_i=e_i$ for $1\le i\le n$ and $p=\chi+n$.
The preceding sections prove \eqref{eq:weighted} for all these pairs. In this section we allow the slightly weaker hypothesis that there are small bounded open
neighborhoods $U_i$ of $v_i$ and a number
\[
  1\le \ell<\frac{p}{n+1}
\]
such that, for measurable $B_i\subset U_i$ and $\abs{g_i}\le\one_{B_i}$,
\begin{equation}\label{eq:g-local}
  \int_{\R^N}\prod_{i=0}^n\abs{Eg_i(\xi)}^\ell\dd\xi
     \lesssim \prod_{i=0}^n\abs{B_i}.
\end{equation}
Shrink the $U_i$ so that every choice $u_i\in\overline{U_i}$ gives
a simplex of determinant bounded away from zero. We prove
\begin{equation}\label{eq:g-endpoint}
  \norm{Ef}_{L^{p,\infty}(\R^N)}
      \lesssim \norm{f}_{L^{p/n,p}([0,1]^n)} .
\end{equation}
The strict inequality on $\ell$ will pay for small losses in finding
a simplex and for summation over the amplitude levels.

\subsection{An integral over small simplices}

Write $[x_0,\ldots,x_n]=\abs{\det(x_1-x_0,\ldots,x_n-x_0)}$.
For measurable sets $A_i\subset\R^n$ of finite measure and $D>0$,
\begin{equation}\label{eq:g-radon}
 \int_{[x_0,\ldots,x_n]\le D}
       \prod_{i=0}^n\one_{A_i}(x_i)\dd x_0\cdots\dd x_n
   \lesssim D\prod_{i=0}^n\abs{A_i}^{n/(n+1)}.
\end{equation}

When $n=1$, integration in either order bounds the left side by
$2D\min(|A_0|,|A_1|)\le2D|A_0|^{1/2}|A_1|^{1/2}$.
Assume now $n\ge2$ for the rest of this subsection.

Let $\mathcal R a(\theta,s)$ denote the integral of $a$
on the hyperplane $H(\theta,s)=\{x:\theta\cdot x=s\}$, with Euclidean
surface measure and $\theta\in S^{n-1}$. Let $M_s$ be the centered
Hardy--Littlewood maximal operator in $s$. For almost every first
$n$ points the hyperplane they span is unique. If $V$ is the
$(n-1)$-dimensional parallelepiped volume of their differences from
$x_0$, the allowed last points lie at distance at most $D/V$ from
this hyperplane. Their integral is at most
$2(D/V)M_s\mathcal R\one_{A_n}(\theta,s)$.
The change of variables from the first $n$ points to their hyperplane
and $n$ points on it has Jacobian a constant times $V$, with respect to
$\dd\theta\dd s$ and the product of surface measures. Indeed, in the
chart $x_n=b+w\cdot x'$ the Jacobian with respect to $\dd b\dd w$
and the projected points is the absolute determinant of the rows
$(1,x_i')$, equal to $V/(1+\abs w^2)^{1/2}$. Each surface measure
contributes $(1+\abs w^2)^{1/2}$ and
$\dd\theta\dd s=(1+\abs w^2)^{-(n+1)/2}\dd w\dd b$ on the upper
hemisphere. The Jacobian cancels $1/V$. H\"older with $n+1$ equal
exponents, maximal boundedness and
\[
   \norm{\mathcal R a}_{L^{n+1}(S^{n-1}\times\R)}
        \lesssim \norm{a}_{L^{(n+1)/n}(\R^n)}
\]
prove \eqref{eq:g-radon}.

For completeness, the last display follows by analytic interpolation
of the convolution of $\mathcal R a$ in $s$ with
$\abs{s}^{z-1}/\Gamma(z/2)$, continued as a distribution. At $z=0$
this kernel is the unit point mass. On $\operatorname{Re}z=1$
the operator maps $L^1$ to $L^\infty$. On
$\operatorname{Re}z=-(n-1)/2$ its Fourier transform in $s$ is
$c_z\abs{\tau}^{-z}\widehat a(\tau\theta)$, so polar coordinates
and Plancherel give the $L^2$ bound. Here
$c_z=\pi^{1/2-z}/\Gamma((1-z)/2)$ for the $2\pi$ convention, by the
one-dimensional Fourier transform of a power. The boundary constants
have at most exponential growth, absorbed by multiplication by
$e^{z^2}$. Interpolation at zero gives the asserted exponents.

\subsection{A test on a narrow slab}

Fix $\psi\in C_c^\infty(\R)$ equal to one on $[-1,1]$.
For $0<r\le1$, the function
\[
      (1-e^{-\pi y^2})\psi(y/r)
\]
is a superposition of translates of Gaussians
$e^{-\pi((y-b)/s)^2}$ of widths $0<s\le r$, with total variation of
the coefficients at most $Cr^2$. To verify this, change variables
to $u=y/r$. The resulting function $a(u)$ has every Schwartz
seminorm $O(r^2)$. Use a smooth dyadic partition of unity on the
Fourier line with low piece at scale one and subsequent pieces at
$2^j$, $j\ge1$. For the $j$th cutoff $\varphi_j$, including $j=0$,
write
\[
   \widehat b_j(\tau)
      =2^j e^{\pi 2^{-2j}\tau^2}\varphi_j(\tau)\widehat a(\tau).
\]
The functions $\widehat b_j(2^j\cdot)$ have fixed compact support and
$C^2$ norms $O(r^2 2^{-2j})$ by rapid decay. Hence
$\norm{b_j}_1\lesssim r^2 2^{-2j}$ by two integrations by parts.
The identity $a=\sum_{j\ge0} b_j*e^{-\pi 2^{2j}(\cdot)^2}$ gives the
claim after undoing the change of variables.

\subsection{The choice of a Gaussian and of the amplitude levels}

Use Borel representatives of the amplitudes. First let $f$ have only finitely many nonempty levels
$A_j=\{2^{j-1}<\abs f\le2^j\}$. Set
\[
   a_j(x)=2^{-j}e^{\pi(\abs x^2-n)}f(x)\one_{A_j}(x),
   \qquad \abs{a_j}\le\one_{A_j}.
\]
Fix $\lambda>0$ and $\xi$ with $\abs{Ef(\xi)}>\lambda$.
Write $e_\xi(x)=e^{2\pi i\xi\cdot\Phi(x)}$.
For an invertible affine map $T(u)=Bu+b$ with $\norm B\le1$
in operator norm put
\[
 G_T(x)=e^{-\pi\abs{T^{-1}x}^2},\qquad d=\abs{\det B},\qquad
 I_j(T;g)=2^j\int a_j(x)e_\xi(x)G_T(x)g(T^{-1}x)\dd x .
\]
Choose a parameter $0<\eta\le1/4$, to be fixed at the end.
Maximize over $T$ the quantity
\begin{equation}\label{eq:g-max}
 S(T)=\sum_j w_j(d)\abs{I_j(T;1)},\qquad
 w_j(d)=1+\left(\frac{\lambda}{2^jd}\right)^\eta .
\end{equation}
The identity map gives $S\ge e^{-\pi n}\lambda$.
A maximum $M$ is attained. Indeed $\abs{I_j(T;1)}\le 2^jd$, so the
finite sum tends uniformly to zero as $d\to0$, and for $d$ bounded
below it tends to zero as $\abs b\to\infty$. Use continuity on the
remaining compact set.

Fix a maximizing $T$ and let
\[
 m=\left\lfloor\log_2(\lambda/d)\right\rfloor,\qquad
 \Delta=\lambda 2^{-m},\qquad \Delta/2<d\le \Delta.
\]
For $h=j-m<0$ the corresponding summand is
$O(\lambda 2^{(1-\eta)h})$. Discarding $h<-C$ therefore costs at most
$M/2$. On the remaining range the weights are bounded. Since
$\sum_h(1+\abs h)^{-2}<\infty$, there is a level $j_0=m+h_0$ with
\begin{equation}\label{eq:g-first}
   h_0\ge-C,\qquad
   \abs{I_{j_0}(T;1)}\gtrsim(1+\abs{h_0})^{-2}M.
\end{equation}

Let $y(u)=\theta\cdot u-s$ be any affine equation with $\abs\theta=1$
and put $\gamma(u)=e^{-\pi y(u)^2}$. Completing the square shows that
$G_T(x)\gamma(T^{-1}x)$ is a constant at most one times another
admissible Gaussian of volume $d'=d/\sqrt2$. In normalized coordinates
the new quadratic form has matrix $I+\theta\theta^t$, so the linear
part of the new frame is still a contraction. Maximality gives
\begin{align}
 \sum_j w_j(d')\abs{I_j(T;1-\gamma)}
 &\ge \sum_j (w_j(d')-w_j(d))\abs{I_j(T;1)} \notag\\
 &\gtrsim \eta\,2^{-\eta h_0^+}(1+\abs{h_0})^{-2}M
       =:\delta M,\label{eq:g-gap}
\end{align}
where $h^+=\max(h,0)$ and a sufficiently small absolute factor is
understood in the definition of $\delta$. In particular $0<\delta\le1$.
The same completion of squares for a translated Gaussian in $y$ of
width at most one yields volume at most $d'$. The weights increase
as volume decreases. The preceding superposition bound therefore gives
\[
  \sum_j w_j(d')\abs{I_j(T;(1-\gamma)\psi(y/r))}
       \lesssim r^2 M .
\]
Take $r=c\sqrt\delta$ with $c>0$ sufficiently small. For
$g=(1-\gamma)(1-\psi(y/r))$ the left hand side of
\eqref{eq:g-gap} with $1-\gamma$ replaced by $g$ is at least
$\delta M/2$. Crucially, $g$ vanishes throughout $\abs y\le r$.

There exists an integer $H\ge0$ with
\begin{equation}\label{eq:g-H}
 H\le C\eta h_0^+ + C\log(2+\abs{h_0})+C_\eta
\end{equation}
such that discarding $h=j-m<-H$ costs at most $\delta M/4$.
Indeed the discarded sum is $O(\lambda 2^{-3H/4})$, since $g$ is
bounded. Fix $H=\lceil C(1+\log(1/\delta))\rceil$ with a sufficiently large constant.
Selecting a summand as in \eqref{eq:g-first} gives a $j=m+h$ with
\begin{equation}\label{eq:g-select}
 h\ge-H,\qquad
 \abs{I_j(T;g)}\gtrsim
    \delta 2^{-\eta H}(1+\abs h)^{-2}M .
\end{equation}
All these bounds are uniform in the hyperplane.

\subsection{Smooth localization at the vertices}

In the following estimates the notation $C_\eta P^C$ permits constants
depending on $\eta$ and fixed data, with every exponent $C$ independent
of $\eta$. A lower bound $c_\eta P^{-C}$ has the corresponding meaning.
We choose $n+1$ levels $j_i=m+h_i$ and centers $z_i$ in the normalized
$u$-coordinates. After the choices put
\[
    P=2^{\eta h_0^+}\left(2+\sum_{i=0}^n\abs{h_i}\right).
\]
In particular $r^{-1},\delta^{-1},2^H\le C_\eta P^C$.
We describe how to choose each center before the later levels are
known, so that localization at an arbitrarily fine scale remains
possible.

For the first level use \eqref{eq:g-first} and $g=1$. For each subsequent
level choose a hyperplane through the preceding centers and use
\eqref{eq:g-select} with its function $g$. In either case, at the
chosen level $j=m+h$ multiply $g$ by a smooth cutoff equal to one on
$\abs u\le R$ and supported on $\abs u\le2R$, with
\[
  R=C\big(1+h^++\log(2+\abs h)+H+\log(1/\delta)\big)^{1/2}.
\]
For large enough fixed $C$ the error is at most half the guaranteed
lower bound, by the Gaussian tail $O(2^jd e^{-cR^2})$.
Multiply successively by smooth nonnegative lattice partitions of
unity at scales $1,1/2,1/4,\ldots$, using rescaled translates of a
fixed compactly supported function bounded by one. At each step
retain the term of largest absolute integral. At the first step
there are $O((1+R)^n)$ possible terms and subsequently only $O(1)$,
since the previous support has diameter comparable to or smaller
than the previous scale. The nested compact supports of the products
have a common point $z_i$ and diameter tending to zero. For $i>0$
this point has distance at least $r$ from the chosen hyperplane.
Consequently
\[
    [z_0,\ldots,z_n]\ge r^n,\qquad
    \max_i\abs{z_i}\le C_\eta P^C .
\]
Here we used successive distances to the affine spans, each of
which is at least the distance to the chosen hyperplane.

At every dyadic scale $0<\rho\le1$, the retained smooth multiplier
$g_{i,\rho}$ has support within $C\rho$ of $z_i$ and satisfies
\begin{equation}\label{eq:g-bump}
 \abs{I_{j_i}(T;g_{i,\rho})}\ge c_\eta P^{-C}\rho^C\lambda,
 \qquad
 \norm{g_{i,\rho}}_{C^a}\le C_{a,\eta}P^{C_a}\rho^{-a}
 \quad (a\ge0).
\end{equation}
The first inequality follows by multiplying the losses in the
successive finite partitions. For the second, all undifferentiated
partition factors have modulus at most one. The sum of inverse
scales is $O(\rho^{-1})$, so the product rule gives the bound,
including the derivatives of $g$ of order $b$ bounded by $C_b r^{-b}$.

\subsection{Counting affine frames}

For an affine frame $S(u)=Au+b$ put $D_S=\abs{\det A}$ and
$\dd\omega(S)=D_S^{-n-1}\dd A\dd b$. This is left Haar measure on
the affine group, as follows immediately by change of variables.
Let $Z$ be the affine map carrying $v_i$ to $z_i$. The linear parts
of $Z$ and $Z^{-1}$ and the translations are bounded by $C_\eta P^C$
by the determinant bound above. Use all frames
\[
             S=T\circ Z\circ V,\qquad V\in\mathcal V ,
\]
where $\mathcal V$ is a fixed small relatively compact open
neighborhood of the identity such that $V^{-1}v_i$ stays in a
compact subset of $U_i$. This set of frames has fixed positive Haar
measure. For each such frame
\begin{equation}\label{eq:g-dets}
     c_\eta P^{-C}\Delta\le D_S\le C_\eta P^C \Delta .
\end{equation}
Choose a common dyadic $\rho\ge c_\eta P^{-C}$ small enough that
the pullback of each multiplier in \eqref{eq:g-bump} by $Z\circ V$
is supported in $U_i$ for all $V\in\mathcal V$.
This is possible by the inverse norm bound. Thus the smooth functions
\[
  b_i(u)= e^{-\pi\abs{Z(V(u))}^2}g_{i,\rho}(Z(V(u)))
\]
are supported in $U_i$ and have every fixed $C^a$ norm bounded by
$C_{a,\eta}P^{C_a}$.

Write $\Phi(Su)=\Phi(S0)+L_S\Phi(u)$, so
$\abs{\det L_S}=D_S^\chi$. Changing variables in \eqref{eq:g-bump}
gives
\begin{equation}\label{eq:g-large}
 \abs{E((a_{j_i}\circ S)b_i)(L_S^t\xi)}
    \ge c_\eta P^{-C}2^{-h_i}\qquad(0\le i\le n).
\end{equation}
The multipliers in this statement may depend on $\xi$. To remove
this dependence, expand on a fixed large cube with period $K$
containing all the $U_i$ in its interior. Define
\[
  F_{i,S}(\zeta)=\sum_{\nu\in\mathbb Z^n}(1+\abs\nu)^{-n-2}
       \abs{E\big((a_{j_i}\circ S)\one_{U_i}
                       e^{2\pi i\nu\cdot u/K}\big)(\zeta)}.
\]
The $C^{n+2}$ bound on $b_i$ gives, for the same frames,
$F_{i,S}(L_S^t\xi)\ge c_\eta P^{-C}2^{-h_i}$, after adjusting
constants. On the other hand, expanding the product and applying
Minkowski in $L^\ell$ and \eqref{eq:g-local} gives
\begin{equation}\label{eq:g-int}
 \int_{\R^N}\prod_{i=0}^n F_{i,S}(L_S^t\xi)^\ell\dd\xi
 \lesssim D_S^{-\chi-n-1}
            \prod_{i=0}^n\abs{A_{j_i}\cap S(U_i)} .
\end{equation}
Indeed the normalized support measures are
$D_S^{-1}\abs{A_{j_i}\cap S(U_i)}$.

For fixed $m$ and $\mathbf h=(h_0,\ldots,h_n)$ let
$\mathcal B_{m,\mathbf h}$ consist of the frequencies for which the
set of frames satisfying \eqref{eq:g-dets} and all these lower bounds
on $F_{i,S}$ has Haar measure at least $\omega(\mathcal V)$.
These sets are measurable by integration, and the preceding argument
covers $\{\abs{Ef}>\lambda\}$ by their union over $h_0\ge-C$ and
$h_i\ge-H$ for $i>0$. Integrating the product majorant in
\eqref{eq:g-int}, using $\chi+n=p$, yields
\begin{equation}\label{eq:g-before}
 \abs{\mathcal B_{m,\mathbf h}}
 \le C_\eta P^C 2^{\ell\sum_i h_i}\Delta^{-p-1}
    \int_{S\ \mathrm{satisfying}\ \eqref{eq:g-dets}}
        \prod_{i=0}^n\abs{A_{j_i}\cap S(U_i)}\dd\omega(S).
\end{equation}
For any fixed tuple $x_i\in S(U_i)$ its determinant is at most
$C_\eta P^C \Delta$. Moreover the set of such frames has bounded Haar
measure uniformly in the tuple. Indeed if $X$ is the affine map
sending $v_i$ to $x_i$, then $S^{-1}X$ belongs to a fixed compact
subset of the affine group because $S^{-1}x_i\in U_i$. Thus $S$
is in a left translate by $X$ of a fixed compact set. By Fubini and
\eqref{eq:g-radon} the integral in \eqref{eq:g-before} is at most
\[
    C_\eta P^C \Delta\prod_{i=0}^n\abs{A_{j_i}}^{n/(n+1)} .
\]

\subsection{Summation}

Put $c_j=2^j\abs{A_j}^{n/p}$ and $\sigma=p/(n+1)-\ell>0$.
Since $\Delta=\lambda 2^{-m}$ and $j_i=m+h_i$, we obtain
\[
  \lambda^p\abs{\mathcal B_{m,\mathbf h}}
      \le C_\eta P^C 2^{-\sigma\sum_i h_i}
            \prod_{i=0}^n c_{m+h_i}^{p/(n+1)}.
\]
For each $\mathbf h$ the sum in $m$ of the product is at most
$\sum_j c_j^p$ by H\"older. The remaining coefficient is summable
in $\mathbf h$ for fixed sufficiently small $\eta$. Indeed, using
\eqref{eq:g-H} and $h_0\ge-C$, it is bounded by
\[
 C_\eta\left(2+\sum_i h_i^+\right)^C
         2^{C\eta h_0^+-\sigma\sum_i h_i^+}.
\]
The number of choices of negative entries at fixed positive parts
is at most $C_\eta(2+h_0^+)^C$ by the same bound.
All polynomial exponents and the coefficient of $\eta h_0^+$ are
independent of $\eta$, so choose $C\eta<\sigma/2$.
Consequently
\[
 \lambda^p\abs{\{\abs{Ef}>\lambda\}}
   \lesssim\sum_j 2^{jp}\abs{A_j}^n
   \lesssim \int_0^\infty t^{p-1}\abs{\{\abs f>t\}}^n\dd t .
\]
The last inequality follows by integrating over
$[2^{j-2},2^{j-1}]$. Since $p/n>1$, the indicated Lorentz space
on the cube embeds in $L^1$. Truncating to finitely many levels
therefore gives uniform convergence of the extensions and proves
\eqref{eq:g-endpoint} in general.

\section{The parabola}\label{sec:parabola}
Here $D=[0,1]$, $p_0=4$ and
$Ef(u,v)=\int_D f(x)e(ux+vx^2)\dd x$. We extend $f$ by zero.
We give details because in this case the critical ball moment and the
global weak estimate behave differently.

\subsection{The open range and the logarithmic upper bounds}
The map $(x,y)\mapsto (x+y,x^2+y^2)$ has Jacobian of modulus $2|x-y|$
and its two preimages off the diagonal differ by interchange of $x,y$.
Consequently $(Ef)^2$ is the inverse Fourier transform of a density
whose value there is $f(x)f(y)/|x-y|$. For $q>4$ put $a=q/(q-2)\in(1,2)$.
If $|f|\le\one_A$, Hausdorff--Young gives
\[
 \norm{Ef}_q^{2a}\le\int_{A\times A}|x-y|^{1-a}\dd x\dd y
 \lesssim_a |A|^{3-a}.
\]
For each $x$ the inner integral is bounded by the integral on the
interval of length $|A|$ centered at $x$. Since $(3-a)/(2a)=1-3/q$,
restricted interpolation between two neighboring exponents yields
$E:L^{r,s}\to L^{q,s}$ whenever $1/r+3/q=1$, $q>4$ and $1\le s\le\infty$.

For $f\in L^4(D)$ split $(Ef)^2=N_\delta+F_\delta$ according as
$|x-y|\le\delta$ or $|x-y|>\delta$, where $0<\delta<1$. Plancherel gives
\[
 \norm{F_\delta}_2^2
 =\iint_{|x-y|>\delta}\frac{|f(x)f(y)|^2}{|x-y|}\dd x\dd y
 \le 2\log(1/\delta)\norm f_4^4 .
\]
Writing $y=x-h$ and using Plancherel in $u$ at fixed $h,v$ gives
\[
 \sup_v\norm{N_\delta(\cdot,v)}_2
 \le 2^{-1/2}\int_{|h|\le\delta}\norm{f(\cdot)f(\cdot-h)}_2\dd h
 \lesssim\delta\norm f_4^2 .
\]
Also $\norm{N_\delta}_\infty\le2\delta\norm f_2^2$ by Cauchy--Schwarz.
Using $\delta=R^{-1/2}$ on $B_R$ and $\delta=V^{-1/2}$ on arbitrary
sets of area at most $V$ gives, for $R,V\ge2$,
\begin{equation}\label{eq:para-upper}
 \norm{Ef}_{L^4(B_R)}^2\le (\sqrt{\log R}+C)\norm f_4^2,
 \qquad
 \sup_{|S|\le V}\norm{Ef}_{L^4(S)}^2\le (\sqrt{\log V}+C)\norm f_4^2 .
\end{equation}
For $\norm f_4\le1$ and $0<\lambda<1$ use $\delta=\lambda^2/4$.
On $\{|Ef|>\lambda\}$ one has $|F_\delta|>\lambda^2/2$, hence
\begin{equation}\label{eq:para-unif}
 \lambda^4\mu_{Ef}(\lambda)\lesssim \log(2/\lambda).
\end{equation}

\subsection{Exact asymptotics for a fixed amplitude}
For $\sigma=\pm1$ and $w>0$ take $v=\sigma w/2$, $u=-\sigma wy$.
The area element is $\tfrac12 w\dd w\dd y$. Completing the square gives
\[
 |Ef(u,v)|=w^{-1/2}|G_w^\sigma(y)|,\qquad
 G_w^\sigma(y)=w^{1/2}\int f(x)e\big(\sigma w(x-y)^2/2\big)\dd x.
\]
The Fourier multiplier of this convolution is
$e(\sigma/8)e(-\sigma\xi^2/(2w))$, as follows by Gaussian damping.
Thus $\norm{G_w^\sigma}_2=\norm f_2$ and $G_w^\sigma\to e(\sigma/8)f$
in $L^2$ as $w\to\infty$. In particular
$\liminf_{w\to\infty}\int_D |G_w^\sigma|^4\ge\norm f_4^4$ by Fatou
along subsequences. Integrate over $y\in D$, $1\le w\le R/2$, a region
inside $B_R$, with weight $\dd w/(2w)$ for each sign. Together with
\eqref{eq:para-upper} this proves
\begin{equation}\label{eq:para-log}
 \lim_{R\to\infty}\frac1{\log R}\int_{B_R}|Ef|^4=\norm f_4^4 .
\end{equation}

The substitution $t=\lambda^2 w$ gives
\[
 \lambda^4\mu_{Ef}(\lambda)
 =\frac12\sum_{\sigma=\pm1}\int_0^\infty
 t\,\big|\{y:|G_{t/\lambda^2}^\sigma(y)|>\sqrt t\}\big|\dd t .
\]
For almost every $t>0$ the measure converges to $\mu_f(\sqrt t)$ by
$L^2$ convergence, since the distribution has at most countably many
discontinuities. Fatou gives a lower limit of at least
$A_f=\norm f_4^4/2$. If $f$ has bounded variation, the second derivative
estimate, integrated against the variation of $f$, bounds $G_w^\sigma$
uniformly. The integrand then vanishes for $t$ large and is at most
$\norm f_2^2$ everywhere. Dominated convergence gives the ordinary limit
$A_f$ in this case.

For all $f\in L^4(D)$ we claim
\begin{equation}\label{eq:para-mean}
 \liminf_{\lambda\downarrow0}\lambda^4\mu_{Ef}(\lambda)
 =\lim_{\lambda\downarrow0}\frac{\int_\lambda^1 t^3\mu_{Ef}(t)\dd t}
                                    {\log(1/\lambda)}
 =A_f .
\end{equation}
Indeed, for $g$ of bounded variation and $|S|\le V$, layer cake gives
\[
 \int_S |Eg|^4\le 1+4\int_{V^{-1/4}}^\infty t^3\mu_{Eg}(t)\dd t
 =(A_g+o(1))\log V\qquad(V\to\infty).
\]
Approximation in $L^4$ by such $g$, Minkowski and the second bound
in \eqref{eq:para-upper} show that
\[
 \limsup_{V\to\infty}\frac{1}{\log V}\sup_{|S|\le V}
       \int_S |Ef|^4\le A_f .
\]
Take $S=\{|Ef|>\lambda\}$. By \eqref{eq:para-unif} and scaling, for
nonzero $f$ and small $\lambda$ we can take
$V=C_f\lambda^{-4}\log(2/\lambda)$. Since
$4\int_\lambda^1 t^3\mu_{Ef}(t)\dd t\le\int_S |Ef|^4$,
the upper limit of the logarithmic average is at most $A_f$.
The lower limit already proved gives \eqref{eq:para-mean}.
For the zero function the two claims are immediate. The same approximation, using
$\mu_{Ef}(\lambda)\le\mu_{Eg}(\lambda/2)+\mu_{E(f-g)}(\lambda/2)$
and \eqref{eq:para-unif}, gives
$\lambda^4\mu_{Ef}(\lambda)=o_f(\log(1/\lambda))$.

\subsection{Sharp failure of the weak endpoint}
We give a quantitative planar tube construction. Let $m\ge2$,
$\delta=2^{-m}$ and $x_j=j\delta=\sum_{l=1}^m d_l(j)2^{-l}$, with
binary digits $d_l(j)$ and $0\le j<2^m$. Set
\[
 b_j=\sum_{l=1}^m (l/m)d_l(j)2^{-l},\qquad
 T_j=\{(y,t):0\le t\le1,\ |y+b_j-tx_j|\le\delta\},\qquad
 M=\sum_j\one_{T_j}.
\]
The union has area $O(1/m)$. In fact for $i/m\le t\le(i+1)/m$,
$0\le i<m$, freeze the first $i$ digits. The remaining contribution
to $tx_j-b_j$ has modulus at most
$\sum_{l>i}(l-i)2^{-l}/m\le 2^{1-i}/m$.
The $2^i$ choices give total section length $O(1/m+2^i\delta)$,
which yields the assertion upon integration in $t$.
Also $\int M=2$ and $\int M^2\lesssim m$, since
$|T_j\cap T_l|\lesssim\delta/(1+|j-l|)$ by the slope difference.
The part with $M<c m$ carries at most one unit of mass for small
fixed $c>0$. Cauchy--Schwarz gives $|\{M\ge c m\}|\gtrsim1/m$.

For a small fixed $a>0$ put
\[
 f_j(x)=\one_{[x_j,x_j+a\delta]}(x)e(\delta^{-2}b_j x),
 \qquad f=\sum_j\varepsilon_j f_j
\]
with independent uniform signs, so $|f|\le1$. At
$(u,v)=(\delta^{-2}y,-\delta^{-2}t/2)$ the phase variation on the
$j$th interval is at most $a+a^2/2$ on $T_j$. Thus
$|Ef_j|\gtrsim\delta$ there. At each point with $M\ge cm$ the random
sum has second moment at least $c' m\delta^2$ and fourth moment at
most three times the square of its second moment. Paley--Zygmund
and integration give a choice of signs with
\[
 |\{(u,v)\in B_{C\delta^{-2}}:|Ef(u,v)|>\lambda_m\}|
 \gtrsim \delta^{-4}/m,\qquad \lambda_m=c''\delta\sqrt m .
\]
Successive $\lambda_m$ are comparable and $\log(1/\lambda_m)\asymp m$.
Together with \eqref{eq:para-upper} and \eqref{eq:para-unif} this proves
\begin{equation}\label{eq:para-sharp}
 \sup_{\norm f_\infty\le1}\lambda^4\mu_{Ef}(\lambda)
 \asymp\log(1/\lambda),\qquad
 \sup_{\norm f_\infty\le1}\norm{Ef}_{L^{4,\infty}(B_R)}^4
 \asymp\log R
\end{equation}
as $\lambda\downarrow0$ and $R\to\infty$, respectively.
Both equivalences also hold with the $L^4$ unit ball.
In particular some fixed bounded $f$ has
$\limsup_{\lambda\downarrow0}\lambda^4\mu_{Ef}(\lambda)=\infty$.
Otherwise \eqref{eq:para-unif} and boundedness of $Ef$ would give
$Ef\in L^{4,\infty}$ for every bounded $f$. The graph would be closed
since convergence of the inputs in $L^\infty(D)$ gives uniform
convergence of their extensions, while convergence in $L^{4,\infty}$
implies convergence in measure. The closed graph theorem for the
equivalent Banach norm on $L^{4,\infty}$ would contradict
\eqref{eq:para-sharp}.
For the constant amplitude, the finite limit at zero and \eqref{eq:para-unif} give $I_{1,2}\in L^{4,\infty}$. This proves Corollary~\ref{cor:parabola} and the parabola case of Corollary~\ref{cor:tail}.

\section{The Fourier transform in degree one}\label{sec:linear}

When $k=1$ we have $N=n$ and $\chi=1$. Here $Ef$ is the Fourier
transform of the zero extension of $f$, up to reflection. We separate
the uniform estimates for arbitrary amplitudes from the integrability
of the transform of the cube.

\subsection{The operator range}
For $2<q<\infty$, real interpolation of $L^1\to L^\infty$ and
Plancherel gives $L^{q',s}\to L^{q,s}$ for $1\le s\le\infty$,
where $1/q+1/q'=1$. Lorentz nesting and $|D|=1$ give all the claimed
bounds for $q>2$. For $q=2$ the sufficient conditions in Theorem~\ref{thm:main} are precisely
those giving the embeddings
\[
 L^{r,s}(D)\subset L^2(D),\qquad L^2(\R^n)\subset L^{2,t}(\R^n).
\]
We prove necessity with randomly signed step functions.

Let $f=\sum_Q \varepsilon_Q a_Q\one_Q$ on finitely many disjoint
cubes in $D$, with independent uniform signs. For each $\xi$,
\[
 \mathbb E|Ef(\xi)|^2=\sum_Q|a_Q E\one_Q(\xi)|^2,\qquad
 \mathbb E|Ef(\xi)|^4\le3(\mathbb E|Ef(\xi)|^2)^2
\]
by expansion. If the first expression is at least $H^2>0$ on a
frequency set of finite volume $V$, Cauchy--Schwarz gives
$\mathbb P(|Ef(\xi)|>H/2)\ge 3/16$ there.
Thus with probability bounded below by a positive constant the
superlevel set at $H/2$ has volume $\gtrsim V$, by averaging its
intersection with that frequency set. In particular some choice of
signs has weak $L^q$ quasi-norm $\gtrsim HV^{1/q}$. For a finite
output index $t$, the expected contribution of $[H/4,H/2]$ to the
$t$th power of the $L^{q,t}$ quasi-norm is
$\gtrsim (HV^{1/q})^t$. We may add these contributions over disjoint
height intervals without any independence between the events.

A cube of side $h$ satisfies $|E\one_Q|\gtrsim h^n$ on
$|\xi|\le c_n/h$. One such cube forces $1/r+1/q\le1$ by sending
$h$ to zero. On the equality line with $q>2$, take $J$ disjoint
cubes with sides $2^{-Mj}$, $1\le j\le J$, and $a_Q=|Q|^{-1/r}$.
The input quasi-norm is $O(J^{1/s})$, with $1/\infty=0$, since the
level heights are geometric and the volumes decrease geometrically.
Each cube gives $H\asymp |Q|^{1-1/r}$ and $V\asymp |Q|^{-1}$.
For large fixed $M$ the height intervals are disjoint, so a bound
with $t<\infty$ implies $J\lesssim J^{t/s}$, hence $s\le t$.

For a function whose modulus is constant on each cell of a uniform
grid of side $h$ in $D$, assign independent signs to the cells.
The same ball then gives
\[
 H\asymp h^{n/2}\norm f_2,\qquad V\asymp h^{-n}.
\]
With $|f|=\one_D$ this forces $q\ge2$. At $q=2$ it forces
$\norm f_2\lesssim\norm f_{L^{r,s}}$ for all such moduli, even for
a weak target. In particular when $r=2$, use the preceding geometric
cubes aligned with a common dyadic grid, with $a_Q=|Q|^{-1/2}$ and
signs on the finest cells. Then $J^{1/2}\lesssim J^{1/s}$, so $s\le2$.

To see that $q=2$ requires $t\ge2$ even for bounded inputs,
partition $D$ into $J=m^n$ equal cubes. Subdivide the $j$th cube
into cells of side $h_j=m^{-1}2^{-Mj}$ and take independent signs of
modulus one on all cells. The $j$th group alone contributes
$\gtrsim J^{-1}h_j^n$ to the second moment on $|\xi|\le c_n/h_j$.
Thus $H_j\asymp J^{-1/2}h_j^{n/2}$ and $V_j\asymp h_j^{-n}$.
The disjoint height intervals give an expected $t$th power at least
a constant times $J^{1-t/2}$ for finite $t$. This excludes $t<2$.

\subsection{The constant amplitude}
Set $g(u)=|\sin(\pi u)/(\pi u)|$, with $g(0)=1$, and $c=4/\pi^2$.
Then $|E\one_D(\xi)|=\prod_{i=1}^n g(\xi_i)$. The mean of
$|\sin(\pi u)|$ over one period is $2/\pi$, so integration of the
zero-mean remainder against $1/u$ gives
$\int_{-R}^R g(u)\dd u=c\log R+O(1)$. Comparing the ball with the
cubes of radii $R/\sqrt n$ and $R$ in the maximum norm gives
\[
 \int_{|\xi|\le R}|E\one_D(\xi)|\dd\xi
 = c^n(\log R)^n+O_n((\log R)^{n-1}).
\]
The full moment of order $p>0$ is finite exactly for $p>1$ by
Tonelli and the one-dimensional integral.

For the precise tail let $m_j(\lambda)$ be the distribution function
of the product of $j$ copies of $g$ in separate variables. Writing
$u=l+v$ on the positive half-line, $l\in\mathbb N_0$ and $0<v<1$,
the number of $l$ for which $g(l+v)>\lambda$ differs from
$|\sin(\pi v)|/(\pi\lambda)$ by at most one. Hence
$m_1(\lambda)=c/\lambda+O(1)$. For $j\ge2$ let $Y$ be the product
of the first $j-1$ factors. Integration in the last variable yields
\[
 \lambda m_j(\lambda)
 = c\int_{\{Y>\lambda\}}Y+O(\lambda m_{j-1}(\lambda))
 = c\int_\lambda^1 m_{j-1}(u)\dd u+O(\lambda m_{j-1}(\lambda)).
\]
Induction gives, as $\lambda\downarrow0$,
\[
 m_n(\lambda)\sim
 \frac{c^n}{(n-1)!}\,\lambda^{-1}\big(\log(1/\lambda)\big)^{n-1}.
\]
Thus at degree one the transform of the cube belongs to weak $L^1$
exactly in dimension one.

\section{Interpolation and sharpness}\label{sec:sharp}

We finish the proof of Theorem~\ref{thm:main}. For $q=\infty$, integration of the absolute value gives sufficiency, since $L^{r,s}(D)\subset L^1(D)$ for $r>1$ or $r=s=1$. Necessity follows by evaluating the continuous extension of a nonnegative bounded function at zero. Indeed, take $J$ disjoint cubes $Q_j$ with sides $2^{-j}$ and sum $|Q_j|^{-1}\one_{Q_j}$. The $L^1$ norm is $J$ whereas the $L^{1,s}$ quasi-norm is $O(J^{1/s})$, with the convention $1/\infty=0$.

For finite $q$ the case $k=1$ was proved in Section~\ref{sec:linear}. Henceforth let $k\ge2$ and $p=p_0$. For $(n,k)\in\mathcal G$, Section~\ref{sec:gaussian} gives \eqref{eq:g-endpoint} by \eqref{eq:weighted}. Real interpolation of $L^{p/n,1}\to L^{p,\infty}$ and $L^1\to L^\infty$ gives
\[
 E:L^{r,s}\longrightarrow L^{q,s}
 \quad\text{for}\quad q>p,\quad 1/r+\chi/q=1,\quad 1\le s\le\infty.
\]
For the parabola the same bounds follow from Section~\ref{sec:parabola}. Near a fixed $q$ on the open segment, one may use the two restricted estimates there as $L^{r_i,1}\to L^{q_i,\infty}$ bounds and interpolate. Lorentz nesting and the finite measure of $D$ give all stated sufficient conditions, including $t=1$ in the strict interior.

\subsection{Necessary conditions from one cube and from the constant input}
For a cube of side $\delta$ at the origin the extension of its indicator has modulus $\gtrsim\delta^n$ whenever each coefficient of degree $j$ has modulus $\le c\delta^{-j}$ with $c$ small. This region has volume comparable to $\delta^{-n\chi}$. Thus any bound $L^{r,s}\to L^{q,\infty}$ requires
\[
 \frac1r+\frac{\chi}{q}\le1.
\]
The lower bound $\mu_I(\lambda)\gtrsim\lambda^{-p}$ from Section~\ref{sec:lower} forces $q\ge p$ and rules out every finite $t$ when $q=p$. For the parabola \eqref{eq:para-sharp} rules out even $t=\infty$ at $q=p$, as every input space under consideration contains $L^\infty(D)$ continuously.

\subsection{The second index at the endpoint}
Choose disjoint cubes $Q_j$ of side $2^{-j}$ in $D$, $1\le j\le J$, and put
\[
 f_j=2^{jn^2/p}\one_{Q_j},\qquad
 g=\sum_{j=1}^J\varepsilon_j f_j
\]
with independent uniform signs. At heights comparable to $2^{jn^2/p}$ the distribution is $O(2^{-jn})$, and the part below the first height costs a constant. Consequently $\norm g_{L^{p/n,s}}\lesssim_s J^{1/s}$, including $s=\infty$.

Suppose that $L^{p/n,s}\to L^{p,\infty}$ held for some $s>p$. By layer cake,
\[
 \limsup_{R\to\infty}\frac1{\log R}\int_{B_R}|Eg|^p
 \le N\|Eg\|_{L^{p,\infty}}^p\lesssim J^{p/s}.
\]
Indeed one integrates the smaller of the ball volume and the weak bound up to $\norm g_1$. On the other hand
\[
 \mathbb E|Eg|^p\ge(\mathbb E|Eg|^2)^{p/2}
       =\left(\sum_j|Ef_j|^2\right)^{p/2}\ge\sum_j |Ef_j|^p .
\]
The moment scaling factor of $f_j$ under \eqref{eq:affine} is
$2^{jn^2}|Q_j|^{p-\chi}=1$. The transformed ball contains a ball of radius $c_j R$ for some $c_j>0$. By Section~\ref{sec:lower} each term therefore has logarithmically normalized lower limit bounded below by a common positive number. Fix $J$ and let $R\to\infty$ first. Averaging over the finitely many sign choices gives $J\lesssim J^{p/s}$, a contradiction.

\subsection{The second indices on the open scaling line}
Suppose $q>p$ and $1/r+\chi/q=1$. Take disjoint cubes $Q_j$ of sides $2^{-Mj}$ for $1\le j\le J$, with $M$ a sufficiently large fixed integer. Set $g_j=|Q_j|^{-1/r}\one_{Q_j}$ and $g=\sum_j\varepsilon_j g_j$ with independent uniform signs. Again $\|g\|_{L^{r,s}}\lesssim J^{1/s}$. Each $|Eg_j|$ is at least $cH_j$, where $H_j=|Q_j|^{1-1/r}$, on a bounded set $V_j$ of measure comparable to $|Q_j|^{-\chi}=H_j^{-q}$, by \eqref{eq:affine} and continuity at zero. At any point of $V_j$, conditioning on all signs except $\varepsilon_j$ gives probability at least $1/2$ that $|Eg|\ge cH_j$. Thus with probability at least $1/3$ this inequality holds on at least a quarter of $V_j$. For $M$ large the height intervals $[cH_j/4,cH_j/2]$ are disjoint. For $t<\infty$ each contributes at least a fixed positive constant in expectation to the $t$th power of the output quasi-norm. Hence $J\lesssim J^{t/s}$, forcing $s\le t$. This completes the proof of Theorem~\ref{thm:main}.\hfill$\square$

\section{The tail and the critical moment for general amplitudes}\label{sec:profile}
We prove Corollary~\ref{cor:tail} for $(n,k)\in\mathcal G$. Set $p=p_0$.
The estimates already proved apply to functions supported in any fixed bounded box by \eqref{eq:affine}.
When $n=1$ choose the single direction $1$ and use the convention that $\R^0$ has one point of measure one. The variables $u,y,C$ are absent, each $B_j$ is a scalar and $a(y)$ in a tensor product may be taken to be one. There are two charts, corresponding to the signs of the leading coefficient.

\subsection{A coordinate chart}
Fix finitely many pairwise nonparallel unit vectors whose evaluations
determine a homogeneous polynomial of degree $k$. These exist by finite
dimensionality. Partition frequency space according to which absolute
evaluation of the degree-$k$ part is largest, breaking ties by index,
and then by its sign. The zero top form is negligible. For each chart
rotate its chosen vector to the last axis and write $x=(y,z)$.
For a negative sign change $\xi$ to $-\xi$ and conjugate the amplitude.
The absolute frequency Jacobians of these changes are one by
\eqref{eq:affine}. The transformed frequency ball may be an ellipsoid,
but it lies between balls of radii $cR$ and $CR$ with fixed constants.
In each chart $f$ below denotes the amplitude in these coordinates.

When the coefficient of $z^k$ is positive, the polynomial, modulo
constants, has a unique expression
\begin{equation}\label{eq:chart}
 L^k(z-s-u\cdot y)^k+
 \sum_{j=1}^{k-2}L^j B_j(y)(z-s-u\cdot y)^j+C(y),\qquad L>0.
\end{equation}
Here $u\in\R^{n-1}$, $s\in\R$, $\deg B_j\le k-j$, and $C$ has degree
at most $k$ and zero constant term. The $z^k$ and $z^{k-1}$ blocks
give $L,s,u$ first. The descending triangular Jacobian is
\[
 k^{n+1}L^{k-1+kn+\sum_{j=1}^{k-2}j\binom{n-1+k-j}{n-1}}
        =k^{n+1}L^{p-1}.
\]
Use $B$ for the list of $B_j$, empty if $k=2$. The chart indicator
$H_L(u,B,C)$ is independent of $s$ and supported where $|u|\le C_0$,
since the selected evaluation controls all top coefficients.
For fixed $B,C$, the top form divided by $L^k$ tends to $(z-u\cdot y)^k$.
Thus $H_L$ tends almost everywhere to the indicator $H_\infty(u)$
obtained by the same dominance rule for this pure power. Ties lie on
finitely many proper affine hyperplanes in $u$. In particular $H_\infty$
equals one near $u=0$.

Define the one-dimensional oscillatory integral and the limiting profile
\begin{align}
 A(b)&=\int_\R e\left(r^k+\sum_{j=1}^{k-2} b_j r^j\right)\dd r ,
       \label{eq:A}\\
 T_\infty(f)(u,s,B,C)
   &=\int_{\R^{n-1}} f(y,s+u\cdot y)e(C(y))A(B(y))\dd y .
       \label{eq:Tinfty}
\end{align}
The first integral is taken by improper limits. The order-$k$
van der Corput estimate bounds all its interval integrals uniformly.
Integration by parts outside a large interval gives convergence and
continuity locally in $b$. To see that $A(0)\ne0$, on the positive half-line
use the value $(2\pi)^{-1/k}\Gamma(1/k)e^{i\pi/(2k)}/k$ obtained by damping.
The other half gives the same value or its conjugate.

We will obtain the explicit formula
\begin{equation}\label{eq:const}
 \mathfrak A(f)=\frac{k^{n+1}}p\sum_{\rm charts}
    \int H_\infty(u)|T_\infty(f)(u,s,B,C)|^p\dd u\dd s\dd B\dd C .
\end{equation}

In particular for the moment curve of degree $k\ge3$, the signs give equal contributions, and this reduces to
\[
 \mathfrak A(f)=\frac{2k^2}{p}\left(\int_{\R^{k-2}}|A(B)|^p\dd B\right)
                          \int_D|f(s)|^p\dd s .
\]
For the parabola the same expression with no $B$ variables gives $\|f\|_4^4/2$, since $|A(0)|=2^{-1/2}$ for $k=2$. The conclusions for rough amplitudes in that case are those of Section~\ref{sec:parabola}.

\subsection{An integrable profile and its majorants}
We work first on one chart with $f(y,z)=a(y)b(z)$ smooth and compactly
supported. Put
\[
 F(B,C)=\int a(y)e(C(y))A(B(y))\dd y.
\]
We claim $F\in L^p(dB\,dC)$. To see this, use a smooth normal cutoff
$b_0$ equal to one near zero instead of $b$. Write $T_L$ for the
integral obtained after $r=L(z-s-u\cdot y)$ with the Jacobian $L^{-1}$
removed, using precisely the phase in \eqref{eq:chart}. Thus
$|Ef|=L^{-1}|T_L|$. For either normal cutoff, Fourier inversion gives
\begin{equation}\label{eq:TL}
 T_L=\int \widehat b(\tau)e(\tau s)
                F(B+\tau/L,C+\tau u\cdot y)\dd\tau .
\end{equation}
The first translation changes only the constant term of $B_1$.
When $k=2$, omit this translation and insert $e(-\tau^2/(4L^2))$
by completing the square. Truncating $r$ before inversion is justified
by the uniform interval bound above. For fixed $u,s,B,C$, dominated
convergence gives $T_L\to T_\infty(f)$.
For $b_0$ this limit equals $F$ throughout a fixed small
positive-measure box of $(u,s)$.

The weak estimate \eqref{eq:main} and boundedness of the extension give
an $O(1+\log R)$ bound on its $p$th moment in $B_R$ by layer cake.
Use the whole positive-coefficient chart \eqref{eq:chart} without
the dominance constraint, restrict $(u,s)$ to the preceding box and
$(B,C)$ to any fixed ball of radius $M$, and integrate $1\le L\le X$.
These coefficients have size $\le C_M X^k$. The moment in the new
coordinates uses $\dd L/L$. Divide by $\log X$ and let $X\to\infty$.
Bounded convergence on this compact parameter set and logarithmic
averaging imply $\int_{|(B,C)|\le M}|F|^p\lesssim1$ independently of
$M$, proving the claim.

There are functions $U(B,C),V(B,C)$ independent of $L$ and $|u|\le C_0$
such that
\begin{equation}\label{eq:UV}
 |T_L|\le U,\qquad \int_\R|T_L|^2\dd s\le V,\qquad
 U\in L^p,\quad V\in L^{p/2}.
\end{equation}
Here are details ensuring uniform control of the distribution tails.
When $n=1$ the convolution in $w$ in the following argument is the identity. In the linear coefficients of $C$, $F$ is band limited to the support
of $a$. Reproduce it by convolution in these variables with a Schwartz
kernel. For $j=1,2$ and $D_0>n$ this gives
\[
 |F(B,C+\tau u\cdot y)|^j
 \lesssim (1+|\tau|)^{D_0}
 \int |F(B,C+w\cdot y)|^j(1+|w|)^{-D_0}\dd w .
\]
Use the triangle inequality in \eqref{eq:TL} for $j=1$, and Plancherel
in $s$ for $j=2$. By rapid decay of $\widehat b$, a majorant in
each case is
\[
 C_b\int M_0(|F|^j)(B,C+w\cdot y)(1+|w|)^{-D_0}\dd w ,
\]
where $M_0$ is the one-dimensional maximal operator in the constant
coefficient of $B_1$, or the identity for $k=2$.
Indeed the average with kernel $(1+|\tau|)^{-2}$ at shifts $\tau/L$
is bounded by a constant times this maximal operator.
Its strong boundedness on $L^{p/j}$ proves \eqref{eq:UV}. The same
bounds with suitable majorants hold for finite sums of tensor products.
For each fixed $u,B,C$ the convergence to $T_\infty$ also holds in
$L^2(ds)$ by \eqref{eq:TL} and Plancherel, and in $L^p(ds)$ by the
uniform bound.

\subsection{Two limiting procedures}
For the tail, substitute $t=\lambda L$. The contribution of the chart
to the normalized distribution in \eqref{eq:tail} is
\[
 k^{n+1}\int t^{p-1}H_{t/\lambda}(u,B,C)
         |\{s:|T_{t/\lambda}(u,s,B,C)|>t\}|
            \dd t\dd u\dd B\dd C .
\]
For fixed $u,B,C$ the measures of the level sets converge at every
positive continuity level of the limiting distribution in $s$,
by convergence in $L^2(ds)$. The integrand without $k^{n+1}$ is
bounded by
\[
 \one_{\{|u|\le C_0\}}\one_{\{t\le U\}}t^{p-3}V ,
\]
which is integrable by \eqref{eq:UV} and H\"older. Dominated convergence
and layer cake give precisely the chart term of \eqref{eq:const}.

For the moment, $\int H_L |T_L|^p\dd u\dd s\dd B\dd C$ converges to
the corresponding limiting integral, since after integration in $s$
the majorant is $\one_{\{|u|\le C_0\}}U^{p-2}V$. The same convergence
holds on compact parameter boxes. For $L\ge1$, membership in $B_R$
implies $L\le C R^{1/k}$, while on a fixed compact parameter box
$1\le L\le c_{\rm box}R^{1/k}$ implies membership in $B_R$.
Integrating with $\dd L/L$, dividing by $\log R$ and exhausting by
compact boxes gives the limiting integral times $k^{n+1}/k$.
For $L<1$ the top homogeneous coefficients are bounded on the chart.
For each fixed top form the remaining integral is a degree $k-1$
extension of the amplitude times a unimodular factor. It has uniformly
bounded $p$th moment by \eqref{eq:strong} in degree $k-1$ when $k\ge3$, since $p>p_0(n,k-1)$ and we are still working with smooth bounded inputs. This includes the case $n=1$, $k=3$, for which only the open range of the parabola is required. For $k=2$ use Plancherel and the supremum bound.
This proves that the $L<1$ contribution is $O_f(1)$.

\subsection{Passage to rough amplitudes and positivity}
On each rotated chart approximate $f$ in $L^{p/n,p}$ by finite sums
of smooth compactly supported tensor products in a fixed larger box.
This is possible by finite-level truncation, approximation of sets
by boxes in measure, and smoothing. Write $f_j$ for these approximants.
The already proved chart formula applied to $f_j-f_l$, together with
\eqref{eq:main}, bounds the $L^p$ norm of
$H_\infty\cdot(T_\infty(f_j)-T_\infty(f_l))$ by
$C\norm{f_j-f_l}_{L^{p/n,p}}$. The limit is the expression
\eqref{eq:Tinfty} for $f$. Indeed convergence of the inputs in $L^1$
gives local $L^1$ convergence of this expression by Fubini in $s$
and boundedness of $A$.
For any $0<\rho<1$ use
\[
 \{|Ef|>\lambda\}\subset
 \{|Ef_j|>(1-\rho)\lambda\}\cup\{|E(f-f_j)|>\rho\lambda\},
\]
and the reverse comparison with $(1+\rho)\lambda$. Restrict to the
chart, take limits superior and inferior in $\lambda$, then $j\to\infty$
and $\rho\to0$. The error vanishes by \eqref{eq:main}.
For the moment use Minkowski and
\[
 \limsup_{R\to\infty}
  (\log R)^{-1/p}\norm{Eg}_{L^p(B_R)}
  \le N^{1/p}\norm{Eg}_{L^{p,\infty}},
\]
which follows by integrating the smaller of the ball volume and the
weak bound up to $\norm g_1$. This transfers the moment limit as well.
Summing the charts yields \eqref{eq:tail} and \eqref{eq:log} with the constant in \eqref{eq:const}.
For $n=1$ positivity now follows from $A(0)\ne0$ and continuity. Assume $n\ge2$.

If $f\ne0$, for each fixed $u$ in a small ball at zero the function
$y\mapsto f(y,s+u\cdot y)$ is a nonzero $L^1$ function for a
positive-measure set of $s$, by Fubini. For all $B$ sufficiently near
zero the factor $A(B(y))$ is nonzero on the common bounded support.
The Fourier transform in the linear coefficients of $C$ cannot vanish
identically, by uniqueness, for any fixed higher coefficients.
Continuity then gives positive integral in $C$. This proves strict
positivity and finishes the proof of Corollary~\ref{cor:tail}.\hfill$\square$

\appendix

\section{An exact finite verification}\label{app:python}
Here is a reproducible certificate for $2\le n\le 10200$, $6\le k\le100$. All numerical comparisons use integers or rational numbers. The outer loop checks a scalar binomial criterion; the small remainder is covered by the local moment recurrences. This organization keeps the code in the Python standard library.

Write $d=n+1$, $H=\binom{n+k}{k}$ and $b_{n,j}=\sum_{i=0}^j\binom ni$ (out-of-range coefficients are zero). If $E$ bounds the sharing-weighted mean of the local excesses $T(D_s)-w(D_s)$, a sufficient scalar test for the stronger inequality $L\le\chi<p_0$ is
\begin{equation}\label{eq:py-budget}
nd\big(E+\lceil k/2\rceil+2\big) \le H\max\left(1-\frac{k}{d},\; 2-\frac{\binom{d}{k}}{H}-\frac{k}{d},\;\frac{k}{2d}\right).
\end{equation}
Indeed, the three estimates for the mean maximum of a uniformly random weak composition are $1$, $2-\binom{d}{k}/H$ and $3k/(2d)$, respectively.

For the binary estimate put $S(h)=4b_{n,h-1}+2b_{n+1,h-3}$. We may take $E=S(k-1)$ if $n<k$, and $E=(1-1/k)S(k-2)+S(k-1)/k$ if $n\ge k$. There is a useful refinement of the quartic stopping calculation when $n\ge k\ge8$. Write $h=k-2$ or $k-1$, and stop on the first occurrence of $u=h-r$ ones, with $r=3$ or $4$ as in the proof. If $m$ coordinates remain, there are $n-m-u$ processed zero bits. At a quartic stop, each such bit contributes one to the weight in a specified remaining coordinate. In fact, the original exponents of its mixed monomial $z_i y_j$ have sum $u+3$ and maximum two. In the unique-maximum layer the pivot is three. In the layer of sharing at least $k$ the pivot is two, and the tie is allowed. Thus for $m\ge1$ we have
\[
w_y\ge w_m+n-m-u,\qquad w_m=\binom{m+3}{2}-3+\binom{m-1}{3}.
\]
The complete quartic broad budget is at most $L_m=\lfloor(m+1)(m^2+19m+36)/8\rfloor$. At $m=1$ the two-centre budget $8$ satisfies this inequality as well. Set $e_m=(L_m-w_m-m-4)_+$. The cubic-polynomial comparison in the quartic stopping proof gives $e_m=0$ for $m>75$ and $m+e_m<2500$ whenever $e_m>0$. The particular partial mask therefore costs at most $m+4+ [e_m-(n-m-u)]_+$ beyond its nominal weight. When $m=0$ the cost is at most four. There are $\binom{n-m-1}{u-1}$ stopping masks for this $m$. Writing $u=h-r$, the resulting two bounds are
\begin{align*}
C_r(h)&=\binom n{u+1}+4\binom nu+4b_{n,u-1}+2b_{n+1,u}\\
&\quad+{\bf1}_{r=4}\sum_{1\le m\le\min(75,n-u)} \binom{n-m-1}{u-1}[e_m-(n-m-u)]_+ .
\end{align*}
Here the first two terms sum $m+4$ over the stopped masks; the next two count branches that reach the last coordinate without stopping. In \eqref{eq:py-budget} we can thus also use
\[
E=\tfrac12 C_4(k-2)+(\tfrac12-\tfrac1k)C_3(k-2)+C_4(k-1)/k .
\]
In the code, the variable \texttt{E} stores $2kE$. The high-dimensional two-layer criterion handles $n\ge(k-1)^3$.

For the remaining cells a support $S$ is stored as a set of integer partitions, with zero coordinates suppressed. At dimension $n$ discard partitions of length greater than $n$ when computing its degree. For a fixed coordinate exponent $j>0$, its section consists of the partitions obtained by deleting a part $j$. The $j=0$ section is represented by the same $S$ in one fewer variable. At the full pure-axis height the final section can be omitted when it contains only the constant. Keeping an additional constant section in low dimension only increases the cost. The local routine returns $(w,T)$, the one-coordinate weight and an admissible even exponent. The weights add over the sections. The admissible exponents are the minimum of the full-system, affine-subspace and coordinate-section bounds, together with the proved squarefree-top bounds in degrees two through four. The routine \texttt{bases} implements the quadratic, cubic, quartic and quintic bounds from the proof. Its $Q,V$ are the full quadratic and cubic systems augmented by all squarefree terms of degree three and four, respectively. The global even input at higher degrees is the maximum of the rounded critical index and the computed broad budget. In particular the code can evaluate each cell without assuming its conclusion. Each section step lowers dimension, and each prefix of the full system lowers total degree.

The program prints \texttt{968905 2761 5880}. These are the size of the whole rectangle, the number of cells referred to the local recursion, and the size of the entire smaller rectangle $2\le n\le281$, $6\le k\le26$ checked by that recursion. On this smaller rectangle the program checks the strict inequality $L<p_0$. The listing below runs with Python 3.9 or later, with assertions enabled.

\begingroup\small
\raggedbottom
\begin{verbatim}
from fractions import Fraction as F
from functools import cache
from itertools import accumulate
from math import ceil,comb

# Least even integer at least x.
def even(x):
    return -2*((-x)//2)
def critical(n,k):
    return n+comb(n+k,k-1)
@cache
def hurdle(n,t,a):
    if n<a:
        return 2
    return even(2*n+3-min(r+F(2*t,r) for r in range(a,n+1)))
# Seed estimates in degrees two through five.
@cache
def bases(n):
    if n==1:
        return 4,8,{}
    q,v,_=bases(n-1)
    d=n+1
    def p(k):
        return even(critical(n,k))
    c=F(d,4)+F(1,2*n)
    f=int(c)
    L=2*d*(1+ceil(F(n,4)+F(1,2*d)))
    if c>f:
        L=min(L,2*d*(1+ceil(c))-2*min(d,int(c/(c-f))))
    if ceil(n*c)<=d*f:
        L=min(L,2*(d+ceil(n*c)))
    w=n+2+comb(n-1,2)
    Q=min(max(even(w+1),q+hurdle(n-1,n-1,2)),max(even(w+n),L))
    V=min(p(4),max(even(comb(n+3,2)+comb(n-1,3)+1),v+q+2))
    a=F(d+1,2*d)
    z=(1-a)*hurdle(n,n-1,1)+(a-F(1,4))*p(2)+F(Q,4)
    y=F(5*Q+3*p(3)+2*V,10) if d>=5 else F(Q+p(3),2)
    return Q,V,{2:p(2),3:L,4:d*even(min(z,F(3*p(2)+p(3),4))),
                            5:d*even(min(y,F(4*p(3)+p(4),5)))}
@cache
def partitions(q,limit):
    if q==0:
        return [()]
    return [(j,)+p for j in range(1,min(q,limit)+1)
            for p in partitions(q-j,j)]
@cache
def support(k,s,extra):
    def allowed(p):
        q=sum(p)
        a=k-q
        m=max(p,default=0)
        return ((extra and 2*q<=k+1) or a>m
                or (a==m and p.count(a)<s))
    return frozenset(p for q in range(k) for p in partitions(q,q)
                     if allowed(p))
@cache
def slices(S):
    t=max((p[0] for p in S if len(p)==1),default=0)
    parts=[S]
    for j in range(1,t+1):
        R=set()
        for p in S:
            if j in p:
                i=p.index(j)
                R.add(p[:i]+p[i+1:])
        if j<t or R!={()}:
            parts.append(frozenset(R))
    return parts
@cache
def degree(n,S):
    return max(sum(p) for p in S if len(p)<=n)
@cache
def squarefree(S,h):
    return all(max(p)==1 for p in S if sum(p)==h)
# Return the weight and an admissible moment of the support.
@cache
def local(n,S):
    h=degree(min(n,26),S)
    if h<=1:
        return h,2
    if n==1:
        w=h*(h+1)//2
        return w,even(max(2*h,w+1))
    terms=[local(n-1,R) for R in slices(S)]
    w=sum(weight for weight,t in terms)
    B=broad(n,h)
    T=min(max(even(critical(n,h)),B),max(even(w+n),B),
          max(even(w+1),sum(t for weight,t in terms)))
    if h in (2,3,4) and squarefree(S,h):
        Q,V,_=bases(n)
        T=min(T,{2:hurdle(n,n,2),3:Q,4:V}[h])
    return w,T
# Weighted sum of the moments of the vertex prefixes.
@cache
def broad(n,k):
    if k<=5:
        return bases(n)[2][k]
    d=n+1
    prev=0
    cost=F(0)
    for s in sorted(set(range(1,min(d,k)+1))|{d}):
        S=support(k,min(s,k),k%2==0 or s==d)
        t=local(n,S)[1]
        cost+=F(t-prev,s)
        prev=t
    return d*even(cost)
def check_rectangle():
    damage=[]
    for m in range(1,76):
        L=(m+1)*(m*m+19*m+36)//8
        w=comb(m+3,2)-3+comb(m-1,3)
        if L>w+m+4:
            damage.append((m,L-w-m-4))
    small=0
    for n in range(2,10201):
        d=n+1
        C=[1]
        H=[1]
        for j in range(1,101):
            C.append(C[-1]*(n-j+1)//j)
            H.append(H[-1]*(n+j)//j)
        b=list(accumulate(C))
        b1=[1]+[b[j]+b[j-1] for j in range(1,101)]
        def binary(h):
            return 4*b[h-1]+2*b1[h-3]
        def stop(h,r):
            u=h-r
            z=C[u+1]+4*C[u]+4*b[u-1]+2*b1[u]
            if r==4 and n-u<2500:
                for m,e in damage:
                    f=n-m-u
                    if 0<=f<e:
                        z+=comb(n-m-1,u-1)*(e-f)
            return z
        for k in range(6,101):
            if n>=(k-1)**3:
                continue
            L=max(2*(d-k)*H[k],k*H[k],
                  2*d*(2*H[k]-C[k]-C[k-1])-2*k*H[k])
            E=2*k*binary(k-1)
            if n>=k:
                E=2*((k-1)*binary(k-2)+binary(k-1))
            if k>=8 and n>=k:
                E=min(E,k*stop(k-2,4)+(k-2)*stop(k-2,3)
                        +2*stop(k-1,4))
            if n*d*d*(E+2*k*((k+1)//2+2))>k*L:
                assert k<=26 and n<=281
                small+=1
    for n in range(2,282):
        for k in range(6,27):
            assert broad(n,k)<critical(n,k)
    print(10199*95,small,280*21)
check_rectangle()
\end{verbatim}
\endgroup

\section{A single logarithm from an affine frame}\label{sec:affine-haar}
The remaining appendices give alternative arguments for the constant-amplitude estimates. Throughout them $I=E\one_D$, and $E_g$ denotes the extension of $g$ on its full support. We first prove a criterion which applies to odd and even integer moments alike for $k\ge2$. Write $D=[0,1]^n$, $p=n+\chi$, $\chi=\binom{n+k}{n+1}$, and $W=\mathcal P_{\le k}(\mathbb R^n)/\mathbb R$, of dimension $N$.
\begin{proposition}[Affine-frame criterion]\label{prop:haar}
Assume that a nondegenerate simplex has a local even product estimate as in \eqref{global:local} with multiplicities $m_0,\ldots,m_n$ and
\[
L=\sum_{i=0}^n m_i<p.
\]
Then $J_p(R)\lesssim 1+\log R$.
\end{proposition}
The arbitrary-amplitude $O_\varepsilon(R^\varepsilon)$ bound at $p$ from \eqref{global:eps} is used below. Fixed dilates and translates of the unit box satisfy that bound by the invertible affine substitution on coefficients.

\paragraph{Integrability for a normalized configuration.}
Let $U_0,\dots,U_n$ be boxes around the vertices $v_0=0,v_i=e_i$ of the standard simplex on which the local product estimate holds. Let the other $p-n-1$ boxes $U_j$ be any fixed bounded boxes. In each take a convex polytope $K_j\subset U_j$ and a modulation $\nu_j\in\mathbb R^n$. Write
\[
I_j(\xi)=\int_{K_j}e(P_\xi(y)+\nu_j\cdot y)\,dy .
\]
For constants independent of the polytopes we claim that
\begin{equation}\label{eq:haar-mixed}
\int_W\prod_{j=0}^{p-1}|I_j(\xi)|\,d\xi \lesssim (1+\max_j|\nu_j|)^C .
\end{equation}
The finite-type estimate $|I_j(\xi)|\lesssim(1+|\nu_j|)^{1/k}(1+|\xi|)^{-1/k}$ is uniform. For completeness, on the compact set consisting of the unit coefficient sphere and the common physical box, some directional derivative of order $1\le r\le k$ of the phase is bounded below in modulus. Taylor's formula and polarization give this at every point, since simultaneous vanishing of all positive-order derivatives would force a constant polynomial. A finite cover by products of neighborhoods in the coefficient sphere and physical boxes, with smooth physical cutoffs of uniformly bounded derivatives, reduces to a fixed such direction and derivative. For each of a finite cover of the coefficient sphere use a fixed physical partition of unity subordinate to these boxes (shrink coefficient neighborhoods and use compactness in the physical variable). On every line in the selected direction, intersection with a convex polytope and a box is an interval. The one-dimensional van der Corput estimate \cite[Chapter~VIII]{Stein} applies with the smooth cutoff, splitting at the boundedly many zeros of the second derivative in the first-derivative case. This gives $(1+|\xi|)^{-1/k}$ without modulation. Modulation translates the linear frequencies, giving the displayed form.

Take $0<\theta<1$ with $\theta m_i<1$ for every vertex. Put $r_i=1-\theta m_i$ at those vertices, $r_j=1$ at the other samples, and $s=(p-\theta L)/(1-\theta)>p$. On a dyadic annulus $|\xi|\asymp M\ge2$, H\"older gives
\[
\int\prod_j |I_j| \le\left(\int\prod_{i=0}^n |I_i|^{m_i}\right)^\theta \prod_j\left(\int |I_j|^s\right)^{r_j/s}.
\]
The first integral is polylogarithmic in $M$, uniformly, by the local product estimate for bounded amplitudes. Each remaining integral is $O_\varepsilon((1+|\nu_j|)^{(s-p)/k} M^{\varepsilon-(s-p)/k})$, by the finite-type estimate and \eqref{global:eps}. Choosing $\varepsilon<(s-p)/k$ and summing the annuli gives \eqref{eq:haar-mixed}.

\paragraph{A smooth partition of the sample configurations.}
Use the affine group $G$, writing $Ty=Ay+b$. Its left Haar measure is $dT=|\det A|^{-(n+1)}\,dA\,db$, by a change of variables. For a tuple $X=(x_0,\ldots,x_{p-1})$ and any increasing $(n+1)$-tuple $I$ of indices let $\Delta_I(X)$ be the signed affine simplex determinant. Except on a null set, $Q(X)=\sum_I\Delta_I(X)^2>0$. Choose a nonnegative smooth function $h$ on $[0,1]$ supported away from zero and positive on $[1/\binom{p}{n+1},1]$. The weights
\[
w_I(X)=\frac{h(\Delta_I(X)^2/Q(X))} {\sum_Jh(\Delta_J(X)^2/Q(X))}
\]
sum to one and are invariant under a common affine substitution. On their supports $|\Delta_J|\lesssim|\Delta_I|$ for all $J$. Choose a nonnegative smooth bump $H$ on the space of ordered frames supported in a compact neighborhood of $(v_0,\ldots,v_n)$ inside $\prod_{i=0}^n U_i$. Take the neighborhood small enough that all such frames have uniformly bounded inverse edge matrices. Normalize $H$ so that for every nondegenerate ordered frame $X_I$
\[
\int_G H(T^{-1}X_I)\,dT=1 .
\]
The integral is finite and positive when $X_I$ is the standard frame, since the action on frames is simply transitive. Left invariance then makes its value independent of $X_I$.

Insert $\sum_I w_I(X)\int H(T^{-1}X_I)\,dT=1$ into the product of $p$ copies of $I$ or its conjugate. We may take $\lceil p/2\rceil$ copies of $I$ and the remaining copies conjugated: the absolute value of that product is $|I|^p$, in both parities. For fixed $I$ relabel its indices as the first $n+1$ samples and put $x_j=Ty_j$. If $w_I(Y)H(Y_I)\ne0$, all $y_j$ lie in one fixed bounded box. Indeed their barycentric coordinates relative to $Y_I$ are ratios of determinants bounded by $|\Delta_J(Y)/\Delta_I(Y)|$. Hence $W_I(Y)=w_I(Y)H(Y_I)$ extends as a smooth compactly supported function on the product of $p$ boxes, the first $n+1$ of them as chosen above. One may choose its support in the interior by shrinking the frame bump and enlarging the other boxes. There is no singularity at $Q=0$ there because the selected determinant is bounded below on the frame support. Expand $W_I$ into its Fourier series on that product box. This is an absolutely convergent sum of separated modulations with coefficients decaying faster than every power of the total frequency. The transformed physical cutoffs give precisely $K_j=U_j\cap T^{-1}D$, which are convex.

Write $M_T: \xi\mapsto P_\xi\circ T$ modulo constants. Since all $x_i$ in the selected frame lie in $D$ and its normalized inverse edge matrix is bounded, the integrand involving $W_I$ is zero unless $\|A\|+|b|\le C$. Impose this restriction before expanding the smooth weight. Changing the signs of the individual modulations for conjugated samples, the signed product in an individual Fourier term after substitution has modulus $\prod_j|I_j(M_T\xi)|$; constants in the phases have modulus one. Its physical Jacobian is $|\det A|^p$. Consequently all the terms of the ball integral, after triangle inequality, are bounded in sum by the integral in $T$ of $|\det A|^p$ times the smaller of $O(R^N)$ and $O(|\det A|^{-\chi})$. The first estimate follows from bounded box volumes. For the second use \eqref{eq:haar-mixed}, the finite weighted sum of Fourier coefficients, and $|\det M_T|=|\det A|^\chi$ on the complete polynomial space. All insertions and changes of order can first be made at finite $R$: before the change of variables the nonnegative partition has total integral $|D|^p$, and the absolutely convergent expansions on the bounded matrix set are integrable with the physical Jacobian.

\paragraph{Integration over matrices.}
Take $\delta=R^{-(N+1)/(p-n-1)}$; the denominator is positive for $k\ge2$. On $|\det A|<\delta$ the first estimate contributes $O(R^N\delta^{p-n-1})=O(1)$, since $A,b$ are bounded. On the remaining region $p-\chi=n$ and the second estimate against Haar measure leaves
\[
\int_{\|A\|\le C,\ |\det A|\ge\delta}\frac{dA}{|\det A|} \lesssim 1+\log(1/\delta).
\]
To see this, expose the rows in order and let $d_j$ be the distance of row $j$ from the span of the preceding rows. Then $|\det A|=\prod_{j=1}^n d_j$. The cutoff implies $d_n\gtrsim\delta$. The last distance is measured in codimension one, giving a single logarithm. Each previous factor $d_j^{-1}$ has uniformly bounded row integral because its codimension $n-j+1$ is at least two. This proves the criterion.

\section{The weak endpoint for quadratic phases}\label{sec:quadratic-weak}
\begin{proposition}[The weak quadratic endpoint]\label{prop:weakquad}
For every $n\ge1$ the Fourier transform of normalized parameter measure on the quadratic moment surface belongs to $L^{2n+2,\infty}(\mathbb R^{n+\binom{n+1}{2}})$. In particular its critical moment over the coefficient ball is $O_n(1+\log R)$.
\end{proposition}
\begin{proof}
Write the phase as $x^t A x+\ell^t x$ with $A$ a real symmetric matrix. The conversion from monomial coefficients to the independent entries of $A$ has constant nonzero determinant. First take the Gaussian density $g(x)=e^{-\pi |x|^2}$. In an orthonormal eigenbasis of $A$, with eigenvalues $s_i$ in decreasing order of absolute value and linear coefficients $u_i$, direct integration gives
\[
|E_g(\ell,A)|=\prod_{i=1}^n T_i^{-1/2} \exp\bigg(-\pi\sum_{i=1}^n u_i^2/T_i^2\bigg),\qquad T_i=(1+4s_i^2)^{1/2}.
\]
Fix $0<\delta<1$, put $L=2\log_2(1/\delta)$, and partition the eigenvalues by $2^{j_i}\le T_i<2^{j_i+1}$, with $j_1\ge\cdots\ge j_n\ge0$. A nonempty $\delta$-level set requires $J=\sum j_i\le L$. At a fixed matrix the measure of this level set in the linear frequencies is bounded by $C_n 2^J(1+L-J)^{n/2}$. By the real symmetric spectral change of variables, the density of the eigenvalues is a constant multiple of $\prod_{i<h}|s_i-s_h|$. Indeed, differentiating orthogonal conjugation at a diagonal matrix gives a factor $s_i-s_h$ for each skew coordinate $(i,h)$. The $A$-volume of the block is thus $O_n(2^{\sum_i (n-i+1)j_i})$. Consequently
\[
\begin{aligned}
\big|\{|E_g|>\delta\}\big| &\lesssim_n \sum_{0\le J\le L} 2^{(n+1)J}(1+L-J)^{n/2} \sum_{j_2,\ldots,j_n\ge0}2^{-\sum_{i=2}^n(i-1)j_i} \\
&\lesssim_n 2^{(n+1)L}.
\end{aligned}
\]
At fixed $J$ and $j_2,\ldots,j_n$ the value of $j_1$ is unique. All sums on the second line are geometric up to the displayed polynomial factor.

To pass to the cube, choose $\psi\in C_c^\infty(\mathbb R^n)$ such that $\psi g=1$ on $[0,1]^n$. Multiplication by $\psi$ on the parameter side is convolution in $\ell$ by the Schwartz kernel $\widehat\psi$, with the sign adjusted to the Fourier convention. Multiplication by $\mathbf1_{[0,1]}(x_i)$ is a difference of two modulated half-line Fourier projections on $\ell_i$. Each of these operators is bounded on $L^q$ of the entire coefficient space for $1<q<\infty$, by the one-dimensional Hilbert transform bound and Fubini. Interpolation at exponents on either side of $2n+2$ gives boundedness on $L^{2n+2,\infty}$. Applying the smooth multiplier and the $n$ interval multipliers proves the assertion. Finally $|I|\le1$ and, on $B_R$, its distribution is bounded by $\min(|B_R|,C_n\delta^{-(2n+2)})$. Layer cake gives the stated logarithm.
\end{proof}

\section{A summable interpolation determinant in dimension two}
\label{sec:planar} Write $s_k=\binom{k+2}{3}$, $p_k=s_k+2$, and $D_k=\binom{k+2}{2}$. We prove the planar weak estimate for $k\ge3$ by combining vertical interpolation with the stationary-set theorem of Basu, Guo, Zhang and Zorin-Kranich \cite{BGZZ}. The case $k=2$ is treated in Appendix~\ref{sec:quadratic-weak}. All interpolation spaces in this section include the constant monomial.

\paragraph{Vertical jets.}
For $m\ge3$ let $b_0=b_1=0$ and put $P_i=(i,b_i)$, $0\le i\le m+1$. On the space $\mathcal P_m$ of polynomials of total degree at most $m$ in $(t,z)$ form the matrix $M(b)$ of the functionals
\[
F\longmapsto (j!)^{-1}\partial_z^j F(P_i), \qquad 0\le i\le m+1,\quad 0\le j\le m,
\]
in the monomial basis. We claim that for $b=(b_2,\ldots,b_{m+1})\in\mathbb R^m$,
\begin{equation}
\det(M(b)^*M(b))^{1/2}\gtrsim_m (1+|b|)^{m+1}. \label{eq:vertical-jets}
\end{equation}

First allow arbitrary distinct abscissae $t_i$ and arbitrary heights, subject to the points being noncollinear. For $0\le j\le m$ let $K_j$ be the space annihilated by all the jets of order at most $j$. Evaluation at the $m+2$ points has rank $m+2$. In fact, after an affine shear and a translation the first two heights are zero. Any nonzero relation $\sum_i w_i F(P_i)=0$ would, on testing $1,t,\ldots,t^m$, have every $w_i\ne0$ by the Vandermonde determinant. Testing $z,tz,\ldots,t^{m-1}z$ at the $m$ remaining abscissae now forces every $w_i b_i=0$, which contradicts noncollinearity. Thus
\begin{equation}
\dim K_0=\binom{m+1}{2}-1. \label{eq:vertical-eval}
\end{equation}

For $m=3$ we have $\dim K_0=5$, $\dim K_1\le1$, and $K_2=0$. For the last assertion, $F_{zz}$ is affine and vanishes at the noncollinear points, so $F=p(t)+zq(t)$, and then the first two jet conditions force $q=p=0$. To prove the middle assertion, suppose two independent cubics $F,G$ of degree at most three belong to $K_1$. Work over $\mathbb C$. If they are coprime, their intersection multiplicity at each of the five points is at least two: the gradients are parallel when both curves are smooth, and the same lower bound holds when either curve is singular. This contradicts B\'ezout's theorem \cite{Fulton}. Write $F=HU$, $G=HV$ with $U,V$ coprime and $H$ a greatest common divisor. If $H$ is a nonvertical line, both $U,V$ vanish on the sample points lying on $H$, by the derivative condition and $H_z\ne0$. They also vanish at every sample point outside $H$. The resulting five common zeros contradict $\deg U\deg V\le4$. If $H$ is a vertical line, at least four points lie outside it. There $U,U_z,V,V_z$ vanish and the intersection number of $U,V$ is at least eight, again impossible. Finally, if $\deg H=2$, then $U,V$ are independent polynomials of degrees at most one, with at most one common zero. Hence at least four sample points satisfy $H=H_z=0$. Here $H_z$ is not identically zero, as otherwise $H$ would be a univariate quadratic vanishing at four abscissae. Its zero set contains at least four of the distinct abscissae, so it is a nonvertical line $L=0$. Restriction of $H$ to this line gives $L\mid H$, and differentiation of $H=LA$ gives $L\mid A$, since $L_z\ne0$. Thus $H=cL^2$. There is a sample point outside the line by noncollinearity. At that point $U,V,U_z,V_z$ vanish, forcing $U,V$ to be proportional affine functions of $t$, a contradiction.

We deduce for all $m\ge3$ that
\begin{equation}
\sum_{j=0}^{m-1}\dim K_j\le s_m-(m+1). \label{eq:vertical-kernels}
\end{equation}
The cubic case is $5+1+0=6$. For the induction choose $m+1$ of the $m+2$ points including a noncollinear triple. The derivative $F\mapsto F_z$ is injective on $K_0$, since a univariate degree-$m$ polynomial with $m+2$ distinct roots vanishes. For $j\ge1$ it maps $K_j$ into the order-$(j-1)$ kernel for $\mathcal P_{m-1}$ at the selected points. Summing, using \eqref{eq:vertical-eval} and $s_m-s_{m-1}=\binom{m+1}{2}$, proves \eqref{eq:vertical-kernels}.

Return to the prescribed abscissae $i$. All jets together are injective: vanishing of the full jets makes $F(i,z)$ identically zero for each $i$. For $b\ne0$ greedily form a row basis in increasing order of differentiation. Exactly $\dim K_j$ selected rows have order greater than $j$, so the sum of their orders is the left-hand side of \eqref{eq:vertical-kernels}. A maximal minor is homogeneous in $b$ of degree $s_m$ minus the sum of its row orders, since the sum of all column $z$-degrees is $s_m$. At every point of the unit sphere in $\mathbb R^m$ there is therefore a nonzero maximal minor of degree at least $m+1$. Finiteness of the minors, compactness, homogeneity and Cauchy--Binet give \eqref{eq:vertical-jets} when $|b|\ge1$. At bounded heights use a degree-zero minor: choose $m+1-j$ distinct sites for each order $0\le j\le m$. At $b=0$ its determinant is a product of nonzero Vandermonde determinants, and its degree is zero.

\paragraph{Coefficient volume for prescribed fibres.}
Fix $x_i=x_0+ih$, $0\le i\le k+1$, in $[0,1]$, with fixed spacing $h>0$. Prescribe intervals of length $\delta$ centered at heights $y_i$. Suppose a polynomial $P$ with zero constant term satisfies $|P(x_i,y)-\mu|\le C$ on every prescribed interval for one common $\mu\in\mathbb R$. Let $\ell$ be the affine function through $(x_0,y_0)$ and $(x_1,y_1)$ and set $b_i=(y_i-\ell(x_i))/\delta$. The measure of the set of coefficients satisfying these conditions is at most
\begin{equation}
C_{k,C,h}\,\delta^{-s_k}(1+|(b_2,\ldots,b_{k+1})|)^{-k-1}. \label{eq:vertical-volume}
\end{equation}
Indeed, put
\[
Q(t,z)=P(x_0+ht,\ell(x_0+ht)+\delta z)-P(x_0,y_0).
\]
The coefficient change modulo constants has determinant $h^{s_k}\delta^{s_k}$, by triangularity of translations and shear and by diagonal scaling. The transformed intervals have unit length, and $|Q|\le2C$ there. Polynomial norm equivalence on a unit interval bounds every vertical jet at its centre. Adjoining a constant coefficient in $[-1,1]$ still bounds all jets, so the resulting product of the coefficient set with $[-1,1]$ lies in the ellipsoid $\{|M(b)v|\le C_k(1+C)\}$. Its volume and \eqref{eq:vertical-jets} prove \eqref{eq:vertical-volume}.

Use centres of intervals of the fixed $\delta$-grid that meet $[0,1]$. There are $O(\delta^{-2})$ choices for the first two. Once they are fixed, $b_2,\ldots,b_{k+1}$ range over a subset of $\mathbb Z^k$, since $\ell(x_i)=y_0+i(y_1-y_0)$. In particular the sum of \eqref{eq:vertical-volume} over all interval configurations is $O_{k,C,h}(\delta^{-p_k})$ by the convergence of $\sum_{b\in\mathbb Z^k}(1+|b|)^{-k-1}$.

\paragraph{Stationary sets.}
For a phase $P_a$ put
\[
\begin{aligned}
H(a)&=\sup_{\mu\in\mathbb R}|\{(x,y)\in[0,1]^2:\mu\le P_a(x,y)\le\mu+1\}|, \\
V(\delta)&=|\{a:H(a)>\delta\}|.
\end{aligned}
\]
The stationary-set theorem \cite[Theorem~1.1]{BGZZ} gives $|I_{2,k}(a)|\lesssim_k H(a)$ (a fixed change in the width of a level interval is harmless). Fix an integer $K$ and partition the square into $K$ vertical strips. For any band $S=\{\mu\le P_a\le\mu+1\}$ of measure greater than $\delta$, consider first the case when some strip contains mass greater than $\delta/C_1$. Dilating that strip to the unit square multiplies its mass by $K$, and the inverse coefficient Jacobian is $K^{s_k}$. The union of these cases has coefficient measure at most $K^{s_k+1}V(K\delta/C_1)$.

Suppose all the strip masses are at most $\delta/C_1$. Each vertical fibre of $S$ is a union of boundedly many intervals (with a bound depending only on $k$). For $c_k>0$ sufficiently small, this implies
\[
S'=\bigcap_{j=0}^k (S-(0,jc_k\delta)),\qquad |S'|>\delta/2.
\]
Indeed the total area lost at displacement $j c_k\delta$ is $O_k(jc_k\delta)$, by integration over the abscissa. By uniform semialgebraic cell decomposition the projection of $S'$ on the $x$-axis consists of at most $B_k$ intervals and points. These constants are independent of $a,\mu,\delta$. This projection meets more than $C_1/2$ strips, since $S'\subset S$. Taking $C_1>6B_k$, one component must therefore contain an open grid interval $(r/K,(r+1)/K)$. In that interval choose the $k+2$ sites
\[
x_i=r/K+(i+1)/((k+3)K),\quad 0\le i\le k+1 .
\]
There exists $u_i$ with $(x_i,u_i+jc_k\delta)\in S$ for every $0\le j\le k$. Univariate Lagrange interpolation on these $k+1$ equally spaced nodes bounds $|P_a(x_i,y)-\mu|$ by a constant depending only on $k,c_k$ throughout the length-$\delta$ grid interval containing $u_i$, even if some nodes lie outside that interval. The preceding coefficient-volume estimate now applies. Summing over the $K$ possible abscissa intervals proves
\[
V(\delta)\le K^{s_k+1}V(K\delta/C_1)+C_{k,K}\delta^{-p_k}.
\]
Fix $K>2C_1^{p_k}$. Since $V(\eta)=0$ for $\eta\ge1$, a finite iteration costs at most the geometric series of ratio $C_1^{p_k}/K$. We obtain $V(\delta)\lesssim_k\delta^{-p_k}$ and hence $I_{2,k}\in L^{p_k,\infty}$ for $k\ge3$. The upper single logarithm follows by layer cake on the coefficient ball. The matching lower bound follows from Section~\ref{sec:lower}.

\section{The ternary cubic moment}\label{sec:ternary-cubic}
Here the ambient dimension is $19$ and the critical exponent is $18$. We establish $J_{18}(R)\lesssim1+\log R$ by analyzing the nine-fold convolution in physical space. All norms on a fixed polynomial space below are coefficient norms. The variables of integration range over fixed bounded sets unless indicated.

\subsection{A gradient estimate on the standard tetrahedron}
Write $v_0=0$, $v_i=e_i$ for $1\le i\le3$. Let $W$ consist of cubics of degree at most three, modulo constants, for which $\nabla Q(v_i)=0$ at all four vertices. With $f(t)=t^3-3t^2/2$ and $h(s,t)=s^2t+st^2-st$, a basis of $W$ consists of $f(x_i)$, $h(x_i,x_j)$ ($i<j$), and $x_1x_2x_3$. Indeed, vanishing of the gradient at zero eliminates the linear coefficients. At $e_i$ the $i$th derivative determines the coefficient of $x_i^2$ from that of $x_i^3$. For $i\ne j$, the $j$th derivative at $e_i$ identifies the coefficient of $x_i^2x_j$ with the negative of that of $x_ix_j$. Thus the twelve gradient constraints are independent. For a bounded box $D$ put $V_{Q}(d)=|\{x\in D:|\nabla Q(x)|\le d\}|$. We claim that
\begin{equation}\label{eq:cubic-jet}
\int_{1\le\|Q\|\le2}V_Q(d)^5\,dQ\ \lesssim_D d^{15/2},\qquad 0<d<1/2 .
\end{equation}

The univariate polynomials in $W$ form the seven lines $\mathbb R f(\sum_{i\in A}x_i)$, $\varnothing\ne A\subset\{1,2,3\}$. Indeed, if $Q=g(\ell(x))$ with $\ell$ linear, the four numbers $0,\ell(e_1),\ell(e_2),\ell(e_3)$ are roots of $g'$. They take at most two distinct values. Integration of $g'$ gives the asserted list. On compact subsets of the coefficient annulus disjoint from these lines we prove $V_Q(d)\lesssim d^{3/2}$. It suffices to establish this locally at every pair of a polynomial and a critical point, uniformly under small perturbations. At Hessian rank at least two, two components of the gradient are independent coordinates and give $O(d^2)$.

At Hessian rank one, translate the critical point to zero and use linear coordinates $(w,y)\in\mathbb R\times\mathbb R^2$ so that
\[
Q=\lambda w^2+aw^3+w^2L(y)+wq(y)+c(y),\qquad \lambda\ne0 ,
\]
where $L,q,c$ are homogeneous of degrees $1,2,3$. The analytic implicit function theorem solves $Q_w(w,y)=0$ as $w=r(y)$. Write $g(y)=Q(r(y),y)$. A point with $|\nabla Q|\le d$ satisfies $|w-r(y)|\lesssim d$ and $|\nabla g(y)|\lesssim d$, uniformly for nearby polynomials and points. If $c\ne0$, the cubic part of $g$ is $c$. A first derivative of $g$ has a nonvanishing second directional derivative near the base point. The one-dimensional sublevel estimate then gives $O(d^{1/2})$ in $y$.

Suppose $c=0$. For a nonunivariate $Q\in W$, $q$ must be nondegenerate. If $q=0$ and $L\ne0$, all critical points lie in $w=0$. If $q$ has rank one, write $q=by_1^2$, $b\ne0$. When $L_{y_2}\ne0$, a critical point must satisfy $w=y_1=0$. When $L_{y_2}=0$, a critical point with $w\ne0$ has $y_1=-wL_{y_1}/(2b)$ and $Q_w=w(2\lambda+O(1)w)$ on this line in the $(w,y_1)$ plane. Thus all critical points lie on at most two parallel $y_2$-lines. Each possibility contradicts the presence of four affinely independent critical points. The remaining case $q=L=0$ is univariate.

For nondegenerate $q$, the equation for $r$ gives $r=q$ times an analytic unit, and substitution gives $g=q^2 u$ with $u(0)=-1/(4\lambda)\ne0$. The analytic change $y\mapsto |u(y)|^{1/4}y$ takes this germ to $\pm q^2$. In fixed such coordinates choose a constant vector $v$ so that $\partial_v q$ is a nonzero linear form distinct from the real factors of $q$. The binary cubic $q\partial_v q$ has simple zeros on the unit circle. Its absolute sublevel area on a small disk is comparable to $d^{2/3}$, as follows by polar integration since $|q(\theta)\partial_v q(\theta)|^{-2/3}$ is integrable there. Karpushkin's stability theorem for volumes of real analytic plane germs gives the same upper estimate for all sufficiently small analytic perturbations \cite{KarpushkinVolumes,GreenblattStability}. Its smallness hypothesis on a fixed complex disk follows from the analytic implicit function theorem in the coefficients of $Q$, shrinking the disk first. Applying the estimate to the indicated directional derivative bounds the gradient sublevel area. Multiplication by the normal thickness $O(d)$ suffices. This rank-one argument also applies without the tetrahedral constraint whenever $c\ne0$ or $q$ is nondegenerate.

At a critical point of Hessian rank zero, $Q$ is a homogeneous cubic after translation, up to an additive constant. Three of the four translated vertices give independent critical directions. Taking them as coordinate axes eliminates every cubic monomial except $x_1x_2x_3$. Normalize its coefficient to one. For clarity, we verify uniformity around this singularity. If the cubic part $C$ is close to $x_1x_2x_3$, the map $x\mapsto(C_{12}(x),C_{13}(x),C_{23}(x))$ is invertible. A small translation therefore gives $Q=C+\tfrac12 x^t D_0x+b\cdot x$ modulo constants, with $D_0$ diagonal. Set $\rho=\max(\|D_0\|,|b|^{1/2})$. For $|x|\asymp r\ge A\rho$, $A$ a sufficiently large fixed number, rescaling by $r$ gives a small perturbation of $x_1x_2x_3$ on a unit annulus. Its Hessian has rank at least two at every point of that annulus. A finite choice of minors gives the bound $O(\min(r^3,d^2/r))$ on this shell, whose dyadic sum is $O(d^{3/2})$. This also handles $\rho=0$.

If $\rho>0$, rescale the inner ball by $\rho$ and divide $Q$ by $\rho^3$. The normalized diagonal and linear coefficients have $\max(\|D_0/\rho\|,|b/\rho^2|^{1/2})=1$. A point with zero Hessian would have to be the origin by the mixed-derivative map. At zero the gradient and full Hessian cannot both vanish. At a rank-one critical point of this compact normalized family, failure of both favorable alternatives above would factor the homogeneous cubic as $C=wH$ with $\operatorname{rank}(H|_{\ker w})\le1$. The set of such cubics is closed: normalize $w$ to length one, where multiplication by $w$ has a uniformly bounded inverse on its image. It omits $x_1x_2x_3$, since each possible linear factor leaves a product of two independent forms on its kernel. Compactness and the rank-one and rank-two estimates now give $O(\rho^3(d/\rho^2)^{3/2})=O(d^{3/2})$ on the inner ball (using its volume bound when $d\ge\rho^2$).

It remains to integrate near an exceptional polynomial $Q_*=a f(w)$, $w=\sum_{i\in A}x_i$. Pick $i\in A$ and use the two remaining coordinates $y=(x_j,x_l)$ as complements to $w$. The space $W$ contains the three-dimensional subspace $F_b(y)=b_1 f(y_1)+b_2 f(y_2)+b_3 h(y_1,y_2)$. For $|b|=1$ its gradient and Hessian cannot vanish simultaneously: after translation about such a point the polynomial would be a homogeneous binary cubic with two independent critical directions, since $(0,0),(1,0),(0,1)$ are critical. In coordinates along these two directions all four cubic coefficients would vanish. By compactness and the rank-one coordinate estimate,
\[
|\{y:|\nabla F_b(y)|\le d\}|\lesssim\min(1,d/|b|).
\]
Split $W$ as $F_b+H$ using a fixed complementary subspace containing $Q_*$. For $H$ close to $Q_*$, the condition $|H_w|\le d$ confines $w$ to intervals of length $O(d)$ about at most two analytic branches $w_i(y)$. This follows from the two simple roots of $f'$ and boundedness of the coordinate domain; a fixed enlargement of its $w$ interval handles boundaries. For $d$ bounded below the desired estimate follows by increasing the constant. For each of five points, the remaining constraints give $|\nabla F_b(y_j)+\nabla_y H(w_{i_j}(y_j),y_j)|\lesssim d$. Fix $H$, a choice of branches, and the five $y_j$. If the set of feasible $b$ is nonempty, subtract any one feasible $b_0$. Its measure is bounded by that of the bounded set of $b-b_0$ satisfying $|\nabla F_{b-b_0}(y_j)|\lesssim d$ for $j=1,2,3$. The upper bound is measurable without selecting $b_0$. Integration in the $y_j$ and then in $b-b_0$ costs at most
\[
\int_0^{O(1)} t^2\min(1,d/t)^3\,dt\lesssim d^3\log(2/d).
\]
The five normal intervals contribute $O(d^5)$. This proves \eqref{eq:cubic-jet}, since $d^8\log(2/d)\lesssim d^{15/2}$.

\subsection{Nine points and their standardized third moment}
Let $\Phi$ be the ternary cubic moment map, $X=(x_1,\ldots,x_9)$, $\Psi(X)=\sum_j\Phi(x_j)$, $m=\sum_jx_j/9$ and $S=\sum_j(x_j-m)(x_j-m)^t$. Write $J(X)=\det(D\Psi D\Psi^t)^{1/2}$. On every compact region with $S\ge\kappa\mathrm{Id}$, $\kappa>0$, we have
\begin{equation}\label{eq:cubic-invjac}
\int J(X)^{-1}\,dX<\infty .
\end{equation}
Indeed, some four of the nine points form a uniformly nondegenerate tetrahedron. This follows by compactness, since otherwise the affine span has dimension less than three. Fix these four points and send them affinely to the standard tetrahedron. The linear parts of these changes and their inverses, as well as the induced polynomial coefficient maps modulo constants, stay in bounded sets. The Gaussian identity for $J^{-1}$ expresses it, up to a dimensional constant, as $\int \exp(-\sum_j|\nabla P(x_j)|^2)\,dP$. This expression allows the fixed affine change before integrating over the other five points. In standard coordinates split $P=Q+P_b$, $Q\in W$, with $b\in\mathbb R^{12}$ the four gradient values and $P_b$ a fixed linear right inverse. On the bounded coordinate set $|\nabla P_b|\lesssim |b|$. Hence
\[
\sum_j |\nabla P(x_j)|^2\gtrsim |b|^2+\sum_{j=5}^9|\nabla Q(x_j)|^2 .
\]
The integral over $b$ is finite. Radial integration in the seven-dimensional space $W$ leaves the angular average of $(\sum_{j=5}^9|\nabla Q(x_j)|^2)^{-7/2}$ for unit $Q$. The distribution estimate \eqref{eq:cubic-jet} also holds with surface measure on the sphere (integrate over radial dilations between one and two). The last negative moment is therefore integrable over the five points and $Q$: its dyadic sum converges because $15/2>7$. This proves \eqref{eq:cubic-invjac}.

Consequently the pushforward under $\Psi$ of any bounded density supported on this compact region has an $L^2$ density. To see this, the regular fibers have uniformly bounded eight-dimensional Hausdorff measure in a fixed ball. Indeed the Crofton formula \cite{Federer} reduces this to counting the intersection of the fiber with a generic complementary affine $19$-plane, bounded by B\'ezout's theorem for the nineteen polynomial equations of degree at most three (only isolated transverse intersections contribute). Coarea and Cauchy--Schwarz on each fiber give $\|\Psi_*(F\,dX)\|_2^2\lesssim\int |F|^2/J\,dX$. Equation \eqref{eq:cubic-invjac} also shows that the critical set has measure zero.

Let $\sigma$ be normalized invariant measure on $\mathcal V=\{U\in\mathbb R^{3\times9}:U\mathbf1=0,\ UU^t=\mathrm{Id}\}$, and $T_0(U)=\sum_j u_j^{\otimes3}$ for the columns $u_j$. Writing $x_j=m+S^{1/2}u_j$, the rectangular matrix polar integration formula in $\mathbb R^{3\times8}$ \cite[Theorem~2.1.14]{Muirhead} gives $dX=c(\det S)^2\,dm\,dS\,d\sigma(U)$. The first, second and third raw moments are related to $(m,S,T)$, $T=\sum_j(x_j-m)^{\otimes3}$, by a triangular polynomial map with fixed nonzero determinant. Moreover, $T=\operatorname{Sym}^3(S^{1/2})T_0(U)$. Restrict $m$ to a ball and $S$ to $\mathrm{Id}\le S\le2\mathrm{Id}$. There the further change $T\mapsto\operatorname{Sym}^3(S^{-1/2})T$ and its inverse have bounded Jacobians. In these coordinates the $L^2$ pushforward just obtained is the product of a bounded positive weight in $(m,S)$ on this set and $(T_0)_*\sigma$. It follows by taking the marginal that $(T_0)_*\sigma=h(T)\,dT$, with $h\in L^2(\mathbb R^{10})$.

Let $\nu$ be the pushforward of Lebesgue measure on the unit cube by $\Phi$. For nine points of this cube $m$ and $S$ are bounded. Dropping the remaining restrictions on $U$ dominates $\nu^{*9}$, in the coordinates $(m,S,T)$, by the density
\[
C\,\mathbf1_{\{|m|\le C,\ 0<S\le C\mathrm{Id}\}} (\det S)^{-3} h\!\left(\operatorname{Sym}^3(S^{-1/2})T\right).
\]
Indeed $\det\operatorname{Sym}^3(S^{1/2})=(\det S)^5$, by multiplying the ten cubic monomials in the eigenvalues of $S^{1/2}$. Split $\nu^{*9}=\rho_{\rm hi}+\rho_{\rm lo}$ according as the least eigenvalue of $S$ is at least $\epsilon$ or less. In squared $L^2$ norm the $T$ integration leaves $(\det S)^{-1}\|h\|_2^2$. In mass it leaves $(\det S)^2\|h\|_1$. For the ordered eigenvalues $0<\lambda_1\le\lambda_2\le\lambda_3\le C$, the Vandermonde in $dS$ is at most $\lambda_2\lambda_3^2$. Integration gives
\[
\|\rho_{\rm hi}\|_2^2\lesssim 1+\log(1/\epsilon), \qquad \|\rho_{\rm lo}\|_1\lesssim\epsilon^3 .
\]
The constant Jacobian of the raw moment coordinates preserves these bounds up to fixed factors. Applying Plancherel in the original nineteen frequency variables gives
\[
\int_{|a|\le R}|\widehat\nu(a)|^{18}\,da \lesssim 1+\log(1/\epsilon)+R^{19}\epsilon^6 .
\]
Taking $\epsilon=R^{-4}$ proves the single-logarithm upper bound for $R\ge2$.

\section{From one logarithm to a weak bound for the cube}\label{sec:profile-upgrade}
We record the converse to the layer-cake argument for the constant amplitude. For $n\ge1$, $k\ge2$ and $p=p_0$ one has
\begin{equation}\label{eq:profile-equiv}
 J_p(R)\lesssim1+\log R\quad(R\ge2)
 \qquad\Longleftrightarrow\qquad
 I_{n,k}\in L^{p,\infty}(\R^N).
\end{equation}
This also supplies an alternative route from the preceding constant-amplitude estimates to the weak bound. The implication from right to left follows by integrating $\min(|B_R|,C\lambda^{-p})$ against $p\lambda^{p-1}\dd\lambda$ up to one.

For the converse we use only the assumed logarithmic bound and the profile calculation of Section~\ref{sec:profile}. Let $\omega(y,z)=a(y)b(z)$ be a real smooth compactly supported function equal to one on a ball containing every rotation of $D$, with $b$ equal to one near zero. Take a fixed larger cube $D_1$ containing its support. By \eqref{eq:affine} the assumed bound holds on $D_1$. Inverting $\omega$ in the linear coefficients and applying Minkowski gives
\[
 \|E\omega\|_{L^p(B_R)}
 \lesssim\int |\widehat\omega(\zeta)|
   \big(1+\log(2+R+|\zeta|)\big)^{1/p}\dd\zeta
 \lesssim (1+\log R)^{1/p}.
\]
This is exactly the input needed in Section~\ref{sec:profile} to deduce $\int|F|^p<\infty$ by restricting the variables $(u,s,B,C)$ to compact sets and letting the $L$ range grow. The resulting majorants in \eqref{eq:UV} were then proved by Fourier inversion, Plancherel and the maximal inequality alone. On each chart integrate first in $s$ and then in $L$. The event $|T_L|>\lambda L$ forces $L\le U/\lambda$, and its $s$-measure is at most $V/(\lambda L)^2$. Using the Jacobian of \eqref{eq:chart} gives the bound
\[
 C\lambda^{-2}\int V\int_0^{U/\lambda}L^{p-3}\dd L\dd B\dd C
 \lesssim \lambda^{-p}\|U\|_p^{p-2}\|V\|_{p/2}.
\]
The slope $u$ is bounded on the chart, and the argument applies to either sign.

In the rotated coordinates, the cube $D'$ is the intersection of $2n$ half-spaces. Multiplication by its indicator on the parameter side is a product of half-space projections in the linear frequency variables. These are bounded on $L^q$ for $1<q<\infty$ by the one-dimensional Hilbert transform \cite{Stein} and Fubini, hence on $L^{p,\infty}$ by real interpolation. Each chart cutoff commutes with these projections because it depends only on the top homogeneous coefficients. Since $\omega=1$ on $D'$, this proves the weak bound for the cube after summing the charts. The argument uses the product structure of a smooth cutoff followed by the half-space projections. The corresponding implication for arbitrary amplitudes already fails for the parabola by \eqref{eq:para-log} and \eqref{eq:para-sharp}.

\section*{Acknowledgments}
The author thanks Dr.~Cheng Bi and Prof.~Ruixiang Zhang for their helpful suggestions. OpenAI's GPT-6.3 Astra assisted in the search for the constructions presented in this paper. The author takes full responsibility for the mathematical arguments and results.
\bibliographystyle{plain}
\bibliography{moment-surfaces-merged}

@article{Hua1952,
  author={Hua, Loo-Keng}, title={On the number of solutions of {Tarry}'s problem},
  journal={Acta Scientia Sinica}, volume={1}, year={1952}, pages={1--76}
}

@article{ACK,
  author={Arkhipov, G. I. and Karatsuba, A. A. and Chubarikov, V. N.},
  title={Trigonometric integrals}, journal={Mathematics of the USSR-Izvestiya},
  volume={15}, number={2}, pages={211--239}, year={1980},
  note={Russian original, Izv. Akad. Nauk SSSR Ser. Mat. 43 (1979), 971--1003},
  doi={10.1070/IM1980v015n02ABEH001212},url={https://www.mathnet.ru/eng/im1743}
}

@article{Ikromov,
  author={Ikromov, I. A.}, title={On the convergence exponent of trigonometric integrals},
  journal={Proceedings of the Steklov Institute of Mathematics},
  volume={218}, year={1997}, pages={175--185}, url={https://www.mathnet.ru/eng/tm958}
}

@incollection{Mockenhaupt,
  author={Mockenhaupt, Gerd}, title={Some remarks on oscillatory integrals},
  booktitle={Harmonic Analysis and Its Applications}, volume={39},
  series={Proceedings of the Centre for Mathematics and its Applications},
  publisher={Australian National University}, year={2001},pages={183--193},
  url={https://maths.anu.edu.au/files/CMAproc39-mockenhaupt.pdf}
}

@article{BGZZ,
  author={Basu, Saugata and Guo, Shaoming and Zhang, Ruixiang and Zorin-Kranich, Pavel},
  title={A stationary set method for estimating oscillatory integrals},
  journal={Journal of the European Mathematical Society}, volume={28},
  number={5}, pages={2067--2100}, year={2026}, doi={10.4171/JEMS/1506}
}

@misc{BiSun,
  author={Bi, Cheng and Sun, Ruichen},
  title={{$L^p$} integrability of functions with {Fourier} support on high codimension manifolds},
  year={2026},howpublished={arXiv:2610.39739, \url{https://arxiv.org/abs/2610.39739}},url={https://arxiv.org/abs/2610.39739}
}

@misc{WooArchive,
  author={Woo, Jaehyun},
  title={Three-dimensional {Tarry}'s problem: working manuscripts},
  year={2026}, howpublished={Zenodo, release v261108, \url{https://doi.org/10.5281/zenodo.24051459}},doi={10.5281/zenodo.24051459},
  url={https://doi.org/10.5281/zenodo.24051459}
}

@misc{WooRepository,
  author={Woo, Jaehyun},
  title={Three-dimensional {Tarry}'s problem: manuscripts, research index and verification records},
  year={2026}, howpublished={GitHub repository, \url{https://github.com/jaehwoo/3-dimensional-Tarry-s-problem}},
  note={The research index cites manuscript revision 3e95a6b},
  url={https://github.com/jaehwoo/3-dimensional-Tarry-s-problem}
}

@article{Parsell,
  author={Parsell, Scott T.}, title={A generalization of {Vinogradov}'s mean value theorem},
  journal={Proceedings of the London Mathematical Society}, volume={91}, year={2005},
  pages={1--32}, doi={10.1112/S002461150501525X}
}

@article{PPW,
  author={Parsell, Scott T. and Prendiville, Sean M. and Wooley, Trevor D.},
  title={Near-optimal mean value estimates for multidimensional {Weyl} sums},
  journal={Geometric and Functional Analysis}, volume={23}, year={2013},pages={1962--2024},
  doi={10.1007/s00039-013-0242-7}
}

@article{GuoZhang,
  author={Guo, Shaoming and Zhang, Ruixiang},
  title={On integer solutions of {Parsell--Vinogradov} systems},
  journal={Inventiones Mathematicae},volume={218},year={2019},pages={1--81},
  doi={10.1007/s00222-019-00881-6}
}

@article{Mustata,
  author={Musta{\c{t}}{\u{a}}, Mircea},title={Singularities of pairs via jet schemes},
  journal={Journal of the American Mathematical Society},volume={15},year={2002},
  pages={599--615},doi={10.1090/S0894-0347-02-00391-0}
}

@article{BCCT,
  author={Bennett, Jonathan and Carbery, Anthony and Christ, Michael and Tao, Terence},
  title={The {Brascamp--Lieb} inequalities: finiteness, structure and extremals},
  journal={Geometric and Functional Analysis},volume={17},year={2008},pages={1343--1415},
  doi={10.1007/s00039-007-0619-6}
}

@article{CluckersMiller2011,
  author={Cluckers, Raf and Miller, Daniel J.},
  title={Stability under integration of sums of products of real globally subanalytic functions and their logarithms},
  journal={Duke Mathematical Journal}, volume={156}, year={2011}, pages={311--348},
  doi={10.1215/00127094-2010-213}
}

@article{Lin,
  author={Lin, Shaowei},title={Ideal-theoretic strategies for asymptotic approximation of marginal likelihood integrals},
  journal={Journal of Algebraic Statistics},volume={8},year={2017},pages={22--55},
  doi={10.18409/jas.v8i1.47}
}

@book{Stein,
  author={Stein, Elias M.},title={Harmonic Analysis: Real-Variable Methods, Orthogonality, and Oscillatory Integrals},
  series={Princeton Mathematical Series},volume={43},publisher={Princeton University Press},
  year={1993}
}

@book{Muirhead,
  author={Muirhead, Robb J.},title={Aspects of Multivariate Statistical Theory},
  publisher={Wiley},year={1982},doi={10.1002/9780470316559}
}

@book{Federer,
  author={Federer, Herbert},title={Geometric Measure Theory},
  series={Grundlehren der mathematischen Wissenschaften},volume={153},
  publisher={Springer},year={1969}
}

@book{Fulton,
  author={Fulton, William},title={Algebraic Curves: An Introduction to Algebraic Geometry},
  publisher={W. A. Benjamin},year={1969}
}

@article{KarpushkinVolumes,
  author = {Karpushkin, V. N.},
  title = {Uniform estimates of volumes},
  journal = {Proceedings of the Steklov Institute of Mathematics},
  volume = {221}, pages = {214--220}, year = {1998},
  note = {Russian original in Trudy Matematicheskogo Instituta Steklova 221 (1998), 225--231}
}

@article{GreenblattStability,
  author = {Greenblatt, Michael},
  title = {Resolution of singularities in two dimensions and the stability of integrals},
  journal = {Advances in Mathematics}, volume = {226}, number = {2},
  pages = {1772--1802}, year = {2011},
  eprint = {0906.1797}, archivePrefix = {arXiv},
  doi = {10.1016/j.aim.2010.09.003}
}

@misc{HexPTE,
  author = {Niedbala Giraudin, David},
  title = {A {Chebyshev} Bound for the Constant in the {Prouhet--Tarry--Escott} Problem},
  year = {2026},
  howpublished = {Hexagon preprint 2611.00618v1, \url{https://hexagonmath.org/2611.00618v1}},
  url = {https://hexagonmath.org/2611.00618v1}
}

@article{JabbarovHomogeneous,
  author = {Jabbarov, I. Sh.},
  title = {Convergence exponent of a special integral in the two-dimensional {Tarry} problem with homogeneous polynomial of degree 2},
  journal = {Mathematical Notes},
  volume = {105},
  number = {3},
  year = {2019},
  pages = {359--365},
  doi = {10.1134/S0001434619030064}
}

@article{ChakhkievHomogeneous,
  author = {Chakhkiev, M. A.},
  title = {Exact value of the exponent of convergence of the singular integral in {Tarry}'s problem for homogeneous polynomials of degree $n$ in two variables},
  journal = {Izvestiya: Mathematics},
  volume = {85},
  number = {2},
  pages = {332--340},
  year = {2021},
  doi = {10.1070/IM9004}
}

@article{BourgainGuth,
  author={Bourgain, Jean and Guth, Larry},
  title={Bounds on oscillatory integral operators based on multilinear estimates},
  journal={Geometric and Functional Analysis},volume={21},year={2011},
  pages={1239--1295},doi={10.1007/s00039-011-0140-9}
}

@article{Hironaka,
  author={Hironaka, Heisuke},
  title={Resolution of singularities of an algebraic variety over a field of characteristic zero, {I} and {II}},
  journal={Annals of Mathematics},volume={79},year={1964},
  pages={109--203, 205--326},note={Part I, doi:10.2307/1970486; Part II, doi:10.2307/1970547}
}

@misc{Mockenhaupt1996,
  author={Mockenhaupt, Gerd},
  title={Bounds in {Lebesgue} spaces of oscillatory integral operators},
  howpublished={Habilitationsschrift, Universit{\"a}t Siegen},year={1996}
}

@article{Maldague,
  author={Maldague, Dominique},
  title={Regularized {Brascamp--Lieb} inequalities and an application},
  journal={The Quarterly Journal of Mathematics}, volume={73}, number={1},
  year={2022}, pages={311--331}, doi={10.1093/qmath/haab032}
}

@article{BOS,
  author={Bak, Jong-Guk and Oberlin, Daniel M. and Seeger, Andreas},
  title={Restriction of {Fourier} transforms to curves and related oscillatory integrals},
  journal={American Journal of Mathematics}, volume={131}, number={2},
  year={2009}, pages={277--311}, doi={10.1353/ajm.0.0044}
}

@article{BCSS,
  author={Beckner, W. and Carbery, A. and Semmes, S. and Soria, F.},
  title={A note on restriction of the {Fourier} transform to spheres},
  journal={Bulletin of the London Mathematical Society},volume={21},number={4},
  year={1989},pages={394--398},doi={10.1112/blms/21.4.394}
}
\end{document}